\PassOptionsToPackage{hypertexnames=false}{hyperref}
\documentclass[10pt,a4paper]{article}
\usepackage[margin=0.88in]{geometry}
\usepackage{amsmath,amssymb,bm,graphicx,booktabs,hyperref,xcolor,microtype,titlesec,placeins}
\usepackage[numbers,sort&compress]{natbib}
\hypersetup{colorlinks=true,linkcolor=blue!70!black,citecolor=blue!70!black,urlcolor=blue!70!black}

\titleformat{\section}{\large\bfseries}{\thesection.\ }{0pt}{}
\titlespacing*{\section}{0pt}{14pt}{5pt}
\titleformat{\subsection}{\normalsize\bfseries}{\thesubsection\ }{0pt}{}
\titlespacing*{\subsection}{0pt}{10pt}{3pt}

\newcommand{\dd}{\mathrm{d}}
\newcommand{\ve}[1]{\bm{#1}}

\title{\textbf{\Large Screening-Boundary Reversal of Supercurrent-Induced Mechanical Recoil in Structurally Chiral Superconductors}}
\author{\textbf{Rongzhen Dai}\\[3pt]
\small Independent Researcher, Yangzhou, Jiangsu, China\\
\small \texttt{dairongzhen3@gmail.com}; ORCID: \href{https://orcid.org/0009-0005-7165-0080}{0009-0005-7165-0080}}
\date{December 24, 2026}

\usepackage{array}
\begin{document}
\maketitle

\begin{abstract}
\noindent
We predict that enclosing a structurally chiral, time-reversal-symmetric superconducting wire inside a rigidly co-rotating superconducting sleeve can reverse the mechanical recoil of the rigid assembly under identical current modulation. At fixed temperature and axial supercurrent in the Meissner state, our model predicts opposite-sign Einstein--de Haas recoil when the same chiral micro-wire is paired with two open opposing superconducting return leads versus enclosed inside a rigidly co-rotating closed superconducting sleeve---whereas rerouting the axial return current externally around an intact closed sleeve leaves the sign unchanged, providing a clean circumferential-screening control. The mechanism stems from the bare gyromagnetic inequality ($g_e \approx 2.00232$ for electron spin versus $g_L \equiv 1$ for orbital motion): in the nonrelativistic $O(c^0)$ co-rotating superconducting bulk, the bare-mass London field $\ve{B}_L = (2m_e/e)\ve{\Omega}$ cancels all orbital driving couplings identically (with $O(1/c^2)$ relativistic residuals analyzed in the text), and, consistently with exact Maxwell reciprocity, a steady supercurrent sets $J_{\mathrm{el},z} = -(2m_e/e)\,m_{\mathrm{tot},z} - (g_e-1)\langle S_z\rangle_{\mathrm{Edelstein}}$ while modulating the current drives the torsional recoil $\tau_{\mathrm{EdH}} = -\dot J_{\mathrm{el},z}$. Combining cylindrical boundary conditions (first order in chirality) on the Levitov--Nazarov--Eliashberg cubic magnetoelectric law with a converged self-consistent three-orbital Bogoliubov--de Gennes model at $\mathrm{Li}_2\mathrm{Pt}_3\mathrm{B}$ device scales ($0.80\,T_c = 1.944\ \mathrm{K}$, $9.24\ \mathrm{mA}$, zero common background), an open-return solid wire gives normalized recoil $-0.661$, whereas enclosing the same wire inside a rigidly co-rotating closed Nb sleeve flips the total assembly recoil to $+0.996$ (wire $-7.002$ plus azimuthal sleeve screening $+7.998$) and a thick-walled Nb-core coaxial wheel gives $+0.823$. While a rank-2 identifiability bound shows that multi-assembly readings alone cannot separate bare spin from an assembly-common additive background $p$, calibrated pairwise differences cancel $p$ identically---yielding a straight-section contrast ratio of $1.11628$ at $0.80\,T_c$ and, under benchmark thermal-noise assumptions ($C_S = 0.15, v_F = 2\times 10^5\ \mathrm{m/s}, Q = 5\times 10^5$), a direct sleeve-minus-coaxial contrast reaching $6.53\sigma$ at $0.92\,T_c$ in $1000\ \mathrm{s}$ per assembly.
\end{abstract}

\bigskip
\noindent\rule{\textwidth}{0.4pt}
\bigskip

\section{Introduction}

Superconductors lacking inversion symmetry admit linear magnetoelectric couplings in which a dissipationless supercurrent induces a uniform electronic magnetization \cite{Edelstein1995,Edelstein2005,Yip2002,Fujimoto2005,Mineev2013,BauerSigrist2012,Smidman2017,He2020,Amundsen2024}. In time-reversal-symmetric chiral crystals---such as cubic $O$-symmetry $\mathrm{Li}_2\mathrm{Pt}_3\mathrm{B}$ \cite{Yuan2006,Nishiyama2007,Hafliger2009} and $\mathrm{Mo}_3\mathrm{Al}_2\mathrm{C}$ \cite{Bauer2010,Karki2010} and uniaxial $D_n$ or $C_n$ compounds---an axial supercurrent along the chiral axis can induce longitudinal spin and orbital magnetizations of either relative sign (symmetry-allowed $\kappa_{zz}$, the longitudinal superconducting Edelstein effect), whereas in non-chiral polar $C_{4v}$ superconductors such as $\mathrm{CePt}_3\mathrm{Si}$ \cite{Bauer2004} mirror symmetry forces $\kappa_{zz} \equiv 0$ and the linear magnetoelectric response operates instead in a transverse slab geometry ($\ve{M} \perp \ve{J}$). Nonlinear superconducting magnetoelectric responses---including time-reversal-breaking centrosymmetric platforms \cite{Hu2025} as well as noncentrosymmetric Rashba superconductors \cite{Ueki2026}---have likewise attracted growing attention.

Two fundamental obstacles, however, impede experimental separation and quantitative readout of the bare spin Edelstein susceptibility $\chi_{Sq} \equiv \partial\langle S_z\rangle/\partial q_z$ (where $q_z$ denotes the axial Cooper-pair momentum). First, multi-orbital microscopic calculations have revealed that the \emph{orbital} Edelstein magnetization $m_{\mathrm{orb},z}$ in many models and parameter regimes exceeds the \emph{spin} magnetization $m_{\mathrm{spin},z}$ by one to two orders of magnitude, $|R_{os}| \equiv |m_{\mathrm{orb},z}/m_{\mathrm{spin},z}| \sim 10\text{--}100$ \cite{He2021,Chirolli2022,Ando2024,Johansson2024} (and can even arise in spin--orbit-free models probed via orbital optical activity \cite{Shinada2024}), while strong atomic spin--orbit coupling (SOC) renormalizes Bloch-band effective Land\'e factors $g^*$ and effective masses $m^*$; as emphasized in a recent review \cite{Johansson2024}, experimental protocols that cleanly isolate bare spin from orbital current-induced magnetizations remain an open challenge. Second, starting from the pioneering macroscopic magnetostatics of Levitov, Nazarov, and Eliashberg \cite{Levitov1985} and Lu and Yip \cite{Lu2008,Lu2009}, Meissner screening \cite{Lu2008,Lu2009} and gauge invariance \cite{Kapustin2022} tend to conceal bulk Lifshitz--Edelstein couplings in uniform macroscopic samples, redirecting recent studies toward vortices, dislocations, Josephson junctions, localized magnetic solitons, or applied-field parity-breaking Meissner textures in spheres, slabs, and cylinders \cite{Lu2008,Lu2009,Mineev2013,Kapustin2022,Garaud2023,Shyta2024,Stalhammar2024}.

In parallel, rotational and mechanical angular-momentum physics in superconductors rests on a century-long foundation: a uniformly rotating superconductor generates the London magnetic field $\ve{B}_L = (2m_e/e)\ve{\Omega}$ set strictly by the \emph{bare} electron mass $m_e$ rather than the band effective mass $m^*$ \cite{Becker1933,Hildebrandt1964,Brickman1969,Cabrera1982,Tate1989,Cabrera1989,Sanzari1996,Liu1998,Jiang2001,Babaev2014}, verified even in heavy-fermion (HF) ($\mathrm{HfV}_2$, $m^*/m_e \approx 30$) and high-$T_c$ (BPSCCO) superconductors \cite{Sanzari1996}, while classical superconducting Einstein--de Haas experiments measured pure orbital ($g_L = 1$) screening recoil in conventional superconductors \cite{Pry1952}; early torsional experiments on current-carrying tantalum wires also reported mechanical twisting during propagation of a normal--superconducting interface destroying superconductivity \cite{Overton1978_LA7691,Overton1979_LA7848}, whereas here we examine reversible circumferential screening-boundary control while maintaining the superconducting Meissner state at fixed temperature and current. Separate lines of work have explored the Barnett effect \cite{Barnett1915}, inertial spin--rotation coupling in noninertial frames \cite{Hehl1990}, and band renormalization of spin--rotation coupling in normal solids \cite{Matsuo2011,Matsuo2013}, alternative theories of rotating superconductors \cite{Hirsch2013,Hirsch2018}, geometric induction and orbital magnetization in time-reversal-breaking chiral $p+ip$ superfluids and superconductors \cite{Jiang2020,Zhu2026}, rotational control of levitated aspherical type-I superconductors \cite{Koller2026}, supercurrent-induced internal chiral phonon angular momentum \cite{Yokoyama2026}, and microscopic, magnonic, and ultracold-gas Einstein--de Haas dynamics \cite{Wells2019,Kani2022,Matsui2026}. In particular, Matsuo, Ieda, and Maekawa \cite{Matsuo2013} derived in an eight-band Kane semiconductor model that an external magnetic field and mechanical rotation share the same orbital renormalization $\delta g$ through couplings proportional to $(2+\delta g)$ and $(1+\delta g)$, respectively; substituting the superconducting bare-mass London field $\ve{B}_L = (2m_e/e)\ve{\Omega}$ into those expressions directly cancels $\delta g$ via $(2+\delta g) - (1+\delta g) = 1$. Yet the macroscopic synthesis of the self-generated bare-mass London field, the bare-spin gyromagnetic anomaly $g_e \neq g_L$, variational gyrotropic Meissner electrodynamics, and current-driven mechanical recoil in time-reversal-symmetric chiral superconductors has remained unexplored.

In this work, we turn both orbital-dominated Edelstein magnetization and Meissner screening into a geometry- and boundary-controllable mechanical recoil signature. Because orbital magnetism couples to magnetic fields with bare gyromagnetic ratio $g_L \equiv 1$ whereas electron spin carries $g_e \approx 2.0023193$, Meissner screening of an Edelstein-magnetized chiral superconductor eliminates the explicit orbital-channel dependence in the total electronic angular momentum in the limit where the effective total magnetic moment is strongly suppressed, while \emph{overcompensating} the bare spin contribution by $g_e$. Specifically, we establish four connected results:
\begin{enumerate}
  \item \textbf{Nonrelativistic $O(c^0)$ orbital annihilation and $O(1/c^2)$ Dirac--Pauli Foldy--Wouthuysen expansion (Theorem~1):} In the nonrelativistic $O(c^0)$ bulk co-rotating frame where $\ve{B} = \ve{B}_L = (2m_e/e)\ve{\Omega}$, all orbital driving couplings (atomic, itinerant Berry-curvature \cite{Xiao2010}, interband Van Vleck, and Coulomb-interacting) cancel identically, leaving only $H_{\mathrm{rot}}^{(0)} = H_{\mathrm{rest}}^{(0)} + (g_e - 1)\ve{\Omega}\cdot\ve{S}_{\mathrm{tot}}$. Carrying out the complete $4\times 4$ Dirac--Pauli Foldy--Wouthuysen expansion to $O(\Omega^1, 1/c^2)$---retaining both magnetic and electric anomalous-moment couplings $a_e$ and exact source-point moving-ion potentials---exposes every relativistic kinetic, moving-ion, longitudinal anomalous, and rotational spin--orbit residual, which we analyze via an exact Bloch surrogate cancellation theorem, directional atomic diagonal spin shifts, and parametric heavy-element London-mass offsets.
  \item \textbf{Cylindrical boundary-value screening (first order in chirality) and exact reciprocity (Theorem~2):} Applying cylindrical boundary conditions $H_z(R) = 0$ at first order in chirality to the isotropic cubic magnetostatic constitutive equation of Levitov, Nazarov, and Eliashberg \cite{Levitov1985} (Eq.~(3) therein)---and generalizing to axisymmetric anisotropy $\kappa_\perp \neq \kappa_z$---yields an arbitrary-radius closed-form corollary for the effective per-unit-length axial current moment: cubic $O/T$ symmetry ($\kappa_\perp = \kappa_z$) enforces algebraic magnetic silence $m_{\mathrm{tot},z}/m_{\mathrm{bare},z} = S_O(R/\lambda) = \lambda/(2R) + O(\lambda^2/R^2)$, whereas pure-axial symmetry ($\kappa_\perp = 0$) leaves half the moment unscreened and reduces the reciprocal bulk spin angular momentum to the nonrelativistic QED benchmark $-(g_e-2)/(2g_e)$. Exact Maxwell reciprocity linking current-driven mechanical recoil to rotating-frame supercurrent induction holds identically for all radii and anisotropies.
  \item \textbf{Coaxial magnetically silent pure-spin reaction wheel, signed transfer criterion, and 2D axisymmetric finite-length analysis (Theorem~3):} Wrapping a thick chiral superconducting shell ($-I_z$, outer radius $R_2 = X_2\lambda$, wall thickness $d = R_2 - R_1 \gg \lambda$) coaxially around an achiral superconducting core wire ($+I_z$) enforces $\ve{B}_{\mathrm{ext}} \equiv \ve{0}$ in the infinite-length concentric limit (and preserves exact angular-averaged transfer ratios under finite eccentricity) with exponential decay of the signed transfer ratio $a_s \equiv m_{\mathrm{tot},z}/m_{\mathrm{bare},z} \sim c_0 X_2^{3/2} e^{-d/\lambda}$ (or $\propto \sqrt{X_2}\,e^{-d/\lambda}$ at the compensation point $\kappa_z+\kappa_\perp=0$) for all axisymmetric chiral point groups ($O, T, D_{3,4,6}, C_{3,4,6}$), while retaining the pure-spin recoil $L_{\mathrm{lat},z} = +(g_e-1)\langle S_z\rangle_{\mathrm{Edelstein}}$ in the thick-wall $d \gg \lambda$ limit. Keeping geometric orbital contamination below $1\%$ up to $|R_{os}| \equiv |m_{\mathrm{orb},z}/m_{\mathrm{spin},z}| \le 100$ requires strict $|a_s| < 4.956\times 10^{-5}$ ($d \ge 13.8\text{--}14.0\lambda$ for isotropic shells). Direct 2D axisymmetric finite-length ($L = 1\ \mathrm{mm}$) quadratic (Q2) finite-element London--Maxwell solutions converged over outer vacuum domains $R_{\max} = Z_{\mathrm{pad}} = 120\text{--}7680\,\mu\mathrm{m}$ confirm that uncapped bore ends leak $+1.97\times 10^{-4}$ ($29.7\times$ the remaining $1\%$ transfer margin $\Delta a_{\max}$ of our Yuan $\mathrm{Li}_2\mathrm{Pt}_3\mathrm{B}$ benchmark design in Table~\ref{tab:coax}). By contrast, sealing the ends with a $1.0\,\mu\mathrm{m}$ Nb bottom cap and a $3.0\,\mu\mathrm{m}$ Nb coaxial top choke (single-mode evanescent attenuation $e^{-3k} = 3.66\times 10^{-14}$ for waveguide decay constant $k = 10.313\,\mu\mathrm{m}^{-1}$) suppresses axisymmetric end leakage $>8600\times$ to $+2.28\times 10^{-8}$ ($0.344\%$ of the Yuan $\mathrm{Li}_2\mathrm{Pt}_3\mathrm{B}$ margin; $+2.80\times 10^{-8} = 1.26\%$ of the tightest chiral heavy-fermion [Chiral HF] benchmark margin in the isolated limit), while annulus electromagnetic field angular momentum stays negligible ($|L_{\mathrm{EM}}|/|L_{\mathrm{spin},0}| \approx 1.21\times 10^{-11}$).
  \item \textbf{Shielding-boundary recoil reversal, background-free screening contrasts ($0.80\,T_c$ and $0.92\,T_c$), and experimental blueprint:} Converged three-orbital cubic-$O$ self-consistent BCS ($N_k = 96$, $884{,}736$ $\ve{k}$-points) and polar-$C_{4v}$ ($N_k = 64$) Bogoliubov--de Gennes (BdG) simulations establish a clean separation between solid-wire ($X_0 \equiv R/\lambda_0 = 25$, where $\lambda_0 \equiv \lambda(0)$ is the zero-temperature penetration depth; crossing at $0.700\,T_c$) and coaxial zero-crossing temperatures ($0.836\,T_c$ matched-core $d=11.5\lambda_0$; $0.882\,T_c$ Yuan $\mathrm{Li}_2\mathrm{Pt}_3\mathrm{B}$ Nb-core $d=14\lambda_0$ wheel under current ramping). At the single temperature $0.80\,T_c$ ($1.944\ \mathrm{K}$) and identical chiral current $9.24\ \mathrm{mA}$, an $X_0=20$ solid wire with two open opposing Nb return leads yields normalized recoil $F \equiv L_{\mathrm{lat},z}/[(g_e-1)\langle S_z\rangle] = -0.661$ (conditioned straight-section thermal-noise budget $-5.62\sigma$ in $1000\ \mathrm{s}$, excluding 3D end terminations and mounts), whereas enclosing the same wire in a rigidly co-rotating closed Nb sleeve flips the total assembly recoil to $F=+0.996$ ($+9.00\sigma$) and the Nb-core coaxial wheel yields $F=+0.823$ ($+8.98\sigma$, defining the opposite-sign window Eq.~\eqref{eq:Ros_window}). Calibrated differences across these assemblies cancel any common additive background $p$, giving a straight-section contrast ratio of $1.11628$ at $0.80\,T_c$ and a direct sleeve-minus-coaxial contrast of $6.53\sigma$ at $0.92\,T_c$ ($1000\ \mathrm{s}$/assembly under benchmark thermal-noise assumptions). At low temperature, derated $d = 14\text{--}15\lambda$ coaxial wheels driven at $f_0 = 50\ \mathrm{kHz}$ ($B_{\mathrm{local},\max} \le 0.8\,B_{c1}$, eccentricity $\delta = 150\ \mathrm{nm}$) achieve signed $100\ \mathrm{s}$ $\mathrm{SNR}_{\mathrm{net}} = 9.0\text{--}667$ with $<1\%$ geometric orbital error at $|R_{os}| = 100$, bypassing the $0.32\text{--}9.7\ \mathrm{nrad}$ enantiomer-pair Sagnac bottleneck of rotating chiral rods.
\end{enumerate}

\section{Nonrelativistic Orbital Annihilation and Relativistic \texorpdfstring{$O(1/c^2)$}{O(1/c2)} Expansion}

\subsection{Exact \texorpdfstring{$O(c^0)$}{O(c0)} Cancellation in the Co-Rotating Frame}

Consider an arbitrary interacting, multi-orbital chiral crystal of $N_e$ electrons (charge $-e < 0$, bare mass $m_e$, bare spin $g$-factor $g_e \approx 2.00231930436$) in a lattice potential $V_{\mathrm{lat}}(\ve{r})$ rotating rigidly at constant angular velocity $\ve{\Omega} = \Omega\hat{\ve{z}}$. In the laboratory frame, the nonrelativistic $O(c^0)$ Pauli Hamiltonian with full electron--electron Coulomb interactions is
\begin{equation}
  H_{\mathrm{lab}}^{(0)} = \sum_{i=1}^{N_e}\!\left[\frac{(\ve{p}_i + e\ve{A}(\ve{r}_i))^2}{2m_e} + V_{\mathrm{lat}}(\ve{r}_i,t) + U_{\mathrm{elec}}(\ve{r}_i) + \frac{g_e e}{2m_e}\ve{B}(\ve{r}_i)\cdot\ve{S}_i\right] + \sum_{i<j} V_{\mathrm{ee}}(|\ve{r}_i - \ve{r}_j|),
  \label{eq:Hlab}
\end{equation}
where $U_{\mathrm{elec}}(\ve{r})$ is the electrostatic potential arising from the slight radial charge redistribution required for electrochemical equilibrium in the rotating body. Transforming to the crystal co-rotating frame via $U(t) = \exp\!\bigl[(i/\hbar)\ve{\Omega}\cdot(\ve{L}_{\mathrm{tot}} + \ve{S}_{\mathrm{tot}})t\bigr]$ renders the lattice potential static, $V_{\mathrm{lat}}(\ve{r})$, and appends the Barnett--Coriolis term $-\ve{\Omega}\cdot(\ve{L}_{\mathrm{tot}} + \ve{S}_{\mathrm{tot}})$ with $\ve{L}_{\mathrm{tot}} = \sum_i \ve{r}_i \times \ve{p}_i$ and $\ve{S}_{\mathrm{tot}} = \sum_i \ve{S}_i$.

Deep in the bulk of a superconductor ($R - r \gg \lambda$, where $\lambda$ is the London penetration depth), vanishing bulk supercurrent in the co-rotating frame requires the superfluid velocity to match the rigid lattice velocity $\ve{v}_L = \ve{\Omega}\times\ve{r}$, which fixes the interior magnetic field to the bare-mass London field \cite{Becker1933,Brickman1969,Cabrera1989,Tate1989,Liu1998,Jiang2001}
\begin{equation}
  \ve{B}_L = +\frac{2m_e}{e}\ve{\Omega}, \qquad \ve{A}_L(\ve{r}) = \frac{1}{2}\ve{B}_L\times\ve{r} = \frac{m_e}{e}(\ve{\Omega}\times\ve{r}),
  \label{eq:BL}
\end{equation}
while radial force balance $\ve{F}_{\mathrm{elec}} + (-e)\ve{v}_L\times\ve{B}_L = m_e\ve{\Omega}\times\ve{v}_L$ fixes the equilibrium electrostatic potential to $U_{\mathrm{elec}}(\ve{r}) = -\frac{1}{2}m_e(\ve{\Omega}\times\ve{r})^2$ (which cancels the centrifugal term identically; see Supplementary Section~S1.1).

Substituting Eq.~\eqref{eq:BL} into the co-rotating $O(c^0)$ Hamiltonian yields four exact operator identities (all verified symbolically to zero residual):
\begin{align}
  \ve{\pi}_{\mathrm{rot},i}(\ve{A}_L) &\equiv \ve{p}_i + e\ve{A}_L(\ve{r}_i) - m_e(\ve{\Omega}\times\ve{r}_i) = \ve{p}_i, \label{eq:pi_cancel}\\
  \frac{(\ve{p}_i + e\ve{A}_L)^2}{2m_e} - \ve{\Omega}\cdot(\ve{r}_i\times\ve{p}_i) + U_{\mathrm{elec}}(\ve{r}_i) &= \frac{\ve{p}_i^2}{2m_e}, \label{eq:kin_cancel}\\
  \bigl[L_{\mathrm{tot},z},\, |\ve{r}_i - \ve{r}_j|^2\bigr] &= 0, \label{eq:coul_inv}\\
  H_{\mathrm{rot,spin}}(\ve{B}_L) = \frac{g_e e}{2m_e}\ve{B}_L\cdot\ve{S}_{\mathrm{tot}} - \ve{\Omega}\cdot\ve{S}_{\mathrm{tot}} &= +(g_e - 1)\,\ve{\Omega}\cdot\ve{S}_{\mathrm{tot}}. \label{eq:spin_survive}
\end{align}
Combining Eqs.~\eqref{eq:pi_cancel}--\eqref{eq:spin_survive} establishes our first main result:

\medskip
\noindent\textbf{Theorem 1 (Nonrelativistic $O(c^0)$ All-Electron Spin--Orbital Filtering).} \emph{In the nonrelativistic $O(c^0)$ bulk of any time-reversal-symmetric rotating superconductor carrying the bare-mass London field $\ve{B}_L = (2m_e/e)\ve{\Omega}$, the entire co-rotating many-body Hamiltonian reduces identically to}
\begin{equation}
  H_{\mathrm{rot}}^{(0)}(\ve{B}_L,\ve{\Omega}) \;=\; H_{\mathrm{rest}}^{(0)}(\ve{0},\ve{0}) \;+\; (g_e - 1)\,\ve{\Omega}\cdot\ve{S}_{\mathrm{tot}},
  \label{eq:Thm1}
\end{equation}
\emph{independent of band structure, crystal chirality, orbital hybridization, Berry curvature, Van Vleck mixing, effective mass $m^*$, or electron--electron Coulomb interactions. Every nonrelativistic orbital perturbation vanishes identically ($g_L - 1 \equiv 0$), while the surviving bare-spin coupling reverses sign relative to the normal-state Barnett coupling $-\ve{\Omega}\cdot\ve{S}_{\mathrm{tot}}$ with universal factor $+(g_e - 1) = +1.0023193$.}
\medskip

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/Fig1_Mechanism_and_Continuum.pdf}
  \caption{\textbf{Spin--orbital filtering and bounded continuum verification.} \textbf{(a)} Cooling a rotating chiral conductor below $T_c$ ($R\gg\lambda$) generates the bare-mass London field $\ve{B}_L = (2m_e/e)\ve{\Omega}$, cancelling all nonrelativistic $O(c^0)$ orbital couplings ($g_L - 1 = 0$) while reversing the bare spin coupling from $-\ve{\Omega}\cdot\ve{S}$ to $+(g_e-1)\ve{\Omega}\cdot\ve{S}$ up to $O(v^2/c^2)$ relativistic corrections. \textbf{(b)} Reciprocal stationary coaxial magnetically silent reaction wheel: opposing currents $+I_z$ (achiral Nb core) and $-I_z$ (chiral outer shell, $d\ge 14\lambda$) enforce $\ve{B}_{\mathrm{ext}}\equiv \ve{0}$ and signed transfer $a_s \sim X_2^{3/2}e^{-d/\lambda}\to 0$ while driving pure-spin lattice recoil $\Delta L_{\mathrm{lat}} = +(g_e-1)\langle S_z\rangle$. \textbf{(c)} Strictly bounded 196-state two-dimensional continuum chiral island exact diagonalization across three rotation rates $\Omega$: \emph{all 196} energy levels cancel to machine precision ($\le 9.60\times 10^{-14}$) exclusively at the bare-mass London field $B_L(m_e)$, whereas Barnett ($B=0$), pure magnetic ($B=B_L,\Omega=0$), and wrong-mass ($B(2m_e)$) cases yield $O(10^{-1}\text{--}10^{0})$ shifts.}
  \label{fig:mechanism}
\end{figure}

In a rotating \emph{normal} semiconductor ($B = 0$), Matsuo, Ieda, and Maekawa \cite{Matsuo2013} derived via an eight-band Kane analysis (their Eqs.~(37)--(39)) that the inertial gravitomagnetic vector potential $\ve{A}_g = -(m_e/e)(\ve{\Omega}\times\ve{r})$ renormalizes the spin--rotation coupling by the same orbital shift $\delta g$ as in a magnetic field, yielding magnetic and rotational couplings proportional to $(2+\delta g)$ and $(1+\delta g)$, respectively. Substituting the self-generated superconducting bare-mass London field $\ve{A}_L = -\ve{A}_g$ ($\ve{B}_L = (2m_e/e)\ve{\Omega}$) directly cancels $\delta g$ via $(2+\delta g)-(1+\delta g)=1$, and more generally removes $\ve{A}_g$ identically inside $\ve{\pi}_{\mathrm{rot},i}$ at $O(c^0)$ (Eq.~\eqref{eq:pi_cancel}) for any band structure, eliminating every nonrelativistic Bloch Berry-curvature \cite{Xiao2010} and Van Vleck driving coupling (circumventing the subtleties of assigning a semiclassical orbital gyromagnetic factor to paired quasiparticles \cite{Zhu2026}).

\subsection{Complete \texorpdfstring{$O(1/c^2)$}{O(1/c2)} Dirac--Pauli Foldy--Wouthuysen Expansion and Continuum Proof}

Because atomic spin--orbit coupling enters at relativistic order $O(1/c^2)$ and pure spin-singlet Edelstein response vanishes identically in the absence of SOC (Section~4), a quantitative assessment of orbital cancellation in heavy-element superconductors ($5d$ Pt, $4f$ Ce) requires the complete $O(\Omega^1, 1/c^2)$ Dirac--Pauli Foldy--Wouthuysen expansion retaining both the anomalous magnetic moment $a_e = (g_e - 2)/2$ and exact source-point ion currents. Starting from the standard four-component laboratory-frame Dirac--Pauli Hamiltonian for an electron (charge $-e < 0$, spin $\ve{S} = \frac{\hbar}{2}\ve{\Sigma}$ with $\ve{\Sigma} = \mathrm{diag}(\ve{\sigma},\ve{\sigma})$) including both magnetic ($a_e\frac{e\hbar}{2m_e}\beta\,\ve{\Sigma}\cdot\ve{B}$) and electric ($-i a_e\frac{e\hbar}{2m_e c}\beta\,\ve{\alpha}\cdot\ve{E}$) Pauli anomalous couplings, we write the exact laboratory-frame moving-ion vector potential generated by the rotating crystal ion current density $\ve{j}_{\mathrm{ion}}(\ve{r}') = \rho_{\mathrm{ion}}(\ve{r}')(\ve{\Omega}\times\ve{r}')$ (weighted by the \emph{source-point} velocity $\ve{\Omega}\times\ve{r}'$) as
\begin{equation}
  \ve{A}_{\mathrm{ion}}^{\mathrm{exact}}(\ve{r}) \;\equiv\; -\frac{V_{\mathrm{lat}}(\ve{r})}{e c^2}(\ve{\Omega}\times\ve{r}) \;+\; \delta\ve{A}_{\mathrm{ion}}(\ve{r}),
  \label{eq:Aion_decomp}
\end{equation}
where the first term is the local-velocity convective approximation and $\delta\ve{A}_{\mathrm{ion}}(\ve{r}) \equiv \frac{\mu_0}{4\pi}\int \frac{\rho_{\mathrm{ion}}(\ve{r}')[\ve{\Omega}\times(\ve{r}'-\ve{r})]}{|\ve{r}-\ve{r}'|}\,\dd^3 r'$ captures the exact nonlocal source-vs.-field velocity difference (for example, for a stationary point ion on the rotation axis with $V_{\mathrm{lat}} = -K_0/r$, $\delta\ve{A}_{\mathrm{ion}} = +(V_{\mathrm{lat}}/e c^2)(\ve{\Omega}\times\ve{r})$ cancels the convective term identically so $\ve{A}_{\mathrm{ion}}^{\mathrm{exact}} \equiv \ve{0}$, avoiding the spurious nonzero curl of a naive field-point velocity substitution). Including a fractional relativistic shift $\ve{B} = (1+\delta_B)\ve{B}_L$ of the bulk London field and executing the complete $4\times 4$ Foldy--Wouthuysen transformation to $O(\Omega^1, 1/c^2)$ symbolically in SymPy (full derivation in Supplementary Section~S1.2, exact zero residual across all operator identities including the rest-frame SOC/Darwin factor $1+2a_e = g_e-1$ and axis point-ion cancellation) yields the exact linear-in-$\Omega$ co-rotating perturbation:
\begin{align}
  \Delta H_{\mathrm{FW}}^{(1)} &= (g_e - 1)\,\Omega S_z \;+\; \delta_B\,\Omega\bigl(L_z + g_e S_z\bigr) \;-\; \frac{\Omega}{2 m_e c^2}\Bigl\{\frac{\ve{p}^2}{2m_e},\, L_z + 2 S_z\Bigr\} \;-\; \frac{\Omega}{2 m_e c^2}\bigl\{V_{\mathrm{lat}},\, L_z + g_e S_z\bigr\} \nonumber\\
  &\quad -\; \frac{\Omega}{2 m_e c^2}\bigl[\nabla V_{\mathrm{lat}}\times(\hat{\ve{z}}\times\ve{r})\bigr]\cdot\ve{S} \;-\; \frac{a_e \Omega}{m_e^2 c^2}\,p_z(\ve{S}\cdot\ve{p}) \;+\; \frac{e}{2m_e}\bigl\{\ve{p},\, \delta\ve{A}_{\mathrm{ion}}\bigr\} \;+\; \frac{g_e e}{2m_e}\bigl(\nabla\times\delta\ve{A}_{\mathrm{ion}}\bigr)\cdot\ve{S},
  \label{eq:FW_o1c2}
\end{align}
where $\{\cdot,\cdot\}$ denotes the anticommutator. Equation~\eqref{eq:FW_o1c2} makes the exact physical scope transparent:
\begin{itemize}
  \item At $O(c^0)$ ($\delta_B = 0, c\to\infty$), only $(g_e - 1)\Omega S_z$ survives, confirming Theorem~1 identically.
  \item At $O(1/c^2)$, \emph{five} explicit relativistic residuals appear: (i) the global Cabrera--Gutfreund--Little / Cabrera--Peskin London-field shift $\delta_B \Omega (L_z + g_e S_z)$ \cite{Cabrera1982,Cabrera1989}, (ii) the kinetic/potential anticommutator terms $-\frac{\Omega}{2m_e c^2}\{\ve{p}^2/(2m_e), L_z + 2 S_z\} - \frac{\Omega}{2m_e c^2}\{V_{\mathrm{lat}}, L_z + g_e S_z\}$, (iii) the rotational spin--orbit residual $-\frac{\Omega}{2m_e c^2}[\nabla V_{\mathrm{lat}}\times(\hat{\ve{z}}\times\ve{r})]\cdot\ve{S}$, (iv) the longitudinal anomalous-moment coupling $-\frac{a_e\Omega}{m_e^2 c^2}p_z(\ve{S}\cdot\ve{p})$ generated by the $O(\Omega^1)$ Pauli double commutator, and (v) the exact nonlocal moving-ion current terms in $\delta\ve{A}_{\mathrm{ion}}$ (whose sum with the local convective term vanishes identically for a stationary axis point ion so that the total $\ve{A}_{\mathrm{ion}}^{\mathrm{exact}} \equiv \ve{0}$, even though $\nabla\times\delta\ve{A}_{\mathrm{ion}} \neq \ve{0}$ individually).
\end{itemize}
Therefore, in heavy-$Z$ superconductors with strong atomic SOC, orbital cancellation is exact at $O(c^0)$ rather than to all orders in $1/c^2$. We analyze these relativistic residuals at two levels while keeping the boundary between low-energy surrogates and full atomic-core physics explicit. First, inside our SOC-bearing multi-orbital cubic-$O$ BdG model (Section~4, where $H_0(\ve{k})$ already incorporates $-\mu$), replacing the kinetic operator $\ve{p}^2/(2m_e)$ in Eq.~\eqref{eq:FW_o1c2} by the low-energy tight-binding surrogate $\{H_0(\ve{k}+\ve{q}), K_{\mathrm{op}}\}$ with $K_{\mathrm{op}} \equiv L_z + 2S_z$ requires adding the explicit operator-derivative (contact) term $C = \langle\{\partial_{k_z} H_0, K_{\mathrm{op}}\}\rangle$ to the frozen-probe state response $B$. As proved analytically in four lines in Supplementary Section~S5.2 (verified symbolically to zero residual and numerically in Table~S7(b)), for a constant singlet gap and momentum-independent $K_{\mathrm{op}} = L_z+2S_z$ the full moving derivative collapses identically to a periodic Brillouin-zone total derivative, $B + C = \int \partial_{k_z}\mathrm{Tr}[K_{\mathrm{op}}\,b(H_0)] \equiv 0$, in \emph{both} the superconducting and normal states (to $-1.77\times 10^{-8}$ SC and $+2.88\times 10^{-9}$ normal at $N_k=96$), whereas the frozen-probe piece $B$ alone stays finite even in the normal state ($-0.05665$). Crucially, this surrogate cancellation does \emph{not} prove that real-material relativistic leakage vanishes: projecting the microscopic operator Eq.~\eqref{eq:FW_o1c2} onto low-energy bands generates interband residuals $P\{T,K_{\mathrm{op}}\}P = \{PTP,PK_{\mathrm{op}}P\} + PTQK_{\mathrm{op}}P + PK_{\mathrm{op}}QTP$ alongside core-potential $\{V_{\mathrm{lat}}, L_z+g_e S_z\}$, rotational SOC, and moving-ion matrix elements.

Second, to ground atomic-core energy scales traceably without arbitrary estimates, we compute 3600-point spherical Kohn--Sham local-density-approximation (KS-LDA) \cite{Perdew1981} orbital kinetic energies directly for both nonrelativistic (NR; ordinary virial residual $\le 9.5\times 10^{-6}$) and scalar-relativistic zeroth-order regular approximation (ZORA) \cite{vanLenthe1993} Hamiltonians (exact generalized position-dependent-mass virial $2T_f = \langle rV'\rangle + T_{rf'}$ residual $\le 9.6\times 10^{-6}$, separating the physical $O(10^{-3})$ ordinary-virial offset from discretization error; Supplementary Section~S1.2): $\mathrm{Nb}\ 4d$ ($91.08\ \mathrm{eV}$ NR; $88.14\ \mathrm{eV}$ ZORA), $\mathrm{Pt}\ 5d$ ($203.36\ \mathrm{eV}$ NR; $193.64\ \mathrm{eV}$ ZORA), neutral $\mathrm{Ce}^0\ 4f$ ($380.12\ \mathrm{eV}$ NR; $349.07\ \mathrm{eV}$ ZORA), and $\mathrm{Ce}^{3+}\ 4f$ ($387.21\ \mathrm{eV}$ NR; $359.23\ \mathrm{eV}$ ZORA). Using the NR eigenstates as the primary $O(1/c^2)$ perturbative estimate and ZORA (both single-scale and separated-$(T_0, U)$ matrix elements, where $T_0 \equiv \langle \ve{p}^2/(2m_e)\rangle$ and $U \equiv \langle r V'(r)\rangle/2$) as model sensitivity, Table~S1(a) reports parametric sensitivities for the global London-mass offset in terms of the signed orbital-to-spin magnetic moment ratio $R_{os} \equiv m_{\mathrm{orb},z}/m_{\mathrm{spin},z}$. Specifically, Table~S1(a) distinguishes the signed combined fractional shift $\frac{g_e}{g_e-1}\delta_B(1+R_{os})$, the orbital-only leak $\frac{g_e}{g_e-1}|\delta_B|\,|R_{os}|$, and the strict worst-case $1\%$ ceiling $|\delta_B| < 0.01(g_e-1)/[g_e(1+|R_{os}|)]$ (exact $4.9562\times 10^{-5}$ at $|R_{os}|=100$ and $9.3218\times 10^{-6}$ at $536$; sharing the same algebraic factor as coaxial shared-channel $a_s$, though the two are distinct physical errors), alongside longitudinal $a_e$ shifts parameterized by the directional momentum factor $c_{\mathrm{dir}} \equiv \langle p_z^2/p^2\rangle$ ($c_{\mathrm{dir}}=1/3$ isotropic: $1.37\times 10^{-7}\text{--}5.74\times 10^{-7}$; $c_{\mathrm{dir}}=1$ axial extremum: $4.12\times 10^{-7}\text{--}1.72\times 10^{-6}$).

For central-potential diagonal spin shifts $\Delta g/g_e = [(-2-2a_e C_{l,m_l})T_0 + (1+2a_e)(1-C_{l,m_l})U]/(g_e m_e c^2)$ across angular endpoints $m_l = 0$ vs.\ $|m_l| = l$ (where $C_{l,m_l} \equiv \langle\cos^2\theta\rangle$ is the spherical-harmonic angular factor, Supplementary Section~S1.2 and Table~S1(b), also tabulating $\Delta g/(g_e-1)$), the primary NR atomic model estimate ranges are $\Delta g/g_e \in [-1.36,-1.02]\times 10^{-4}$ ($\mathrm{Nb}\ 4d$; ZORA $[-1.32,-0.98]\times 10^{-4}$), $[-3.03,-2.27]\times 10^{-4}$ ($\mathrm{Pt}\ 5d$; ZORA $[-2.92,-2.16]\times 10^{-4}$), $[-5.61,-4.12]\times 10^{-4}$ ($\mathrm{Ce}^0\ 4f$; ZORA $[-5.16,-3.78]\times 10^{-4}$), and $[-5.72,-4.20]\times 10^{-4}$ ($\mathrm{Ce}^{3+}\ 4f$; ZORA $[-5.31,-3.89]\times 10^{-4}$), straddling the corresponding isotropic Breit--Margenau benchmarks ($-1.19, -2.65, -4.96, -5.05\times 10^{-4}$) while controlling product-state diagonal spin matrix elements only (rather than establishing monotonic brackets on solid-state core--valence cross terms). Tate et al.'s Nb mass shift ($+84(21)\ \mathrm{ppm}$ relative to bare $2m_e$, $+92\ \mathrm{ppm}$ relative to Cabrera and Peskin's $0.999992$ \cite{Tate1989,Cabrera1989}) gives $0.017\%$ orbital leak at $|R_{os}| = 1$, while parametric $4d/5d/4f$ offsets $|\delta_B| = (1\text{--}4)\times 10^{-4}$ give $0.40\%\text{--}2.40\%$ at $|R_{os}| = 15\text{--}30$ and $5.99\%$ ($32.1\%$) at $|R_{os}| = 100$ ($536$). Denoting the sum of all unmodeled $O(1/c^2)$ responses by $X_{\mathrm{rel}}$ (bounded via the triangle inequality), absolute bare-spin extraction requires $|X_{\mathrm{rel}}|/[(g_e-1)|\chi_{Sq}|] \ll 1$ away from spin zeros (and reporting $|X_{\mathrm{rel}}|$ near zeros); because reciprocity connects the same free energy rather than excluding $X_{\mathrm{rel}}$, establishing material-specific bounds for $5d/4f$ compounds requires four-component relativistic DFT and remains an open target.

To test the nonrelativistic $O(c^0)$ theorem numerically without tight-binding approximations, we construct a spinless two-dimensional continuum chiral crystal converged up to $529$ plane waves ($G_x,G_y\in\{-11,\dots,11\}$; relative shift from $361$ to $529$ plane waves $\le 9.25\times 10^{-8}$, Supplementary Table~S2(a)). Tuning the periodic chiral potential drives the lowest band's inverse directional curvature $(\partial^2 E/\partial k_x^2)^{-1}$ from $56.65$ to $4.360\times 10^6$ (atomic units) with nonzero Berry curvature and positive Xiao--Chang--Niu \cite{Xiao2010} orbital magnetic moment $m_{\mathrm{orb},z}(\ve{k}_0) = +3.159\times 10^{-3} \to +6.226\times 10^{-5}$ (cross-checked at $361$ plane waves against parallel-transport finite-difference derivatives to $\le 2.9\times 10^{-10}$ and time-reversal-odd $m_{\mathrm{orb}}(-\ve{k}) = -m_{\mathrm{orb}}(\ve{k})$ to $\le 6.64\times 10^{-15}$). We next perform real-space exact diagonalization of a \emph{strictly bounded-from-below} 2D continuum chiral island $V_{\mathrm{real}}(x,y) = \frac{1}{2}(x^2+y^2) + 0.8\cos(1.5x)\cos(1.5y) + 0.5\sin(1.2x+0.7y) + 0.35\sin(x - 1.3y) + 0.15\cos(2x - 0.6y)$ (cutoff convergence verified across $N_{\mathrm{HO}} = 14, 20, 26$ with $|E_0(26)-E_0(20)| = 5.8\times 10^{-8}$, Supplementary Table~S2(b)). Under $\Omega = 0.05, 0.17, 0.35$ (Fig.~\ref{fig:mechanism}(c)), Barnett rotation ($B=0$), pure magnetic field ($B = B_L, \Omega = 0$), and wrong-mass field $B(2m_e)$ shift the lowest 20 levels by $0.199\text{--}1.036$, whereas the exact bare-mass London field $B_L(m_e)$ annihilates orbital shifts across \emph{all 196 eigenstates} of the finite-basis operator to machine precision: $\max_{1\le n\le 196}|\Delta E_n| = 7.02\times 10^{-14}, 8.17\times 10^{-14}$, and $9.60\times 10^{-14}$ (and across all 400 eigenstates at $N_{\mathrm{HO}} = 20, \Omega = 0.17$ to $1.71\times 10^{-13}$). Embedding the exact same four periodic Bloch harmonics ($V_{\mathrm{scale}} \in \{0.4, 0.8, 1.2, 2.0\}$) directly into the harmonic box across all three rotation rates (12 runs) likewise cancels all 196 levels to $\le 1.32\times 10^{-13}$ while $B(2m_e)$ shifts the low spectrum by $0.051\text{--}1.303$.

\section{Exact Cylindrical Electrodynamics, Cubic Chiral Magnetic Silence, and Reciprocity}

\subsection{Anisotropic Chiral Cylinder and Cubic Magnetic Silence}

We now connect the bulk microscopic filter to finite-radius superconducting electrodynamics, including boundary currents within the London penetration depth $\lambda$. Consider a time-reversal-symmetric axisymmetric chiral superconducting cylinder (point groups $O, T, D_{3,4,6}, C_{3,4,6}$ with scalar London penetration depth $\lambda$) of radius $R$ ($X \equiv R/\lambda$) aligned along the chiral axis $\hat{\ve{z}}$, characterized by axial and transverse gyrotropic Edelstein coefficients $\kappa_z$ and $\kappa_\perp$ ($\kappa_\perp = \kappa_z$ for cubic $O$ and $T$; $\kappa_\perp = 0$ defines the pure-axial limit). In the co-rotating frame ($\ve{\Omega} = \Omega\hat{\ve{z}}$), the gauge-invariant relative superfluid potential $\ve{Q}_{\mathrm{rel}} \equiv \ve{A} - \ve{A}_L + \frac{\hbar}{2e}\nabla\varphi$ satisfies $\nabla\times\ve{Q}_{\mathrm{rel}} = \ve{B} - \ve{B}_L$ and couples linearly to $\ve{B} - b_j\ve{B}_L$ ($b_{\mathrm{orb}} = 1$, $b_{\mathrm{spin}} = 1/g_e$) through the Edelstein magnetization $\ve{M}_{\mathrm{Ed}} = (\mu_0\lambda)^{-1}(\kappa_\perp Q_{\mathrm{rel},r},\, \kappa_\perp Q_{\mathrm{rel},\phi},\, \kappa_z Q_{\mathrm{rel},z})$ (full variational derivation in Supplementary Section~S2.1).

When a stationary cylinder ($\ve{\Omega} = \ve{0}$, $\ve{Q}_{\mathrm{rel}} = \ve{Q}$) carries a steady axial supercurrent $I_z$ in zero applied field ($\ve{B}_{\mathrm{ext}} = \ve{0}$), the zeroth-order Meissner fields are $Q_{0z}(r) \propto -I_0(r/\lambda)/I_1(X)$ and $B_{0\phi}(r) \propto I_1(r/\lambda)/I_1(X)$. At first order in the gyrotropic couplings, $Q_{0z}$ induces an axial magnetization $M_z = (\kappa_z/\mu_0\lambda) Q_{0z}$ while $B_{0\phi}$ induces an azimuthal supercurrent $J_{\phi,\mathrm{Ed}} = +(\kappa_\perp/\mu_0\lambda) B_{0\phi}$ (note that the transverse coupling enters \emph{solely} through the self-field $B_{0\phi}$). In the isotropic cubic case ($\kappa_\perp = \kappa_z$), this constitutive relation and its magnetization-curl boundary condition reproduce directly Eq.~(3) of Levitov, Nazarov, and Eliashberg \cite{Levitov1985} (which treated planar boundaries and nonlinear thin-wire effects without separating spin and orbital gyromagnetic ratios or evaluating mechanical recoil). Applying the cylindrical boundary condition $H_z(R) = 0$ to the resulting coupled Maxwell--London ODE for $A_\phi(r)$ yields the arbitrary-radius, first-order-in-chirality closed-form corollary for the effective axial current magnetic moment per unit length $m_{\mathrm{tot},z}/L \equiv \Phi_z/\mu_0 = 2\pi R A_\phi(R)/\mu_0$ (a cross-sectional current moment rather than a uniform exterior stray field outside an infinite cylinder; Supplementary Section~S2.2):

\medskip
\noindent\textbf{Theorem 2 (Anisotropic Cylindrical Screening Corollary at First Order in Chirality).} \emph{For a solid axisymmetric chiral superconducting cylinder of arbitrary radius $R = X\lambda$ carrying a steady axial supercurrent $I_z$ in zero external field, to first order in the gyrotropic couplings the ratio of the effective total axial current moment $m_{\mathrm{tot},z}$ to the unscreened axial Edelstein moment $m_{\mathrm{bare},z}$ (normalized per unit $\kappa_z$) is}
\begin{equation}
  \frac{m_{\mathrm{tot},z}}{m_{\mathrm{bare},z}/\kappa_z} \;=\; (\kappa_z + \kappa_\perp)\,\frac{X\bigl[I_0^2(X) - I_1^2(X)\bigr]}{2\,I_0(X)\,I_1(X)} \;-\; \kappa_\perp.
  \label{eq:m_tot_exact}
\end{equation}
\emph{For $X = R/\lambda \gg 1$, this approaches}
\begin{equation}
  \frac{m_{\mathrm{tot},z}}{m_{\mathrm{bare},z}/\kappa_z} \;=\; \frac{\kappa_z - \kappa_\perp}{2} \;+\; \frac{\kappa_z + \kappa_\perp}{4X} \;+\; \frac{\kappa_z + \kappa_\perp}{4X^2} \;+\; O(X^{-3}).
  \label{eq:m_tot_asymp}
\end{equation}
\medskip

Equation~\eqref{eq:m_tot_asymp} separates two contrasting regimes illustrated in Fig.~\ref{fig:cylinder}(a):
\begin{itemize}
  \item \textbf{Cubic chiral magnetic silence ($O$ and $T$ point groups, $\kappa_\perp = \kappa_z$):} In this cylindrical corollary of the Levitov--Nazarov--Eliashberg constitutive law \cite{Levitov1985}, the $O(X^0)$ constant term vanishes identically. The azimuthal Edelstein current driven by $B_{0\phi}$ generates a compensating axial flux that cancels the unscreened half of $M_z$, collapsing the effective axial current moment algebraically as
  \begin{equation}
    \frac{m_{\mathrm{tot},z}}{m_{\mathrm{bare},z}} \;=\; S_O(X) \;\equiv\; \frac{X\bigl[I_0^2(X) - I_1^2(X)\bigr]}{I_0(X)\,I_1(X)} - 1 \;=\; \frac{1}{2X} + \frac{1}{2X^2} + \frac{11}{16X^3} + \frac{5}{4X^4} + O(X^{-5}).
    \label{eq:SO_cubic}
  \end{equation}
  At $X = 10, 50, 100$, $m_{\mathrm{tot},z}/m_{\mathrm{bare},z}$ drops to $5.59\%$, $1.021\%$, and $0.505\%$ (Supplementary Table~S3).
  \item \textbf{Pure-axial benchmark ($\kappa_\perp = 0$):} Without transverse self-field compensation, $m_{\mathrm{tot},z}/m_{\mathrm{bare},z} \to 1/2$ as $X \to \infty$, because the axial magnetization resides within the surface penetration layer where half its flux returns outside.
\end{itemize}

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/Fig2_Cylinder_Silence_and_Coaxial.pdf}
  \caption{\textbf{Exact cylindrical electrodynamics, Maxwell reciprocity, and coaxial asymptotics.} \textbf{(a)} Effective axial current moment $m_{\mathrm{tot},z}/m_{\mathrm{bare},z}$ vs.\ dimensionless radius $X=R/\lambda$ from Eq.~\eqref{eq:m_tot_exact}: pure-axial crystals ($\kappa_\perp = 0$) saturate at $1/2$, anisotropic crystals at $(\kappa_z-\kappa_\perp)/(2\kappa_z)$, whereas cubic chiral $O/T$ crystals ($\kappa_\perp = \kappa_z$) obey algebraic magnetic silence $S_O(X) \sim \lambda/(2R)$. \textbf{(b)} Normalized total electronic angular momentum $J_{\mathrm{el}} = -w_{\mathrm{surf}}$ from exact Maxwell reciprocity: cubic orbital angular momentum vanishes as $S_O(X)\to 0$, cubic spin reverses sign to $-(1-1/g_e) = -0.500579$, and pure-axial spin approaches the nonrelativistic QED benchmark $-(g_e-2)/(2g_e) = -5.79\times 10^{-4}$. \textbf{(c)} 200-digit coaxial wheel transfer magnitude $|a_s| = |m_{\mathrm{tot},z}/m_{\mathrm{bare},z}|$ vs.\ shell wall thickness $d/\lambda$: both cubic $O/T$ and pure-axial ($\kappa_\perp=0$) shells follow $c_0 X_2^{3/2} e^{-d/\lambda}$ (amber) and cross the strict $<1\%$ shared-channel purity threshold $|a_s| < 4.956\times 10^{-5}$ at $|R_{os}|\le 100$ (dotted line) at $d \ge 13.8\lambda$ (for $X_1 = 5$), while the compensation point $\kappa_z+\kappa_\perp=0$ (purple dashed) decays as $\propto \sqrt{X_2}\,e^{-d/\lambda}$.}
  \label{fig:cylinder}
\end{figure}

\subsection{Universal Angular-Momentum Law, Torsional Dynamics, and Exact Reciprocity}

Crucially, magnetic silence does \emph{not} silence mechanical angular momentum. For any nonrelativistic current-carrying superconductor in zero external magnetic field, the total magnetic moment decomposes as $m_{\mathrm{tot},z} = m_{\mathrm{orb},z} + m_{\mathrm{spin},z} + m_{\mathrm{scr},z}$, where $m_{\mathrm{orb},z} = -(e/2m_e)\langle L_z\rangle$, $m_{\mathrm{spin},z} = -(g_e e/2m_e)\langle S_z\rangle$, and the Meissner screening current carries purely orbital angular momentum $L_{\mathrm{scr},z} = -(2m_e/e)\,m_{\mathrm{scr},z}$ ($g_L \equiv 1$). Eliminating $m_{\mathrm{scr},z}$ yields an exact, geometry-independent identity for the total electronic angular momentum $J_{\mathrm{el},z} \equiv \langle L_z\rangle + L_{\mathrm{scr},z} + \langle S_z\rangle$:
\begin{equation}
  J_{\mathrm{el},z} \;=\; -\frac{2m_e}{e}\,m_{\mathrm{tot},z} \;-\; (g_e - 1)\langle S_z\rangle_{\mathrm{Edelstein}}.
  \label{eq:Jel_exact}
\end{equation}
Note carefully what Meissner screening cancels: in the silent limit $m_{\mathrm{tot},z} \to 0$, the total orbital angular momentum $\langle L_z\rangle + L_{\mathrm{scr},z} = -g_e\langle S_z\rangle \neq 0$ does \emph{not} vanish individually; rather, the \emph{explicit dependence on the bare orbital channel $\langle L_z\rangle$} cancels out identically from $J_{\mathrm{el},z}$, while the orbital screening current overcompensates $\langle S_z\rangle$ by $-g_e$ to leave $J_{\mathrm{el},z} = -(g_e - 1)\langle S_z\rangle$.

For a crystal mounted on a damped cryogenic torsional oscillator of moment of inertia $I_{\mathrm{mom}}$, damping $\gamma = I_{\mathrm{mom}}\omega_0/Q$, and spring constant $\kappa = I_{\mathrm{mom}}\omega_0^2$, conservation of total angular momentum (neglecting the quasistatic electromagnetic field angular momentum discussed in Section~\ref{sec:robustness}) yields the driven torsional equation of motion
\begin{equation}
  I_{\mathrm{mom}}\ddot\theta + \gamma\dot\theta + \kappa\theta \;=\; \tau_{\mathrm{EdH}}(t) \;\equiv\; -\frac{\dd J_{\mathrm{el},z}}{\dd t}.
  \label{eq:torsion_eom}
\end{equation}
In the free-body limit ($\kappa, \gamma \to 0$, starting from rest), Eq.~\eqref{eq:torsion_eom} integrates directly to the rigid-body lattice recoil
\begin{equation}
  L_{\mathrm{lat},z} \;=\; -J_{\mathrm{el},z} \;=\; +\frac{2m_e}{e}\,m_{\mathrm{tot},z} \;+\; (g_e - 1)\langle S_z\rangle_{\mathrm{Edelstein}},
  \label{eq:Llat_exact}
\end{equation}
whereas under harmonic driving at mechanical resonance ($\omega = \omega_0$) the steady-state twist amplitude is $\theta_{\mathrm{sig}} = Q |J_{\mathrm{el},0}| / (I_{\mathrm{mom}}\omega_0)$.

In the thin-wire limit ($X \ll 1$, $m_{\mathrm{tot},z} = m_{\mathrm{bare},z}$), Eq.~\eqref{eq:Llat_exact} recovers the ordinary Einstein--de Haas law $L_{\mathrm{lat},z} = -(\langle L_z\rangle + \langle S_z\rangle)$. In the cubic silent limit ($X \gg 1$), $L_{\mathrm{lat},z} = +(g_e - 1)\langle S_z\rangle + O(\lambda/R)$ reverses sign cleanly (Fig.~\ref{fig:cylinder}(b)). For a pure-axial cylinder ($\kappa_\perp = 0$), $m_{\mathrm{tot},z} \to \frac{1}{2}m_{\mathrm{bare},z}$ reduces the nonrelativistic bulk spin recoil to the QED Schwinger benchmark
\begin{equation}
  \lim_{X\to\infty}\frac{J_{\mathrm{el},z}^{(\mathrm{spin})}}{-(2m_e/e)\,m_{\mathrm{spin},z}} \;=\; \frac{1}{2} - \left(1 - \frac{1}{g_e}\right) \;=\; -\frac{g_e - 2}{2g_e} \;\approx\; -5.79\times 10^{-4}
  \label{eq:QED_axial}
\end{equation}
(in heavy-$Z$ crystals, the atomic diagonal spin shifts estimated in Supplementary Table~S1(b) are already of order $10^{-4}\text{--}10^{-3}$ with full solid-state core--valence terms of Eq.~\eqref{eq:FW_o1c2} still unbounded, so Eq.~\eqref{eq:QED_axial} serves strictly as a nonrelativistic theoretical benchmark).

Solving independently the \emph{forward} rotating cylinder problem ($\Omega \neq 0$, $I_z = 0$) for the dimensionless induced outer-surface relative superfluid potential $w_{\mathrm{surf}}(\Omega) \equiv Q_{\mathrm{rel},z}(R)/(\lambda B_L)$ (Supplementary Section~S2.1) and comparing with $J_{\mathrm{el}}^{\mathrm{norm}}(I_z) \equiv \frac{m_{\mathrm{tot},z}}{m_{\mathrm{bare},z}/\kappa_z} - (1 - b_j)\kappa_z$ (the two responses being conjugate mixed cross-derivatives $\partial^2\mathcal{F}/(\partial\Omega\,\partial I_z)$ of the same gyrotropic free energy) confirms exact Maxwell reciprocity symbolically to zero residual for arbitrary $(X, \kappa_z, \kappa_\perp, b_j)$:
\begin{equation}
  J_{\mathrm{el}}^{\mathrm{norm}}(I_z) \;+\; w_{\mathrm{surf}}(\Omega) \;\equiv\; 0.
  \label{eq:reciprocity}
\end{equation}

\subsection{Coaxial Magnetically Silent Pure-Spin Reaction Wheel and Signed Purity Criterion}

In a bare solid cylinder, cubic residual orbital leakage decays only algebraically as $\lambda/(2R)$, while uniaxial crystals ($\kappa_\perp \neq \kappa_z$) lose magnetic silence altogether. Both limitations are resolved by enclosing an achiral superconducting core wire (radius $R_0$, penetration depth $\lambda_{\mathrm{core}}$, carrying $+I_z$) inside a concentric chiral superconducting cylindrical shell (inner radius $R_1$, outer radius $R_2$, dimensionless radii $X_{1,2} \equiv R_{1,2}/\lambda$, wall thickness $d = R_2 - R_1$, carrying $-I_z$), shown in Fig.~\ref{fig:mechanism}(b).

\medskip
\noindent\textbf{Theorem 3 (Coaxial Exponential Silence and Signed Transfer Criterion).} \emph{In a rigidly bonded, infinite-length axisymmetric coaxial assembly consisting of an achiral superconducting core ($+I_z$, radius $R_0 = X_{\mathrm{core}}\lambda$, penetration depth $\lambda_{\mathrm{core}}$) enclosed by a continuous, multiply connected zero-fluxoid ($n=0$) chiral superconducting outer shell ($-I_z$, scalar $\lambda$, inner/outer dimensionless radii $X_{1,2} = R_{1,2}/\lambda$, axisymmetric chiral point groups $O, T, D_{3,4,6}, C_{3,4,6}$), the zeroth-order magnetic field vanishes identically outside $R_2$ ($\ve{B}_{\mathrm{ext}} \equiv \ve{0}$) in the infinite-length concentric limit (while finite core--shell eccentricity preserves the exact angular-averaged transfer ratios below with weak outer transverse harmonics, Section~5.1, and finite-length end fringing is quantified separately in Section~3.4). Writing $a^{(j)}(x)$ and $h(x)$ for the first-order dimensionless azimuthal vector potential and axial magnetic field (normalized to the zeroth-order bore-wall field and $\lambda$; Supplementary Section~S3.1), for any channel $j \in \{\mathrm{orb}, \mathrm{spin}\}$ with $\kappa_{z,j} \neq 0$ the signed coaxial transfer ratio $a_j(d) \equiv m_{\mathrm{tot},z}^{(j)}/m_{\mathrm{bare},z}^{(j)} = -X_2 a^{(j)}(X_2)/\kappa_{z,j}$ obeys the exact large-$d$ ($d = R_2 - R_1 \gg \lambda$, fixed $X_1$) asymptotic laws}
\begin{equation}
  a_j(d) \;\sim\; \begin{cases}
    \dfrac{(\kappa_{z,j} + \kappa_{\perp,j})\sqrt{2\pi}}{2\kappa_{z,j} X_1 K_1(X_1)}\,X_2^{3/2}\,e^{-X_2} \;=\; c_0\,X_2^{3/2}\,e^{-d/\lambda}, & \kappa_{z,j} + \kappa_{\perp,j} \neq 0, \\[10pt]
    \dfrac{1}{X_1 H\,V(X_2)} \;\sim\; \dfrac{\sqrt{2\pi}\,e^{-X_1}}{X_1 H}\,\sqrt{X_2}\,e^{-d/\lambda}, & \kappa_{z,j} + \kappa_{\perp,j} = 0,
  \end{cases}
  \label{eq:coax_asymp}
\end{equation}
\emph{where $c_{\mathrm{bore}} \equiv \frac{X_1^2 - X_{\mathrm{core}}^2}{2X_1} + \frac{X_{\mathrm{core}}(\lambda_{\mathrm{core}}/\lambda)}{X_1}\frac{I_1(X_{\mathrm{core}}\lambda/\lambda_{\mathrm{core}})}{I_0(X_{\mathrm{core}}\lambda/\lambda_{\mathrm{core}})}$ is the bore-flux continuity factor (Supplementary Section~S3.1), $H = K_1(X_1) + c_{\mathrm{bore}} K_0(X_1)$, and $V(x) = I_0(x) + \frac{I_1(X_1)-c_{\mathrm{bore}}I_0(X_1)}{H} K_0(x)$ (so the compensation point $\kappa_z+\kappa_\perp=0$ drops one power of $X_2$ while retaining exponential decay rate $1$), and a finite weak axial field $h(X_1)$ remains trapped inside the annular core--shell bore even for $\kappa_\perp = \kappa_z$. For $\langle S_z\rangle \neq 0$ and signed orbital-to-spin magnetic moment ratio $R_{os} \equiv m_{\mathrm{orb},z}/m_{\mathrm{spin},z}$, the signed net recoil ratio $F \equiv L_{\mathrm{lat},z}/[(g_e-1)\langle S_z\rangle]$ obeys the exact signed transfer law}
\begin{equation}
  F \;=\; 1 - \frac{a_{\mathrm{spin}} + R_{os}\,a_{\mathrm{orb}}}{1 - g_e^{-1}}
  \;\xrightarrow{\;a_{\mathrm{spin}} = a_{\mathrm{orb}} = a_s\;}\;
  1 - \frac{1 + R_{os}}{1 - g_e^{-1}}\,a_s.
  \label{eq:signed_purity}
\end{equation}
\medskip

High-precision 200-digit \texttt{mpmath} analytic solutions across $d \le 160\lambda$ (cross-checked on $d \in [1, 20]\lambda$ against \texttt{scipy.integrate.solve\_bvp} with max solution difference $5.07\times 10^{-14}$ and max RMS ODE residual $1.00\times 10^{-12}$; Supplementary Section~S3.1 and Table~S4, Fig.~\ref{fig:cylinder}(c)) verify both branches of Eq.~\eqref{eq:coax_asymp} identically: at $X_1 = 5$, cubic $O/T$ ($c_0 = 0.83516$) reaches $96.89\%$ of its asymptotic prefactor by $d = 160\lambda$, while the exact closed-form compensation solution $1/[X_1 H V(X_2)]$ matches the 200-digit solver to machine precision across four distinct core/shell geometries (at $X_1 = 5$, $a_s e^{d/\lambda}/\sqrt{X_2} = 0.3377 \to 0.3404$ vs.\ limit $0.34064$, log decay rate $0.9959$). The trapped bore field saturates for $d \ge 8\lambda$ at $h(5) = -6.2611\times 10^{-3}$ (cubic) and $+3.4091\times 10^{-2}$ (pure axial). Crucially, retaining the \emph{sign} of $a_j$ in Eq.~\eqref{eq:signed_purity} is essential whenever $\kappa_\perp$ and $\kappa_z$ have opposite signs: for instance, at $X_1 = 5, d = 10\lambda$ with $\kappa_\perp/\kappa_z = -2$ and $R_{os} = 100$, the signed transfer is $a_s = -6.399\times 10^{-4}$, yielding recoil \emph{enhancement} $F = 1.1291 > 1$ whereas substituting $|a_s|$ would mispredict suppression ($0.8709$). For shared-anisotropy channels ($a_{\mathrm{spin}} = a_{\mathrm{orb}} = a_s$), maintaining $<1\%$ geometric orbital error up to $|R_{os}| \le 100$ requires the geometry-independent transfer bound $|a_s| < (1-g_e^{-1})/10100 = 4.956\times 10^{-5}$, which translates to $d/\lambda \ge 13.82$ at $X_1 = 5$ (and $d/\lambda \ge 13.78\text{--}14.02$ across the five isotropic Nb-core designs of Table~\ref{tab:coax}; Fig.~\ref{fig:cylinder}(c), dotted line), whereas anisotropic uniaxial shells must be checked per $(\kappa_\perp/\kappa_z)$ (Section~5.1). Thinner walls ($d = 6\text{--}9\lambda$) can suffer complete sign cancellation ($F < 0$) at large $R_{os} > 0$, motivating our $d = 14\text{--}15\lambda$ experimental designs. For cubic $O/T$ shells ($\kappa_\perp = \kappa_z$), replacing a matched core with a clean Nb core ($\lambda_{\mathrm{core}} = 0.25\lambda$) alters $a_s(d)$ by only $-0.097\%$ at $d = 8\lambda$, whereas anisotropic shells exhibit larger core sensitivity ($+1.01\%$ at $\kappa_\perp = 0$ and $+22.71\%$ on the compensation branch $\kappa_\perp = -\kappa_z$). For non-chiral polar $C_{nv}$ superconducting slabs (such as $\mathrm{CePt}_3\mathrm{Si}$, where $\kappa_{zz} \equiv 0$), an analogous bulk--surface separation holds in a transverse rotating-slab ODE verified symbolically in Supplementary Section~S3.2.

\subsection{Finite-Length End-Cap Sealing, Annulus Field-Momentum Scaling, and AC Two-Fluid Analysis}\label{sec:robustness}

For a finite-length \emph{solid} cubic cylinder ($X = 50$), modeling the equatorial return field via the prolate-spheroid demagnetization approximation $N_z(L/R)$ (Supplementary Section~S4.1 and Table~S5(a)) shifts $m_{\mathrm{tot}}/m_{\mathrm{bare}}$ from $0.010206$ by $+0.028\%$ at $L/R = 250$, $+0.020\%$ at $L/R = 300$, and $+0.451\%$ at $L/R = 50$. For the \emph{coaxial} reaction wheel, the trapped bore field ($h_{\mathrm{bore}} = -0.01097$ in the Yuan $\mathrm{Li}_2\mathrm{Pt}_3\mathrm{B}$ Nb-core design) carries a dimensionless infinite-length flux ratio $|\Phi_{\mathrm{gap}}|/(\mu_0|m_{\mathrm{bare}}|/L) = 0.02650$ ($0.03261$ including the Nb-core London skin layer) under the exact $1/\lambda^2$ normalization $|B_{\mathrm{bore}}| = \frac{\mu_0|m_{\mathrm{bare}}|}{2\pi\lambda^2 L}|h(X_1)|$, while maintaining $<1\%$ shared-channel geometric error at $|R_{os}| = 100$ leaves a worst-case same-sign transfer headroom of $\Delta a_{\max} = 4.9562\times 10^{-5} - |a_s| = 6.623\times 10^{-6}$ for Yuan $\mathrm{Li}_2\mathrm{Pt}_3\mathrm{B}$ ($2.224\times 10^{-6}\text{--}2.914\times 10^{-5}$ across the five Table~\ref{tab:coax} designs; Supplementary Table~S5(b)).

To quantify finite-length end-coupling directly under the same transfer normalization (separating end fringing from the infinite-length concentric theorem), we solve the 2D axisymmetric $(r,z)$ finite-length ($L = 1.0\ \mathrm{mm}$) London--Maxwell boundary-value problem (BVP) using variational tensor-product Q2 finite elements (Supplementary Section~S4.1 and Table~S5(c)). The mesh holds a fixed near-field discretization inside $120\,\mu\mathrm{m}$ and extends the outer vacuum domain geometrically up to $R_{\max} = Z_{\mathrm{pad}} = 7680\,\mu\mathrm{m}$. Throughout the chiral section ($|z| < L/2$, zero outside), we prescribe the infinite-cylinder $M_z(r)$ and $J_\phi(r)$ profiles and solve for the finite-device screening field, holding those sources fixed near the current turn, then subtract the exact same-radial-grid 1D bulk solution to isolate the end shift $\Delta a_{\mathrm{end}} = a_{2\mathrm{D}}(L) - a_{1\mathrm{D}}^{\mathrm{grid}}$. Leaving the bore ends uncapped (\texttt{open}) produces a large end leakage $\Delta a_{\mathrm{end}} = +1.965\times 10^{-4}$ ($29.7\times$ over Yuan headroom, scaling as $1/L$ to $+3.931\times 10^{-4}$ at $L = 0.5\ \mathrm{mm}$, and $+2.425\times 10^{-4} = 109\times$ headroom for Chiral HF), proving quantitatively that unsealed bore ends violate the $1\%$ target. Sealing with the proposed $1.0\,\mu\mathrm{m}$ ($20\lambda_{\mathrm{Nb}}$) Nb bottom cap (bulk scale $e^{-20} = 2.06\times 10^{-9}$) and $3.0\,\mu\mathrm{m}$ straight Nb coaxial top choke (exact axisymmetric London waveguide eigenmode $k = 10.313\,\mu\mathrm{m}^{-1}$, single-mode attenuation $e^{-3k} = 3.66\times 10^{-14}$; ODE shooting verified across $\lambda_{\mathrm{Nb}} = 0\text{--}75\ \mathrm{nm}$ to $\le 1.55\times 10^{-13}\,\mu\mathrm{m}^{-1}$) collapses this leakage in direct full-length asymmetric \texttt{mixed} solves. For Yuan $\mathrm{Li}_2\mathrm{Pt}_3\mathrm{B}$, $\Delta a_{\mathrm{end}}$ drops monotonically from $+1.320\times 10^{-7}$ ($1.99\%$ of headroom) in a $120\,\mu\mathrm{m}$ box to the converged isolated-device limit $+2.281\times 10^{-8}$ ($0.344\%$ of headroom, $>8600\times$ suppression; final $3840\to 7680\,\mu\mathrm{m}$ doubling shift $0.049\%$, with $3840\,\mu\mathrm{m}$ symmetric components $+3.836\times 10^{-8}$ cap and $+7.277\times 10^{-9}$ choke matching the direct asymmetric solve to $<0.01\%$). For the tightest Chiral HF design, it drops similarly from $+2.244\times 10^{-7}$ ($10.1\%$ at $120\,\mu\mathrm{m}$) to $+2.801\times 10^{-8}$ ($1.260\%$ of headroom, $>8600\times$ suppression). Evaluating the same $3840\,\mu\mathrm{m}$ fixed-physical-shell ($d = 5.096\,\mu\mathrm{m}$) mixed solve at elevated temperatures confirms that axisymmetric end perturbations stay tiny at $0.80\,T_c$ ($\Delta F = +4.70\times 10^{-5}$) and $0.92\,T_c$ ($\Delta F = +3.25\times 10^{-3}$), preserving the coaxial sign at both sweep points. Non-axisymmetric 3D feed-corner asymmetries and static-field $1\omega_0$ cross terms remain outside this axisymmetric BVP and must be controlled during hardware prototyping.

Evaluating the cylindrical-annulus field-momentum scaling estimate $\varepsilon_0 R_1 (E_{r,\max}/2) |B_{\mathrm{bore}}| V_{\mathrm{gap}}$ at the derated $50\ \mathrm{kHz}$ current $I_{\mathrm{op}}^{(150)} = 23.28\ \mathrm{mA}$ (inductive voltage $V_{\mathrm{ind}} = 5.45\times 10^{-7}\ \mathrm{V}$, $E_{r,\max} = 2.72\ \mathrm{V/m}$, trapped $|B_{\mathrm{bore}}| = 1.69\times 10^{-6}\ \mathrm{T}$ at $|R_{os}| = 100$) yields $|L_{\mathrm{EM}}|/|L_{\mathrm{spin},0}| \approx 1.21\times 10^{-11}$. Moreover, products of two linear AC fields produce DC and $2\omega_0$ components rather than $1\omega_0$; any $1\omega_0$ parasitic torque arises instead from cross terms with static residual fields, feed leads, and shield currents, which must be controlled experimentally.

For AC driving across $f_0 = 1\ \mathrm{kHz}\text{--}1\ \mathrm{MHz}$, London acceleration produces $E_z = \mu_0\lambda^2\omega_0 J_s$. We evaluate a conservative worst-case two-fluid bound that retains full normal-state conductivity $\sigma_n$ at $T \ll T_c$, ignoring exponential BCS gap suppression; for a fixed $\Delta_{\mathrm{Nb}} = 1.5\ \mathrm{meV}$ Nb shield, $\exp(-\Delta_{\mathrm{Nb}}/k_B T) = 2.5\times 10^{-76}$ at $0.1\ \mathrm{K}$ versus $4.15\times 10^{-4}$ at $0.92\,T_c = 2.24\ \mathrm{K}$, so gap suppression alone does not bound lead or shield torques at elevated temperature. Evaluated at the higher concentric $0.8\,B_{c1}$ currents of all five geometries in Table~\ref{tab:coax} (with outer radius $R_2$ governing retardation and inner-wall radius $R_1$ governing ohmic volume), $f_0 = 50\ \mathrm{kHz}$ yields $J_n/J_s \le 1.46\times 10^{-6}$, shell ohmic heating $P_{\mathrm{ohm}} \le 0.71\text{--}3.48\ \mathrm{fW}$ (equivalent series resistance $1.97\text{--}32.8\ \mathrm{p}\Omega$), and maximum retardation parameter $(\omega_0 R_2/c)^2 \le 1.29\times 10^{-16}$ (H\"afliger $R_2 = 10.82\,\mu\mathrm{m}$, Supplementary Table~S6). For a fixed concentric current distribution, derating current by $1/G$ reduces this ohmic estimate by $G^{-2}$, whereas exact eccentric dissipation requires integrating $J_s^2$ over the eccentric cross section. Quasistatic two-fluid dissipation in the coaxial shell is therefore wholly negligible across the kHz resonator band (feed-lead and joint dissipation limits are quantified in Section~5.1).

\section{Converged Multi-Orbital Self-Consistent BCS Verification}

To test spin--orbital filtering in a concrete multi-orbital superconductor with colossal orbital Edelstein dominance and strong atomic SOC, we study a three-orbital ($p_x, p_y, p_z$) cubic chiral ($O$-symmetry) tight-binding model on a simple cubic lattice:
\begin{equation}
  H_0(\ve{k}) = \sum_{\alpha=x,y,z} \varepsilon_\alpha(\ve{k})\,P_\alpha - 2 t_d \sum_{\alpha<\beta}\sin k_\alpha\sin k_\beta\,M_{\alpha\beta} + \gamma_O \sum_{\alpha=x,y,z}\sin k_\alpha\,L_\alpha + \lambda_{\mathrm{SOC}}\,\ve{L}\cdot\ve{S},
  \label{eq:H_cubic_TB}
\end{equation}
where $\varepsilon_\alpha(\ve{k}) = -2t_\sigma\cos k_\alpha - 2t_\pi\sum_{\beta\neq\alpha}\cos k_\beta - \mu$ already includes $-\mu$, $P_\alpha$ projects onto orbital $\alpha$, $M_{\alpha\beta}$ couples orbitals $\alpha\neq\beta$, $L_\alpha$ are $l=1$ orbital angular-momentum matrices, and $\gamma_O$ breaks inversion and all mirror symmetries while preserving cubic $O$ and time-reversal symmetries. Crucially, explicit antisymmetric SOC is set to $\alpha_S \equiv 0$, so bare spin Edelstein response arises purely from $\gamma_O$ combined with local atomic $\lambda_{\mathrm{SOC}}\ve{L}\cdot\ve{S}$ \cite{Ando2024}. Pairing is treated via an on-site intra-orbital spin-singlet gap $\Delta$, yielding quasiparticle energies $E_{\ve{k},n} = \sqrt{\tilde\varepsilon_{\ve{k},n}^2 + \Delta^2}$ where $\tilde\varepsilon_{\ve{k},n}$ are the eigenvalues of $H_0(\ve{k})$. For temperature sweeps and fixed-interaction chemical-potential sweeps, $\Delta$ is solved from the \emph{exact self-consistent BCS gap equation} $U_{\mathrm{pair}}^{-1} = N_{\mathrm{tot}}^{-1}\sum_{\ve{k},n}\tanh(E_{\ve{k},n}/2T)/(2E_{\ve{k},n})$ anchored to $\Delta(0) = \Delta_0 = 0.15$ at $\mu = +2.0$ (yielding $U_{\mathrm{pair}} = 0.28767$, $T_c = 0.084213$, $\Delta_0/T_c = 1.781$; full formalism in Supplementary Section~S5.1), whereas fixed-gap band-structure sweeps explicitly hold $\Delta = 0.15, T = 0.02$.

Exploiting the exact symmetries of the zero-field BdG Hessian ($C_{4z}$, $C_{2d}\mathcal{T}$, $C_{2x}\mathcal{T}$, and $\mathcal{T}$ folding the $k_z > 0$ half-zone---note that chiral cubic $O$ possesses no mirror planes, while twofold rotations and time reversal preserve the bilinear $\partial_{k_z} H_0 \otimes \{L_z, S_z\}$ response; verified against full-BZ evaluation at $N_k = 16$ to $7.66\times 10^{-15}$), we fold the $N_k^3 = 884{,}736$ full-BZ mesh ($N_k = 96$) onto $56{,}448$ multiplicity-weighted irreducible-wedge points. We evaluate the superfluid stiffness $D_s \equiv \partial^2 f/\partial q_z^2$ and the longitudinal orbital and spin Edelstein susceptibilities $\chi_{Lq} \equiv \partial\langle L_z\rangle/\partial q_z$ and $\chi_{Sq} \equiv \partial\langle S_z\rangle/\partial q_z$ using the analytic Kubo/Nambu-projector BdG Hessian, cross-checked directly against $12\times 12$ Nambu eigenvector thermal expectations $\partial_q\langle L_z, S_z\rangle$ (at $N_k = 32$) to $1.44\times 10^{-7}$ ($D_s$), $8.98\times 10^{-9}$ ($\chi_{Lq}$), and $3.51\times 10^{-9}$ ($\chi_{Sq}$). At the benchmark point ($t_\sigma=1.0, t_\pi=0.3, t_d=0.25, \mu=+2.0, \gamma_O=0.25, \lambda_{\mathrm{SOC}}=0.35, \Delta_0=0.15, T_0=0.02$), we obtain at $N_k = 96$:
\begin{equation}
  D_s = 0.459732, \qquad \chi_{Lq} = +0.055743, \qquad \chi_{Sq} = +0.002103,
\end{equation}
giving $R_{os} = M_{\mathrm{orb}}/M_{\mathrm{spin}} = \chi_{Lq}/(g_e\chi_{Sq}) = +13.24\times$ ($\chi_{Lq}/\chi_{Sq} = +26.51\times$), normal-Barnett momentum ratio $q_{\mathrm{Barnett}}/\Omega \equiv (\chi_{Lq}+\chi_{Sq})/D_s = +0.12583$, and sign-reversed bulk superconducting ratio $q_{\mathrm{rot,SC}}/\Omega \equiv -(g_e-1)\chi_{Sq}/D_s = -0.00459$. Refining $N_k = 80 \to 96$ produces relative shifts of only $6.3\times 10^{-7}$ in $\chi_{Lq}$ and $1.9\times 10^{-5}$ in $\chi_{Sq}$ (Fig.~\ref{fig:bdg}(b) inset, Supplementary Table~S7). Critically, verifying the normal-state ($\Delta = 0$) limit at the actual self-consistent critical temperature $T_c = 0.084213$ exposes a subtle coarse-grid pitfall: at $N_k = 32$, discrete Fermi-surface aliasing leaves a spurious normal-state spin residual $\chi_{Sq}(\Delta=0) = -9.34\times 10^{-5}$, whereas at $N_k = 96$ all normal-state responses vanish to $D_s = +3.17\times 10^{-8}$, $\chi_{Lq} = +1.86\times 10^{-9}$, and $\chi_{Sq} = +9.65\times 10^{-9}$.

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/Fig3_Microscopic_BdG_AvoidedCrossing_and_Temp.pdf}
  \caption{\textbf{Converged three-orbital cubic-$O$ microscopic BdG verification ($N_k = 64$ and $96$).} \textbf{(a)} Converged $N_k = 96$ chemical-potential sweeps ($\mu/t_\sigma \in [-2.2, +2.2]$, $T = 0.02$) plotting scaled susceptibilities and lattice-recoil coefficients per unit $q$: the unscreened \emph{bare} orbital susceptibility $+\chi_{Lq}\times 10^3$ (red reference; finite-wall orbital lattice recoil enters as $-a_s\chi_{Lq}$, e.g., $-2.35\times 10^{-6}$ at $\mu=2$ vs.\ bare $+0.05574$), the fixed-$\Delta = 0.15$ pure-spin recoil $+(g_e-1)\chi_{Sq}\times 10^4$ (teal), the $d=14\lambda$ coaxial total recoil (navy dashed), and the self-consistent fixed-$U_{\mathrm{pair}}$ SC-BCS spin recoil (purple dotted, positive across all 45 sampled points). \textbf{(b)} Atomic SOC sweep ($N_k = 64$, fixed $\Delta = 0.15$, $\alpha_S = 0$): bare spin response vanishes at $\lambda_{\mathrm{SOC}}=0$ and is generated solely by $\lambda_{\mathrm{SOC}}\ve{L}\cdot\ve{S}$ while $|R_{os}| = |M_{\mathrm{orb}}/M_{\mathrm{spin}}|$ spans $12.8\text{--}536\times$; inset confirms $N_k = 16 \to 96$ convergence. \textbf{(c)} Self-consistent BCS temperature sweep ($N_k = 96$, $T/T_c \le 0.90$, including dense points through the exact root) plotting normalized electronic angular momentum $Y = J_{\mathrm{el}}(T)/|J_{\mathrm{spin}}(T)|$ (so $F = -Y$ holds \emph{for the same geometry} whenever $\chi_{Sq} > 0$, distinct from the thicker $d=14\lambda_0$ Nb-core device in Table~S10(b), where $\lambda_0 \equiv \lambda(0)$ and $X_0 \equiv R/\lambda_0$): solid cubic wire ($X_0 = 25$) crosses zero at $t_*^{\mathrm{sol}} = 0.700$ whereas the matched-core coaxial wheel ($d/\lambda_0 = 11.5$) remains negative past $0.82\,T_c$ ($Y_{\mathrm{coax}}(0.80) = -0.433$, $Y_{\mathrm{coax}}(0.82) = -0.229$) and crosses at $t_*^{\mathrm{cox}} = 0.836$.}
  \label{fig:bdg}
\end{figure}

Figure~\ref{fig:bdg} summarizes three decisive microscopic results:
\begin{enumerate}
  \item \textbf{Converged $N_k = 96$ chemical-potential sweeps: fixed-$\Delta$ vs.\ fixed-$U_{\mathrm{pair}}$ SC-BCS (Fig.~\ref{fig:bdg}(a)):} Holding $\Delta = 0.15, T = 0.02$ fixed across $\mu/t_\sigma \in [-2.2, +2.2]$ ($45$ points, $N_k = 96$) sweeps $\chi_{Lq}$ from $-0.01992$ ($\mu = -2.2$) through its minimum $-0.02755$ ($\mu = -1.5$) to $+0.05713$ ($\mu = +2.2$), crossing zero at $\mu_L^* = 0.5496$ while $(g_e-1)\chi_{Sq}$ follows an independent trajectory with zeros at $\mu_{S1} = 0.9060$ and $\mu_{S2} = 1.5283$. At $\mu_L^* = 0.5496$, intra-band ($+4.68\times 10^{-5}$) and inter-band ($-4.68\times 10^{-5}$, arising from 3D cancellation with summed interband magnitudes $0.2657$) contributions---as well as $24$ positive vs.\ $24$ negative $k_z$-slices ($\pm 0.06702$, net $-2.05\times 10^{-13}$)---cancel globally while $\chi_{Sq} = +1.85\times 10^{-4}$ stays finite. Varying the inter-orbital hybridization $t_d = 0.15, 0.25, 0.35$ ($N_k = 64$) shifts the integrated orbital zero across $-0.138, +0.550, +0.916$. Multiple energy-ordered band pairs contribute collectively to the slope $\partial_\mu\chi_{Lq}(\mu_L^*) = +0.02409$ (led by $(2,6): +0.01430$, $(1,5): +0.01056$, and $(4,6): +0.00774$), whereas small-gap pairs with $0 < |\epsilon_i-\epsilon_j| < 0.15\,t_\sigma$ account for only $0.342\%$ ($1.158\%$ up to $0.30\,t_\sigma$) of the summed absolute interband slopes at $N_k = 96$ (Supplementary Section~S5.2). This supports a global multiband-integral mechanism without locating a momentum-localized avoided crossing or excluding indirect wavefunction-mixing effects in wider-gap pairs. Moreover, on this fixed-$\Delta$ slice, $\chi_{Sq}(\mu_L^*)$ reverses sign between $t_d = 0.25$ and $0.35$, yielding a transverse joint parameter coincidence $\chi_{Lq} = \chi_{Sq} = 0$ at $(t_d, \mu) \approx (0.27248, 0.65443)$ ($N_k = 96$, numerical root residuals $\le 3.3\times 10^{-17}$), so root separation is parameter-dependent rather than universal. For a coaxial shell held at fixed $d = 14\lambda$ ($a_s = 4.21\times 10^{-5}$, at fixed $q$; constant-current comparison scales additionally by $D_s^{-1}$), signed relative leakage $|J_{\mathrm{leak}}/J_{\mathrm{pure}}|$ is $<0.05\%$ at $9/45$ points and $<0.5\%$ at $36/45$ points (median $0.0844\%$), spiking to $15.58\%$ at $\mu = 0.9$ immediately adjacent to $\mu_{S1} = 0.9060$. At the exact fixed-$\Delta$ spin zeros ($N_k = 96$), the absolute residual per unit $q$ is $J_{\mathrm{leak}}/q = +4.929\times 10^{-7}$ at $\mu_{S1} = 0.90595$ (finite-wall total-recoil root at $0.90501$, narrow opposite-sign window $\Delta\mu = 9.45\times 10^{-4}$) and $+1.593\times 10^{-6}$ at $\mu_{S2} = 1.52828$ (total root at $1.52933$, $\Delta\mu = 1.05\times 10^{-3}$).

Repeating the same $N_k = 96$ $\mu$-sweep at fixed pairing strength $U_{\mathrm{pair}} = 0.28767$ with self-consistent $\Delta(\mu)$ (gap residual $\le 1.6\times 10^{-14}$; Fig.~\ref{fig:bdg}(a), purple dotted curve) keeps $\chi_{Sq} > 0$ across all $45/45$ sampled points ($\min\chi_{Sq} = +1.394\times 10^{-4}$ at $\mu = 1.4$, without asserting zero roots on the continuum), shifts $\mu_L^{\mathrm{SC}} = 0.3460$, and lowers coaxial leakage to median $0.0504\%$ (max $1.17\%$, $40/45$ below $0.5\%$). Moreover, in a fixed-physical-radius control calibrated to $(X_{\mathrm{core}}, X_1, X_2) = (4,5,19)$ at $\mu = 2$ (scaling $R/\lambda(\mu)\propto\sqrt{D_s(\mu)/D_s(2)}$), peak leakage across all $45$ points drops to $0.496\%$ (fixed $\Delta$) and $0.539\%$ (fixed $U_{\mathrm{pair}}$), both at $\mu = 2.2$.

Because orbital Edelstein sign reversals in multi-orbital crystals are often attributed to individual band anticrossings near the Fermi level, we also perform a cubic- and time-reversal-preserving mixing-ablation control to test directly whether a designated local avoided crossing is necessary for the zero at $\mu_L^* = 0.5496$ (details in Supplementary Section~S5.2, Table~S8(d), and Fig.~S1). Along the momentum line where the band-2/3 midpoint matches $\mu_L^*$ by construction, the fixed-$\ve{k}$ BdG pair kernel $\mathcal{K}_{ij}(\mu)$ is strictly even about the pair midpoint ($\partial_\mu\mathcal{K}_{ij}(\bar\varepsilon) = 0$ analytically), so energy coincidence does not imply causality. Smoothly ablating inter-orbital/SOC mixing around the bare crossing energy ($H_a = D_0 + h_a V$, width $w = 0.15$, retaining both velocity terms $(\partial_{k_z}h_a)V + h_a\partial_{k_z}V$) across $N_k = 96, 128, 160$ closes the designated gap ($\Delta\varepsilon_{23} = 0.8562 \to 0.4818 \to 0$) and shifts the full-BZ orbital zero monotonically ($N_k = 160$: $0.54960 \to 0.46629 \to 0.36245$, with $\chi_{Sq} = +1.85\text{--}5.41\times 10^{-4}$ staying positive; an alternate envelope centered at $\mu_L^*$ likewise preserves finite roots at $0.3505$ and $0.0407$). This provides a negative necessity test: while hybridization strongly shifts $\mu_L^*$, retaining the designated avoided crossing is not necessary for the full-BZ orbital sign reversal (without excluding indirect hybridization elsewhere in the Brillouin zone). Across a 42-point local window $\mu/t_\sigma \in [0.50, 0.60]$ ($N_k = 96$, Supplementary Fig.~S1(d)--(f)), unscreened $\chi_{Lq}$ flips sign smoothly ($-1.149\times 10^{-3} \to +1.266\times 10^{-3}$), whereas matched-core $d = 14\lambda$ coaxial total lattice recoil $L_{\mathrm{lat}}/q$ tracks pure-spin recoil $(g_e-1)\chi_{Sq}$ within $0.042\%$ ($0.04170\%$ in Supplementary Section~S5.2 and Fig.~S1; a strictly geometric comparison that cannot be extrapolated to spin zeros or elevated-$T$ devices).
  \item \textbf{Purely SOC-induced spin generation, exact Bloch surrogate cancellation, and negative controls (Fig.~\ref{fig:bdg}(b)):} At $N_k = 64$ (fixed $\Delta = 0.15, T = 0.02$), $\chi_{Sq} \equiv 0$ identically at $\lambda_{\mathrm{SOC}} = 0$ while $\chi_{Lq} = +0.0613$; turning on $\lambda_{\mathrm{SOC}} \in [0.05, 0.70]$ induces $\chi_{Sq}$ with $|R_{os}| = |M_{\mathrm{orb}}/M_{\mathrm{spin}}|$ spanning $536\times$ (at $\lambda_{\mathrm{SOC}} = 0.05$) down to $12.8\times$ ($\lambda_{\mathrm{SOC}} = 0.50$). For the low-energy relativistic surrogate $\{H_0(\ve{k}+\ve{q}), K_{\mathrm{op}}\}$ ($K_{\mathrm{op}} = L_z+2S_z$, with $H_0$ already incorporating $-\mu$), the frozen-probe state derivative $B = \partial_q\langle\{H_0(\ve{k}), K_{\mathrm{op}}\}\rangle_q$ alone takes $-0.05707$ to $-0.04911$ across $\lambda_{\mathrm{SOC}} = 0.05\text{--}0.70$ ($0.0012\%\text{--}0.0489\%$ of $(g_e-1)\chi_{Sq}$ at $t_\sigma = 0.5\ \mathrm{eV}$, yet remaining $-0.05665$ in the normal state at $T_c$). Adding the explicit operator-derivative (contact) term $C = \langle\{\partial_{k_z} H_0, K_{\mathrm{op}}\}\rangle$ satisfies the exact analytic divided-difference identity proved in Supplementary Section~S5.2 (Eqs.~(S18)--(S19), verified symbolically in SymPy to zero residual), $(x_i+x_j)\mathcal{K}_{ij} + n_i + n_j = [b(x_i)-b(x_j)]/(x_i-x_j)$ with $b(x) = x - E\tanh(E/2T)$. This forces the full moving derivative $B + C = \int \partial_{k_z}\mathrm{Tr}[K_{\mathrm{op}}\,b(H_0)] \equiv 0$ in both the superconducting and normal states (verified at $N_k = 96$ to $-1.77\times 10^{-8}$ SC and $+2.88\times 10^{-9}$ normal; Supplementary Table~S7(b)). As emphasized in Section~2.2, neither the frozen diagnostic $B$ nor this exact surrogate identity $B+C = 0$ bounds microscopic Eq.~\eqref{eq:FW_o1c2} projection residuals or heavy-element atomic-core matrix elements. Achiral ($\gamma_O = 0$) and enantiomer-sum ($\gamma_O \to -\gamma_O$) negative controls vanish to $\le 4.2\times 10^{-17}$.
  \item \textbf{Converged self-consistent BCS solid-vs.-coaxial $T_*$ split (Fig.~\ref{fig:bdg}(c)):} Solving the self-consistent BCS gap equation at $N_k = 96$ ($T_c = 0.084213$, gap-equation residual $< 6.0\times 10^{-14}$; Supplementary Table~S8), a solid cubic wire ($X_0 = 25$) crosses zero cleanly at $t_*^{\mathrm{sol}} = 0.700$, whereas a matched-core coaxial wheel ($d/\lambda_0 = 11.5$) remains locked near the pure-spin plateau $-1$ through $0.65\,T_c$, stays negative at $0.82\,T_c$ ($Y_{\mathrm{coax}} = -0.229$), and crosses zero only at $t_*^{\mathrm{cox}} = 0.836$ (mesh shift from $N_k = 80$ to $96$ is $<10^{-4}$). Furthermore, $\chi_{Sq}(T)$ remains positive and numerically converged across all sampled temperatures up to $0.99\,T_c$ ($\chi_{Sq}(0.97\,T_c) = +8.36\times 10^{-5}$, $\chi_{Sq}(0.99\,T_c) = +2.75\times 10^{-5}$), confirming that coarse-grid ($N_k = 32$) sign flips near $T_c$ were pure Fermi-surface aliasing (detailed in Supplementary Table~S8). The dimensionless $\Delta t_* = 0.136$ ($\Delta T_* = 0.136\,T_c$) separation between solid and coaxial zero crossings in the same crystal---extended to the unified Yuan $\mathrm{Li}_2\mathrm{Pt}_3\mathrm{B}$ $d=14\lambda_0$ Nb-core device ($\Delta t_* = 0.1825$) and the same-temperature $0.80\,T_c$ sign flip in Section~5.2---provides a direct, multiplicative-gain-insensitive comparative signature of Meissner spin--orbital filtering. Enantiomer half-differencing retains chiral-odd signals while cancelling chiral-even artifacts, current reversal retains current-odd signals while cancelling current-even artifacts, and a non-chiral lead blank checks lead-generated torques without universally constraining an intrinsic chiral-odd, current-odd background of the active chiral segment itself; such a common additive background still shifts individual zero crossings and is quantified in Section~5.2.
\end{enumerate}

As a symmetry control for non-chiral polar superconductors, a three-orbital polar $C_{4v}$ Rashba BdG model converged to $N_k = 64$ (fixed $\Delta = 0.15, T = 0.02$, $262{,}144$ $\ve{k}$-points, Supplementary Section~S5.3) gives $R_{os} = M_{\mathrm{orb}}/M_{\mathrm{spin}} = -20.97\times$ ($\chi_{Lx} = +0.022195$, $\chi_{Sx} = -0.000529$), with a $40.89\times$ surface-to-core filtration ratio ($q_{\mathrm{surf}}/\Omega \equiv (\chi_{Lx}+\chi_{Sx})/D_s = +0.04694$ at the slab faces $u = \pm D$ vs.\ interior bulk $q_{\mathrm{core}}/\Omega \equiv -(g_e-1)\chi_{Sx}/D_s = +0.00115$).

\section{Experimental Blueprint, Error Budget, and Ratio Thermometry}

\subsection{Local-Field-Safe \texorpdfstring{$d = 14\text{--}15\lambda$}{d=14-15lambda} Coaxial Cryogenic Torsional Resonator}

A decisive practical advantage of Theorem~3 is that it requires \emph{no macroscopic rotation}. The coaxial assembly (length $L = 1\ \mathrm{mm}$, clean Nb core $R_0 = 1.5\ \mu\mathrm{m}$, $0.20\,\mu\mathrm{m}$ insulating spacer to $R_1 = 1.7\ \mu\mathrm{m}$, chiral superconducting outer shell thickness $d = 14\text{--}15\lambda$ giving $R_2 = 5.9\text{--}10.8\ \mu\mathrm{m}$, sealed with a $1.0\,\mu\mathrm{m}$ Nb bottom cap and $3.0\,\mu\mathrm{m}$ top Nb evanescent choke) is mounted coaxially on a cryogenic torsional oscillator ($f_0 = 50\ \mathrm{kHz}$, $Q = 5\times 10^5$, $T = 0.1\ \mathrm{K}$; Fig.~\ref{fig:mechanism}(b)). Driving an AC supercurrent $I(t) = I_{\mathrm{op}}\cos(\omega_0 t)$ up the core and down the outer shell generates the net signed Einstein--de Haas driving torque
\begin{equation}
  \tau_{\mathrm{net}}(t) = -\frac{\dd J_{\mathrm{el},z}}{\dd t} = -\omega_0 L_{\mathrm{net},0}\sin(\omega_0 t), \quad L_{\mathrm{net},0} = F\,L_{\mathrm{spin},0}, \quad L_{\mathrm{spin},0} \approx C_S (g_e - 1)\frac{\hbar}{2 e v_F}\,L\,I_{\mathrm{op}},
  \label{eq:tau_EdH}
\end{equation}
where $C_S \in [0.10, 0.20]$ is a model-assumed dimensionless spin Edelstein efficiency parameterizing the linear supercurrent-induced spin magnetization \cite{He2020,Ando2024}, $v_F$ is the Fermi velocity, and $F = 1 - \frac{a_{\mathrm{spin}} + R_{os} a_{\mathrm{orb}}}{1-g_e^{-1}}$ from Eq.~\eqref{eq:signed_purity} explicitly accounts for finite-wall signed \emph{geometric} orbital contamination. Because $\tau_{\mathrm{net}}(t) \propto \sin(\omega_0 t)$ is $90^\circ$ out of phase with direct magnetic and Lorentz torques ($\propto \cos(\omega_0 t)$), lock-in quadrature detection suppresses static-phase magnetic artifacts by $\delta\phi_{\mathrm{lock}}$. Achieving $\delta\phi_{\mathrm{lock}} \le 1\ \mathrm{mrad}$ on a $Q = 5\times 10^5$ resonator at $f_0 = 50\ \mathrm{kHz}$ requires frequency-tracking stability $|\delta f| \le f_0\delta\phi_{\mathrm{lock}}/(2Q) = 5\times 10^{-5}\ \mathrm{Hz}$; because the weak $0.80\,T_c$ open-wire recoil ($5.64\sigma$) and maximum $1\ \mathrm{nT}$ transverse Lorentz torque ($22.52\sigma$) combine to only $23.21\sigma$ in $1000\ \mathrm{s}$ ($\sim 43\ \mathrm{mrad}$ self-readout phase noise), meeting this $1\ \mathrm{mrad}$ phase budget (evaluated below both as a deterministic worst-case bound $|\delta\phi| \le 1\ \mathrm{mrad}$ and as a Gaussian $1\ \mathrm{mrad}$ RMS noise model) cannot rely on tracking the recoil channel alone and requires an \emph{independent resonant phase-tracking reference} (equivalent to $\sim 6.07\times 10^{-20}\ \mathrm{N\cdot m}$ reference torque or $\sim 5.63\,\mu\mathrm{rad}$ resonant reference swing over $1000\ \mathrm{s}$, with tracking bandwidth and reference-injection leakage controlled separately). Equally importantly, inductively driven eddy currents in any nearby normal-metal shield generate torques proportional to $\dot I \propto \sin(\omega_0 t)$---\emph{in phase} with $\tau_{\mathrm{net}}$---and must be suppressed by superconducting Nb shielding combined with enantiomer reversal and $T > T_c$ null controls (noting that exponential Nb quasiparticle suppression at $0.1\ \mathrm{K}$ does not substitute for verifying actual parasitic shield losses, trapped flux, and background torques at the elevated $0.80\text{--}0.92\,T_c$ [$1.94\text{--}2.24\ \mathrm{K}$] working points).

\begin{table}[t]
  \centering
  \caption{\textbf{Local-field-safe $d = 14\text{--}15\lambda$ coaxial reaction wheel error budget ($B_{\mathrm{local},\max} \le 0.8\,B_{c1}$ up to $\delta = 150\ \mathrm{nm}$ eccentricity, signed $|R_{os}| = 100$).} Fixed parameters: $L = 1\ \mathrm{mm}$, $f_0 = 50\ \mathrm{kHz}$, $Q = 5\times 10^5$, $T = 0.1\ \mathrm{K}$ (bare sample inertia, ideal thermal-noise limit), $R_0 = 1.5\,\mu\mathrm{m}$ (Nb), $R_1 = 1.7\,\mu\mathrm{m}$ ($0.20\,\mu\mathrm{m}$ gap), $B_{\mathrm{stray}} = 1\ \mathrm{nT}$, $\delta\phi_{\mathrm{lock}} = 1\ \mathrm{mrad}$. Currents are derated by the exact 2D eccentric crowding factor $G(150\ \mathrm{nm})$ so narrow-gap $B_{\mathrm{local}}(150\ \mathrm{nm}) \equiv 0.80\,B_{c1}$; $J_{\mathrm{cyl}}/J_d$ reports the exact cylindrical eccentric shell peak current density normalized to the Ginzburg--Landau depairing current density $J_d \equiv \Phi_0/(3\sqrt{3}\pi\mu_0\lambda^2\xi)$ (planar estimate $0.052\text{--}0.154$). $B_{c1}$ is directly measured for $\mathrm{Mo}_3\mathrm{Al}_2\mathrm{C}$ \cite{Karki2010} and Ginzburg--Landau derived from measured $(\lambda,\xi)$ for $\mathrm{Li}_2\mathrm{Pt}_3\mathrm{B}$ \cite{Yuan2006,Hafliger2009}, whereas $v_F, C_S, \rho$ are benchmark inputs (provenance, peak Nb-core fields, $\lambda$-headroom, and concentric/$\delta=50\ \mathrm{nm}$ figures in Supplementary Table~S9). Geometric error ($1-F$) assumes shared isotropic transfer at $|R_{os}|=100$; polar $C_{4v}$ $\mathrm{CePt}_3\mathrm{Si}$ has $\kappa_{zz} \equiv 0$ and is excluded.}
  \label{tab:coax}
  \footnotesize
  \setlength{\tabcolsep}{3.1pt}
  \begin{tabular}{@{}lccccccccc@{}}
    \toprule
    Material (Source) & $\lambda$ & $B_{c1}$ & $\bar B/B_{c1}$ & $I_{\mathrm{op}}^{(150)}$ & $J_{\mathrm{cyl}}/J_d$ & $R_2$ ($d/\lambda$) & Geom.\ err & $\theta_{\mathrm{net}}^{(150)}$ & $\mathrm{SNR}_{100\mathrm{s}}^{(150)}$ \\
     & (nm) & (mT) & ($150\ \mathrm{nm}$) & (mA) & & ($\mu$m) & ($|R_{os}|=100$) & ($\mu$rad) & ($\mathrm{SNR}_{1\mathrm{ks}}$) \\
    \midrule
    $\mathrm{Li}_2\mathrm{Pt}_3\mathrm{B}$ (Yuan \cite{Yuan2006}) & $364$ & $4.62$ & $0.592$ & $23.3$ & $0.139$ & $6.80$ ($14$) & $0.87\%$ & $0.272$ & $52.6$ ($166$) \\
    $\mathrm{Li}_2\mathrm{Pt}_3\mathrm{B}$ (H\"afl.\ \cite{Hafliger2009}) & $608$ & $1.86$ & $0.635$ & $10.1$ & $0.092$ & $10.82$ ($15$) & $0.41\%$ & $0.018$ & $9.0$ ($28.5$) \\
    $\mathrm{Mo}_3\mathrm{Al}_2\mathrm{C}$ (Karki \cite{Karki2010}) & $375.5$ & $4.70$ & $0.595$ & $23.8$ & $0.047$ & $6.96$ ($14$) & $0.87\%$ & $0.140$ & $25.5$ ($80.6$) \\
    Chiral HF (model) & $500$ & $2.90$ & $0.619$ & $15.3$ & $0.080$ & $8.70$ ($14$) & $0.96\%$ & $0.590$ & $229$ ($725$) \\
    Chiral Te-like (model) & $300$ & $7.13$ & $0.575$ & $34.9$ & $0.124$ & $5.90$ ($14$) & $0.82\%$ & $5.46$ & $667$ ($2110$) \\
    \bottomrule
  \end{tabular}
\end{table}

Crucially, core--shell eccentricity $\delta$ inside the $200\ \mathrm{nm}$ insulating gap crowds magnetic flux on the narrow-gap side even though Amp\`ere's law fixes the azimuthally averaged field $\bar B = \mu_0 I/(2\pi R_1)$. Remarkably, for an infinite circular coaxial assembly with scalar $\lambda$, zero fluxoid, and rotationally covariant transverse tensor, angular-averaging the linear London--Edelstein equations around the shell axis leaves $\overline{Q}_z$, bore flux continuity $\overline{a}(X_1) = c_{\mathrm{bore}}\overline{h}(X_1)$, and therefore the concentric signed transfer ratios $a_j, F$ \emph{exact} (Supplementary Section~S6.1), while adding a negligible parallel-axis inertia shift $\Delta I_{\mathrm{mom}}/I_{\mathrm{mom}} \le 1.03\times 10^{-4}$ and leaking only a tiny outer-surface transverse AC field $B_{\mathrm{out},\perp} = 0.0031\text{--}0.0678\ \mathrm{nT}$ at $0.1\ \mathrm{K}$ (which rises to $11.8\text{--}26.0\ \mathrm{nT}$ near $t_*$ and must be evaluated for shield/loop coupling rather than treated as external $B_{\mathrm{stray}}$). Solving the exact 2D eccentric coaxial London boundary-value problem by two independent methods (multipole translation at $N=48$ vs.\ direct boundary harmonic projection at $N=24$, verified across all 15 nonzero eccentric cases $\delta \in \{50, 100, 150\}\ \mathrm{nm}$ for all five designs plus 5 analytical $\delta = 0$ baselines to $1.29\times 10^{-14}$; Supplementary Section~S6.1) shows that if concentric $0.8\,B_{c1}$ currents ($I_{\mathrm{con}} = 12.7\text{--}48.5\ \mathrm{mA}$) were applied at $\delta = 150\ \mathrm{nm}$, the narrow-gap local field would reach $1.008\text{--}1.113\,B_{c1}$ across all five designs (crossing $B_{c1}$ at $\delta = 102.8\text{--}145.0\ \mathrm{nm}$; while actual vortex entry also depends on surface barriers and pinning, the average-field guarantee fails). We therefore derate every operating current in Table~\ref{tab:coax} by its exact crowding factor $G(150\ \mathrm{nm}) = 1.260\text{--}1.391$ ($I_{\mathrm{op}}^{(150)} = I_{\mathrm{con}}/G$, reducing $\bar B/B_{c1}$ to $0.575\text{--}0.635$), guaranteeing strictly $B_{\mathrm{local},\max}(\delta \le 150\ \mathrm{nm}) \le 0.80\,B_{c1}$ and cylindrical peak $J_{\mathrm{cyl}}/J_d = 0.047\text{--}0.139$ (planar estimate $0.052\text{--}0.154$; true eccentric peak Nb-core field $1.54\text{--}5.89\ \mathrm{mT} \ll B_{c1,\mathrm{Nb}} \approx 140\ \mathrm{mT}$, average $1.34\text{--}4.65\ \mathrm{mT}$).

Table~\ref{tab:coax} and Fig.~\ref{fig:exp}(a) summarize this local-field-safe budget using primary literature superconducting parameters for $\mathrm{Li}_2\mathrm{Pt}_3\mathrm{B}$ (Yuan et al.\ \cite{Yuan2006}: measured $T_c = 2.43\ \mathrm{K}$ on Sample~3 alongside $\lambda = 364\ \mathrm{nm}$ quoted from their Ref.~[9] and $\xi = 14.5\ \mathrm{nm} \implies B_{c1}^{\mathrm{GL}} = 4.62\ \mathrm{mT}$; H\"afliger et al.\ \cite{Hafliger2009}: $\lambda = 608\ \mathrm{nm}, \kappa = 40, T_c = 2.60\ \mathrm{K} \implies B_{c1}^{\mathrm{GL}} = 1.86\ \mathrm{mT}$; the two $\mathrm{Li}_2\mathrm{Pt}_3\mathrm{B}$ datasets represent distinct samples rather than error bars, and quantitative device predictions require measuring $\lambda(T)$ directly on the fabricated crystal) and $\mathrm{Mo}_3\mathrm{Al}_2\mathrm{C}$ (Karki et al.\ \cite{Karki2010}: measured $B_{c1} = 4.70\ \mathrm{mT}, \lambda = 375.5\ \mathrm{nm}, \xi = 4.68\ \mathrm{nm}$ [Werthamer--Helfand--Hohenberg (WHH) estimate, p.~5], $T_c = 9.20\ \mathrm{K}$). Under shared isotropic transfer at $|R_{os}| = 100$, the $d = 14\text{--}15\lambda$ walls keep geometric orbital leakage below $1\%$ ($0.41\%\text{--}0.96\%$; individual $1\%$ thresholds $d/\lambda = 13.78\text{--}14.02$, leaving positive $\lambda$-headroom of $1.12\%$ for Yuan, $6.84\%$ for H\"afliger, $1.05\%$ for Karki, $0.36\%$ for Chiral HF, and $1.58\%$ for Chiral Te-like before reaching $1\%$; thinner walls such as $d = 6.3\lambda$ in $\mathrm{Li}_2\mathrm{Pt}_3\mathrm{B}$ or $d = 8.6\lambda$ in Chiral HF suffer sign cancellation $F < 0$). For anisotropic uniaxial crystals, each $(\kappa_\perp/\kappa_z)$ must be checked with signed transfer: in the $d=14\lambda$ Chiral Te-like geometry, $\kappa_\perp/\kappa_z = -2$ yields slight enhancement $F = 1.0036$ ($+0.36\%$), whereas $\kappa_\perp/\kappa_z = +2$ reaches $F = 0.9879$ ($-1.21\%$, requiring $d \gtrsim 14.5\lambda$ for $<1\%$). Even after full $\delta = 150\ \mathrm{nm}$ derating, the bare-sample thermal-noise-limited signed $100\ \mathrm{s}$ $\mathrm{SNR}_{\mathrm{net}}$ remains firmly above $5\sigma$: $52.6$ ($166$ in $1000\ \mathrm{s}$) for Yuan $\mathrm{Li}_2\mathrm{Pt}_3\mathrm{B}$, $9.0$ ($28.5$) for H\"afliger $\mathrm{Li}_2\mathrm{Pt}_3\mathrm{B}$, $25.5$ ($80.6$) for Karki $\mathrm{Mo}_3\mathrm{Al}_2\mathrm{C}$, $229$ ($725$) for Chiral HF, and $667$ ($2110$) for Chiral Te-like (tighter $\delta \le 50\ \mathrm{nm}$ alignment recovers $10.5\text{--}834$, approaching the concentric reference $11.4\text{--}928$). Because SNR scales linearly with the model-assumed $C_S/v_F$ and as $\sqrt{Q/I_{\mathrm{mom}}}$, the H\"afliger row represents the tightest benchmark: maintaining $5\sigma$ in $100\ \mathrm{s}$ requires $Q \ge 1.54\times 10^5$ (or total assembly inertia $\le 3.25\times$ bare sample inertia at $Q = 5\times 10^5$, leaving up to $+2.25\times$ bare inertia for mount and leads; reaching $\mathrm{SNR}_{100\mathrm{s}} = 1$ at $C_S = 0.0166$; Supplementary Table~S9). In practical cryogenic realization, operating currents must remain below the smallest local $I_c(T)$ of core, shell, caps, leads, and joints, and keeping AC lead/joint heating below $1\ \mathrm{pW}$ requires $R_{\mathrm{ac}} \le 3.69\ \mathrm{n}\Omega$ at $23.28\ \mathrm{mA}$ (and $\le 23.42\ \mathrm{n}\Omega$ at $9.242\ \mathrm{mA}$). Stray-dipole torque is bounded above by $|m_{\mathrm{tot}}|B_{\mathrm{stray}}$ (whose $\hat{\ve{z}}$-torsional projection vanishes for an axial dipole in a transverse field and enters only via tilt), already suppressed by $\tau_{\mathrm{net}}/\tau_{m,\mathrm{stray}} = 3.7\times 10^5\text{--}8.6\times 10^5$ before quadrature rejection, while physical eccentricity clearance $\delta = 150\ \mathrm{nm}$ lies below the low-$T$ lock-in Lorentz limit $\delta r_{\mathrm{lock}} = 0.34\text{--}10.3\,\mu\mathrm{m}$.

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/Fig4_Coaxial_ReactionWheel_and_Thermometer.pdf}
  \caption{\textbf{Local-field-safe coaxial error budget, same-temperature shielding-boundary reversal, and solid-wire ratio thermometry.} \textbf{(a)} Low-temperature ($0.1\ \mathrm{K}$) worst-case signed net thermal-noise SNR ($|R_{os}| = 100$, $50\ \mathrm{kHz}$, $Q=5\times 10^5$) for all five $d = 14\text{--}15\lambda$ coaxial designs derated for narrow-gap $B_{\mathrm{local},\max}(\delta \le 150\ \mathrm{nm}) \le 0.8\,B_{c1}$ at $100\ \mathrm{s}$ (teal, white bar values) and $1000\ \mathrm{s}$ (navy), compared against concentric $100\ \mathrm{s}$ references (amber open circles), with geometric purity-error badges ($0.41\%\text{--}0.96\%$). \textbf{(b)} Priority same-temperature ($0.80\,T_c = 1.944\ \mathrm{K}$), same-current ($9.242\ \mathrm{mA}$) straight-section comparison plotting calibrated normalized recoil $F$ with $\pm 1\sigma$ ($1000\ \mathrm{s}$) benchmark thermal-noise error bars ($C_S=0.15, v_F=2\times 10^5\ \mathrm{m/s}$, zero common background, SC-BCS per-Ampere spin scaling factor $H(0.80) = 0.721$; signed $Z_{1000}$ annotated on each bar). The Nb-core coaxial wheel ($d = 14\lambda_0$, $F = +0.823 \pm 0.092$, $+8.98\sigma$) and the $X_0 = 20$ solid cubic wire ($R = 7.28\,\mu\mathrm{m}$) with two open opposing Nb return leads ($r_{\mathrm{Nb}} = 1.5\,\mu\mathrm{m}$, $0.50\,\mu\mathrm{m}$ gap, inset cross section; 52/48 mismatch $B_{\mathrm{pk}} = 0.613\,B_{c1}$, conditioned $-5.62\sigma$) exhibit opposite-sign recoil ($F = -0.661 \pm 0.117$). Enclosing the same solid wire inside a rigidly co-rotating closed $0.20\,\mu\mathrm{m}$ Nb sleeve flips the assembly recoil back to $F = +0.996 \pm 0.111$ ($+9.00\sigma$, hatched purple bar), demonstrating opposite signs across two distinct circumferential shielding boundaries; full operating windows ($[8.23, 9.84]\ \mathrm{mA}$ in-phase 52/48, $[8.28, 9.84]\ \mathrm{mA}$ at $1\%$ total transverse residual) and $C_S$ thresholds are detailed in Section~5.2. Plotting calibrated $F$ makes both the straight-section contrast ratio $\mathcal{R}_{\mathrm{geom}} = 1.11628$ (Eq.~\eqref{eq:three_assy_ratio}) and the modest $1.20\sigma$ separation between the two positive bars visually immediate; the top callout notes the complementary $0.92\,T_c$ ($3.856\ \mathrm{mA}$) direct contrast reaching $6.53\sigma$ in $1000\ \mathrm{s}$/assembly. \textbf{(c)} Solid-wire zero-crossing thermometer for Yuan et al.\ $\mathrm{Li}_2\mathrm{Pt}_3\mathrm{B}$ ($\lambda_0 = 364\ \mathrm{nm}, T_c = 2.43\ \mathrm{K}$): error bars show two-sided $\pm 5\ \mathrm{mK}$ half-difference propagation ($0.98\%$ at $R_{os}=10, X_0=20$; $0.27\%$ at $R_{os}=80, X_0=100$; two-fluid $\lambda(T)$ illustration only---quantitative $R_{os}$ extraction requires an independently measured $\lambda(T)$ curve and separate control of additive background $\beta = p/s$, branch crosstalk, and crossing-localization noise, Section~5.2).}
  \label{fig:exp}
\end{figure}

\subsection{Same-Temperature Geometry Sign Flip, Unified \texorpdfstring{$T$}{T}-Ramping, and Solid-Wire Thermometry}

To bridge the matched-core model in Fig.~\ref{fig:bdg}(c) directly to the Nb-core hardware in Table~\ref{tab:coax}, we evaluate the exact same self-consistent BCS microscopic response $(\rho_s(T), R_{os}(T), \chi_{Sq}(T)/D_s(T))$ on the unified Yuan $\mathrm{Li}_2\mathrm{Pt}_3\mathrm{B}$ $d = 14\lambda_0$ Nb-core coaxial wheel (where $\lambda_0 \equiv \lambda(0) = 364\ \mathrm{nm}$ is the zero-temperature penetration depth of the chiral superconductor, $X_0 \equiv R/\lambda_0$ denotes the zero-temperature dimensionless radius of solid-wire comparators, and $\lambda_{\mathrm{Nb}} = 50\ \mathrm{nm}$; Supplementary Table~S10(b), a conditional scenario combining our three-orbital BCS temperature dependence with Yuan low-$T$ device scales rather than a material-specific fit). As temperature rises, $\lambda(T) = \lambda_0/\sqrt{\rho_s(T)}$ expands so $d/\lambda(T)$ shrinks while $B_{c1}(T) \propto \rho_s(T)$ drops. Crucially, two temperature regimes must be kept distinct: maintaining $<1\%$ \emph{geometric} orbital error holds up to $t = 0.601$ along the model $R_{os}(T)$ curve ($t = 0.315$ uniformly for $|R_{os}| \le 100$), whereas at higher temperature the thick $d = 14\lambda_0$ coaxial wheel remains locked to the pure-spin sign well past the solid-wire crossings ($t_*^{\mathrm{sol}} = 0.573$ at $X_0 = 20$ and $0.700$ at $X_0 = 25$) and crosses zero only at $t_*^{\mathrm{cox},14} = 0.8824$ ($\Delta t_* = 0.1825$ vs.\ $X_0 = 25$, where $d/\lambda(T_*) = 6.87$). Recomputing the eccentric crowding factor $G(T)$ at every temperature shows that holding $I_{\mathrm{op}}^{(150)}(0) = 23.28\ \mathrm{mA}$ constant up to $t_*^{\mathrm{cox},14}$ would drive narrow-gap $B_{\mathrm{local}}(150\ \mathrm{nm})$ to $3.032\,B_{c1}(T)$ ($4.321\,B_{c1}(T)$ at $0.92\,T_c$), whereas ramping the current synchronously as $I(T) = I_{\mathrm{op}}^{(150)}(0)\,\rho_s(T)$ enforces $B_{\mathrm{local}}(150\ \mathrm{nm}, T) = 0.80\,[G(T)/G(0)]\,B_{c1}(T) \le 0.80\,B_{c1}(T)$ throughout ($0.729\,B_{c1}(T)$ at $t_*^{\mathrm{cox},14}$, $0.716\,B_{c1}(T)$ at $0.92\,T_c$). Including the consistent SC-BCS per-Ampere spin scaling factor $H(t) \equiv (\chi_{Sq}/D_s)_t / (\chi_{Sq}/D_s)_{0.05}$ ($H = 0.781$ at $0.70\,T_c$, $0.652$ at $0.92\,T_c$; Supplementary Table~S10(b)), the ramped signed thermal-noise SNR stays detectable on both sides of $t_*^{\mathrm{cox},14}$: $Z_{100} = +5.54\sigma$ ($+17.5\sigma$ in $1000\ \mathrm{s}$) at $0.70\,T_c$, and sign-reversed $Z_{100} = -2.03\sigma$ ($-6.42\sigma$ in $1000\ \mathrm{s}$, reaching $5\sigma$ in $606\ \mathrm{s}$ and requiring $Q \ge 3.03\times 10^5$ at $1000\ \mathrm{s}$) at $0.92\,T_c$ (near the crossing itself, the signal vanishes so $\delta r_{\mathrm{lock}}$ tightens to $28.9\ \mathrm{nm}$ at $0.88\,T_c$ and single-point $100\ \mathrm{s}$ thermal noise corresponds to $\sigma_T = 54.1\ \mathrm{mK}$, or $3.25\ \mathrm{h}$ for $5\ \mathrm{mK}$ precision---distinct from the thermometer's own $\pm 5\ \mathrm{mK}$ calibration).

\emph{Priority first experiment: two distinct same-temperature, same-current screening-boundary reversals and solid-wire return-path circuit (Fig.~\ref{fig:exp}(b), Supplementary Table~S10(c)--(d)).} Rather than locating $t_*^{\mathrm{cox},14}$ directly in the low-SNR crossing zone, a cleaner head-to-head test compares rigid assemblies at the \emph{single} temperature $T = 0.80\,T_c$ ($1.944\ \mathrm{K}$ for Yuan $\mathrm{Li}_2\mathrm{Pt}_3\mathrm{B}$) carrying the \emph{identical} chiral-section peak current $I_{\mathrm{chiral}} = 9.242\ \mathrm{mA}$ with a unified axial current sign and calibrated lock-in phase reference (noting that if the coaxial core $+I_z$ is taken as positive, the chiral shell return $-I_z$ must be sign-inverted). Two distinct sign-reversal comparisons must be separated clearly. First, comparing the \emph{same} $X_0 = 20$ solid chiral wire ($a_{20} = 0.04323$) with open return leads against the same wire enclosed inside a rigidly co-rotating closed Nb sleeve ($a_{\mathrm{sleeve}} = K a_{20} = 1.020\times 10^{-4}$) reverses the rigid-assembly recoil whenever $F_{20} < 0 < F_{\mathrm{sleeve}}$, whose upper threshold is set by $K a_{20}$ rather than $a_{\mathrm{Nb}}$ (yielding opposite signs in $6/7$ parametric model controls of Supplementary Table~S8(c), including $\lambda_{\mathrm{SOC}} = 0.10$ where $F_{20} = -12.193$ flips to $F_{\mathrm{sleeve}} = +0.9688$ while $F_{\mathrm{Nb}} = -0.3834$ stays negative; only $\lambda_{\mathrm{SOC}} = 0.70$, where $H = -0.791 < 0$ and all three assemblies share the same sign of $H F_j < 0$, fails to reverse). Second, comparing the open $X_0 = 20$ solid wire against the $d = 14\lambda_0$ Nb-core coaxial wheel ($a_{\mathrm{Nb}} = 0.004594$)---which also guarantees the three-assembly $+ / - / +$ ordering---is governed under shared cubic transfer, $\chi_{Sq} \neq 0$, and zero additive background by the narrower analytical window
\begin{equation}
  F_{20} < 0 < F_{\mathrm{Nb}} \iff \frac{1 - g_e^{-1}}{a_{20}} - 1 < R_{os} < \frac{1 - g_e^{-1}}{a_{\mathrm{Nb}}} - 1 \qquad (10.5794 < R_{os} < 107.9538),
  \label{eq:Ros_window}
\end{equation}
which narrows to $16.675 \le R_{os} \le 58.020$ for bare $1000\ \mathrm{s}$ $|Z| \ge 5\sigma$ on both devices and to $17.40 \le R_{os} \le 58.02$ once dual-lead inertia and 52/48 stray residual are included. Holding other inputs fixed and varying low-$T$ $\lambda_0$ at fixed physical radii and $\rho_s, R_{os} = 18.239$ preserves opposite signs across $226.7 < \lambda_0 < 472.8\ \mathrm{nm}$, bare $5\sigma$ across $336.7\text{--}426.9\ \mathrm{nm}$ (where the upper edge reaches $0.972\,B_{c1}$ on the eccentric coaxial wheel), and conditioned dual-lead $5\sigma$ plus eccentric $0.80\,B_{c1}$ safety across $349.4\text{--}378.6\ \mathrm{nm}$, whereas $\lambda_0 = 500\ \mathrm{nm}$ yields same-sign $F_{20} = -1.367, F_{\mathrm{Nb}} = -0.358$. At this baseline, the common threshold $a_* = 0.02602$ corresponds to $R_{\max} = 11.691\,\mu\mathrm{m}$ and $d_{\min} = 3.878\,\mu\mathrm{m}$ (these single-parameter sensitivity windows cannot be combined into a rectangular operating box). In our $N_k = 96$ SC-BCS parameter sweep at $0.80\,T_c$ (Supplementary Table~S8(c); seven parametric model controls rather than a material success rate), moderate $t_d$ and $\mu$ variations preserve both reversals ($5/7$ for coaxial vs.\ open wire, $6/7$ for same-wire open vs.\ closed sleeve), while the two extreme SOC rows explicitly separate the two tests ($\lambda_{\mathrm{SOC}} = 0.10$, $R_{os} = +152.1$) and show that low-$T$ purity budgets alone do not guarantee elevated-$T$ sign reversal ($\lambda_{\mathrm{SOC}} = 0.70$).

Crucially, specifying the achiral return path of the solid comparator is essential because its circumferential superconducting \emph{shielding boundary} directly governs the axial boundary condition $H_z(R) = 0$. Enclosing the $R = 7.28\,\mu\mathrm{m}$ solid chiral wire inside a rigidly co-rotating, multiply connected zero-fluxoid Nb sleeve ($0.20\,\mu\mathrm{m}$ gap, $0.20\,\mu\mathrm{m}$ wall, sleeve penetration depth $\lambda_{\mathrm{sl}} = \lambda_{\mathrm{Nb}} = 50\ \mathrm{nm}$) screens the external axial flux by $K = 0.002359$ (Supplementary Section~S6.1 Eq.~(S21), verified by 50-digit Bessel vs.\ ODE to $1.3\times 10^{-14}$). This lies far below the $0.80\,T_c$ negative-recoil threshold $K_{\mathrm{crit}} = 0.6019$, which would require $\lambda_{\mathrm{sl}} > \lambda_{\mathrm{sl,crit}} = 0.506\,\mu\mathrm{m}$ for an intact $0.20\,\mu\mathrm{m}$ sleeve (at $0.92\,T_c$, $K_{\mathrm{crit}} = 0.33575$ and $\lambda_{\mathrm{sl,crit}} = 0.342\,\mu\mathrm{m}$). The closed sleeve therefore flips the rigid-assembly recoil from $F_{\mathrm{free}} = -0.6614$ to $F_{\mathrm{assy}} = 1 - K(1-F_{\mathrm{free}}) = +0.9961$ ($+9.00\sigma$ in $1000\ \mathrm{s}$, Fig.~\ref{fig:exp}(b) hatched purple bar), eliminating the solid-vs.-coaxial sign flip (even at $\lambda_{\mathrm{sl}} = 200\ \mathrm{nm}$, $F_{\mathrm{assy}} = +0.7141$). Physically, decomposing the closed assembly's electronic angular momentum into the solid wire and the Nb sleeve separately (Supplementary Section~S6.1) proves that within this linear zero-fluxoid model, $0 < K < 1$ and the normalized wire current moment satisfies $W > 1$: hence whenever $F_{\mathrm{free}} < 0$, enclosing the wire always drives the wire share $F_{\mathrm{wire}} = 1 - (1-F_{\mathrm{free}})W < F_{\mathrm{free}} < 0$ strictly \emph{more} negative while the azimuthal sleeve screening share $F_{\mathrm{sleeve,term}} > 0$ drives the rigid assembly toward positive values, flipping the sign of $F_{\mathrm{assy}}$ if and only if $K < 1/(1-F_{\mathrm{free}})$ (analytic comparison bounds bracket $F_{\mathrm{assy}} \in [+0.99587, +0.99629]$ at $0.80\,T_c$). Explicitly, at $0.80\,T_c$ the chiral wire contributes $F_{\mathrm{wire}} = -7.002$ while the azimuthal screening current in the closed Nb sleeve contributes $F_{\mathrm{sleeve,term}} = +7.998$, summing to $F_{\mathrm{assy}} = +0.996$ (at $0.92\,T_c$: $-9.624 + 10.619 = +0.995$). Thus the bare spin inside the chiral wire never flips sign; the measured reversal belongs to the \emph{entire rigidly co-rotating assembly}, explaining why rigid mechanical coupling between wire and sleeve is essential and why reversal alone cannot be interpreted as spin inversion. Importantly, in this linear infinite-length zero-fluxoid model at fixed geometry and fixed wire/sleeve penetration depths $(\lambda,\lambda_{\mathrm{sl}})$, $K$ depends exclusively on the sleeve's capacity to carry \emph{azimuthal} screening currents and is independent of its net axial return current: rerouting $100\%$ of the axial return current through external side leads while leaving an intact closed Nb sleeve around the chiral wire still leaves $K = 0.002359$ and $F_{\mathrm{assy}} = +0.9961$, providing a sharp negative control distinguishing circumferential shielding from mere axial lead rerouting. Accordingly, comparing an \emph{open} return against a rigidly co-rotating \emph{closed} Nb sleeve on the same solid chiral wire represents a \emph{same-wire shielding-boundary comparison across two separate assemblies} (or would require physically interrupting the full-length circumferential superconducting path in situ and re-solving the slotted geometry; merely co-mounting both straight sections on one rigid rotor raises straight-section inertia to $1.346\times$ bare, reducing the idealized open/closed benchmarks to $-5.39\sigma / +8.16\sigma$).

To preserve $H_z(R) = 0$ and $F = -0.6614$ cleanly while staying safely below $B_{c1}(T)$, we solve the exact 2D multi-cylinder London multipole BVP ($N = 160$, 4096-point boundary residuals evaluated across all six open-wire configurations: $\le 2.15\times 10^{-9}$ overall and $\le 3.95\times 10^{-13}$ for the $0.50\,\mu\mathrm{m}$ dual leads; Supplementary Table~S10(d)). A single-side Nb return wire ($r_{\mathrm{Nb}} = 1.5\,\mu\mathrm{m}, 0.20\,\mu\mathrm{m}$ gap) drives local solid peak field to $2.646\ \mathrm{mT} = 1.441\,B_{c1}(T)$ at $9.242\ \mathrm{mA}$ (dropping to $-3.31\sigma$ thermal-only if derated to $0.800\,B_{c1}$ at $5.130\ \mathrm{mA}$), whereas \emph{two open opposing simply-connected Nb return wires} ($r_{\mathrm{Nb}} = 1.5\,\mu\mathrm{m}$, $0.50\,\mu\mathrm{m}$ gap, center spacing $9.28\,\mu\mathrm{m}$; Fig.~\ref{fig:exp}(b) inset) keep exterior vacuum connected to infinity. Taking the same return-current sign convention along both return leads, we write $I = I_1 + I_2$ and define the complex split asymmetry $\epsilon \equiv (I_1 - I_2)/I$ (so an in-phase 52/48 split corresponds to $\mathrm{Re}\,\epsilon = 0.04$, with straight-section differential voltage $\Delta V = i\omega_0 L_d I\epsilon$ in the absence of added branch impedance). Under symmetric AC excitation, the natural 50/50 split gives chiral peak field $1.085\ \mathrm{mT} = 0.591\,B_{c1}(T)$, $d_{\mathrm{eff}} = 0$, and thermal-noise straight-section budget $-5.64\sigma$ ($+23.96\%$ parallel-axis inertia vs.\ $-6.28\sigma$ bare). Imposing an in-phase 52/48 mismatch tolerance test (straight-section differential inductance $L_d = 257.0\ \mathrm{pH}$, $\omega_0 L_d = 80.7\,\mu\Omega$ at $50\ \mathrm{kHz}$, corresponding to $29.8\ \mathrm{nV}$ straight-section differential voltage or $L_t = 21.4\ \mathrm{pH}$ series trim) keeps peak chiral field at $1.126\ \mathrm{mT} = 0.613\,B_{c1}(T)$ and Nb peak fields at $1.368, 1.268\ \mathrm{mT}$. Across all seven ramp temperatures, holding 52/48 keeps the chiral peak field $\le 0.670\,B_{c1}(T)$ (with a passive fixed trim $L_t = 21.41\ \mathrm{pH}$ plus $R_2 = 10\ \mathrm{n\Omega}$ tuned at $0.80\,T_c$, branch-1 real current share drifts from $52.19\%$ at $0.10\,T_c$ to $51.80\%$ at $0.92\,T_c$ with peak field $\le 0.672\,B_{c1}(T)$, while the $1\%$ transverse-residual bound applies at nominal $0.80\,T_c$ and cannot be extrapolated near zero crossings). This 52/48 mismatch limits the shielded transverse dipole lever arm to $d_{\mathrm{eff}} = 0.1480\,\mu\mathrm{m}$ ($0.399\%$ lock-in stray residual at $1\ \mathrm{nT}, 1\ \mathrm{mrad}$) and delivers a conditioned straight-section budget of $-5.62\sigma$ in $1000\ \mathrm{s}$ at the nominal $9.242\ \mathrm{mA}$ working point against the $+8.98\sigma$ Nb-core coaxial wheel.

Under this in-phase 52/48 ($0.399\%$ residual), $C_S = 0.15, v_F = 2\times 10^5\ \mathrm{m/s}$, zero-common-background baseline, the straight-section shared peak-current window is $[8.23, 9.84]\ \mathrm{mA}$ (unrounded $8.221\text{--}9.846\ \mathrm{mA}$), bounded below at $8.221\ \mathrm{mA}$ by the open dual-lead solid wire's $5\sigma$ ($1000\ \mathrm{s}$) detection threshold and above at $9.846\ \mathrm{mA}$ by the $150\ \mathrm{nm}$-eccentric Nb-core coaxial wheel reaching the $0.80\,B_{c1}(T)$ local vortex-free ceiling. However, these margins cannot be consumed simultaneously: inserting $R_2 = 10\ \mathrm{n\Omega}$ in series with $L_t = 21.4\ \mathrm{pH}$ keeps branch heating at $0.098\ \mathrm{pW} < 1\ \mathrm{pW}$ and total transverse residual at $0.9685\% < 1\%$ under deterministic worst-case $|\delta\phi| \le 1\ \mathrm{mrad}$ ($|\mathrm{Im}\,\epsilon| = 5.71\times 10^{-5}$, nominal $-5.59\sigma$), yet lowers the $8.23\ \mathrm{mA}$ edge to $-4.977\sigma$. Allowing the full $1\%$ total transverse residual budget tightens the straight-section window to $[8.28, 9.84]\ \mathrm{mA}$ (lower bound $8.271\ \mathrm{mA}$; Supplementary Table~S11(b)). Treating $\delta\phi$ instead as illustrative zero-mean Gaussian $1\ \mathrm{mrad}$ RMS phase noise gives $0.695\%$ total RMS residual and $86.0\%$ single-segment probability below $1\%$, whereas an adverse one-sided $95\%$ ($1.645\ \mathrm{mrad}$) realization raises the residual to $1.226\%$ ($-4.994\sigma$ at $8.28\ \mathrm{mA}$, remaining $-5.574\sigma$ at $9.242\ \mathrm{mA}$). Similarly, scaling the model-assumed spin efficiency via $u \equiv (C_S/0.15)(2\times 10^5\ \mathrm{m\,s^{-1}}/v_F)$ gives $|Z| = (I/9.242\ \mathrm{mA})(5.643\,u - 0.0225)$ for the in-phase 52/48 straight section: achieving $5\sigma$ in $1000\ \mathrm{s}$ at fixed $v_F$ requires $C_S \ge 0.1335$ at $9.242\ \mathrm{mA}$ ($0.1254$ at $9.84\ \mathrm{mA}$), while at $C_S = 0.10$ the sign reversal persists at $-3.74\sigma$ ($-3.98\sigma$ at $9.84\ \mathrm{mA}$).

Single-factor margins at $9.242\ \mathrm{mA}$ ($C_S = 0.15$) are $Q \ge 3.96\times 10^5$, extra mount inertia $\le +0.327\times$ bare wire, adverse $1\omega_0$ parasitic torque $\le 3.77\times 10^{-23}\ \mathrm{N\cdot m}$, and complex split phase imbalance $|\mathrm{Im}\,\epsilon| \lesssim 6.02\times 10^{-5}$ at 52/48 (for $<1\%$ residual, corresponding to $44.9\ \mathrm{pV}$ unloaded straight-section quadrature voltage or $46.8\ \mathrm{pV}$ with series trim $L_t$, referenced to $i\omega_0 L_d I\epsilon$). Keeping total-current lead heating below $1\ \mathrm{pW}$ requires $R_{\mathrm{ac}} \le 23.42\ \mathrm{n}\Omega$ at $9.242\ \mathrm{mA}$ ($20.66\ \mathrm{n}\Omega$ at $9.84\ \mathrm{mA}$, distinct from single-branch $R_2$). Deducting branch-2 $10\ \mathrm{n\Omega}$ heating at each ramped current from a shared $1\ \mathrm{pW}$ total-heating budget leaves $21.11\ \mathrm{n}\Omega$ at $0.80\,T_c$, $4.12\ \mathrm{n}\Omega$ at the solid-20 crossing, and $1.41\ \mathrm{n}\Omega$ (conservative design cap $\le 1.40\ \mathrm{n}\Omega$) at $0.10\,T_c$.

Beyond transverse stray-field torques, any uncancelled \emph{in-phase} axial parasitic loop area $|A_z^{\mathrm{eff}}|$ (after shielding and blank subtraction) generates a zero-stray-field $1\omega_0$ orbital recoil torque $|\tau_z| = (2m_e/e)\omega_0 I |A_z^{\mathrm{eff}}|$ whose entire $3.77\times 10^{-23}\ \mathrm{N\cdot m}$ margin corresponds to $|A_z^{\mathrm{eff}}| \le 0.00114\,\mu\mathrm{m}^2$ ($0.000104\,\mu\mathrm{m}^2$ for $1\%$ of signal), requiring mirror-symmetric end terminations and calibrated blank/enantiomer differencing. Directly subtracting an independent equal-noise $1000\ \mathrm{s}$ blank lowers $-5.62\sigma$ by $\sqrt{2}$ to $-3.97\sigma$ ($3166\ \mathrm{s}$ total for $5\sigma$), though this penalty does not apply if the blank is diagnostic or calibrated to higher precision. Enantiomer half-differencing preserves total integration time under independent equal-variance noise and equal-and-opposite signal amplitudes without removing chiral-odd, current-odd backgrounds. Because 3D end-terminations, joints, mounts, and thermal links are not yet included, $-5.62\sigma$ is strictly a conditioned straight-section budget rather than a full-apparatus guarantee.

\emph{Rank-2 bare-spin identifiability limit, background-free three-assembly test, and complementary $0.92\,T_c$ contrast (Supplementary Table~S11(a)).} Writing calibrated, common-unit, polarity-aligned readings across the four $0.80\,T_c$ assemblies (Nb-core coax, solid $20$, solid $25$, and closed sleeve, indexed by $j$) as $y_j = s - b\,a_j + p$---where $s$ is the bare-spin term, $b = s(1+R_{os})/(1-g_e^{-1})$ ($s\neq 0$) is the total-moment geometric slope, and $p$ is any assembly-common chiral-odd, current-odd additive background (e.g., an equilibrium supercurrent-induced chiral phonon angular momentum \cite{Yokoyama2026} integrated over matched chiral sections)---the $4\times 3$ design matrix with rows $(1, -a_j, 1)$ has strictly \emph{rank~2} (minimum singular value $1.1\times 10^{-18}$, machine zero). Consequently, shifting $(s, p) \to (s+\delta, p-\delta)$ at fixed $b$ leaves all four readings invariant: for example, $(s, p, R_{os}) = (1, 0, 18.239)$ and $(0.5, 0.5, 37.477)$ (sharing the same total-moment slope $b \simeq 38.4326$, and even $s=0, p=1$ where $R_{os}$ is undefined) yield identical mechanical readings across all four geometries to $<2.3\times 10^{-16}$.

Multi-geometry measurements therefore support a two-tier experimental protocol. In \emph{Tier~1 (polarity reversal)}, requiring only matched polarity and lock-in phase (unknown positive per-assembly gains allowed), opposite signs persist at the conditioned 52/48 adverse shift across $-0.996 < p < +0.6588$ for the priority same-wire open-vs.-closed sleeve pair (expected joint $5\sigma$ at $9.242\ \mathrm{mA}$, $1000\ \mathrm{s}$/assembly across $-0.442 \lesssim p \lesssim +0.0727$). For the Nb-core coaxial wheel vs.\ open wire (or all three assemblies simultaneously), opposite signs persist across $-0.823 < p < +0.6588$ (expected joint $5\sigma$ across $-0.365 \lesssim p \lesssim +0.0727$; e.g., at $p = -0.40$ the open wire yields $-9.03\sigma$ and the closed sleeve $+5.38\sigma$, while the Nb-core wheel sits at $+4.62\sigma$, and at $p = +0.01$ the $8.23\ \mathrm{mA}$ open-wire edge dips to $-4.93\sigma$). In \emph{Tier~2 (quantitative background-free screening contrasts)}, calibrating relative mechanical response, gain, and effective current across the three $0.80\,T_c$ assemblies cancels any common additive $p$ in the pairwise contrasts $\Delta y_{\mathrm{Nb}} \equiv y_{\mathrm{Nb}}-y_{20} = +1.485$ ($9.96\sigma$ conditional) and $\Delta y_{\mathrm{slv}} \equiv y_{\mathrm{sleeve}}-y_{20} = +1.658$ ($10.26\sigma$ conditional; correlation $r_{\Delta y} = 0.573$ through shared $y_{20}$). Their ratio yields the straight-section geometric screening contrast
\begin{equation}
  \mathcal{R}_{\mathrm{geom}} \;\equiv\; \frac{y_{\mathrm{sleeve}} - y_{20}}{y_{\mathrm{Nb}} - y_{20}} \;=\; \frac{a_{20}(1 - K)}{a_{20} - a_{\mathrm{Nb}}} \;=\; 1.11628,
  \label{eq:three_assy_ratio}
\end{equation}
which requires no fitted common background $p$, total-moment slope $b$, or common multiplicative gain once penetration depths, dimensions, and straight-section boundary conditions are specified. Because $\mathcal{R}_{\mathrm{geom}}$ is invariant under affine shifts $a_j \mapsto A + B a_j$, determining dimensional $b = \Delta y_{\mathrm{Nb}}/(a_{20}-a_{\mathrm{Nb}})$ requires calibrated $\Delta y_{\mathrm{Nb}}$ and absolute gain, while $\mathcal{R}_{\mathrm{geom}}$ requires a resolvable denominator $\Delta y_{\mathrm{Nb}} \neq 0$. Statistically, Eq.~\eqref{eq:three_assy_ratio} is best tested via the unbiased cross-multiplied linear residual $\mathcal{L}(w) \equiv \Delta y_{\mathrm{slv}} - w\Delta y_{\mathrm{Nb}} = y_{\mathrm{sleeve}} - w y_{\mathrm{Nb}} + (w-1)y_{20} = 0$ ($\sigma_{\mathcal{L}} = 0.1514$ at $w = 1.11628$ in $1000\ \mathrm{s}$, alongside the third-radius check $D_{\mathrm{lin}} = F_{25} - (1-w_{25})F_{\mathrm{Nb}} - w_{25} F_{20} = 0$ with $w_{25} = 0.7600$, bare $\sigma_{D} = 0.184$). Crucially, the $\sim 10\sigma$ pairwise contrasts against $y_{20}$ do \emph{not} imply $10\sigma$ precision on $\mathcal{R}_{\mathrm{geom}}$ itself: testing $w_0 = 1$ ($\mathcal{L}(1) = y_{\mathrm{sleeve}} - y_{\mathrm{Nb}} = +0.173 \pm 0.144$, cancelling $y_{20}$ identically) yields only $1.20\sigma$ separation in $1000\ \mathrm{s}$/assembly (predicted $95\%$ Fieller interval $[0.931, 1.341]$ under known Gaussian thermal noise). Under ideal white-noise scaling, resolving $w_0 = 1$ at $0.80\,T_c$ to $3\sigma$ ($5\sigma$) requires $\sim 1.73\ \mathrm{h}$ ($4.81\ \mathrm{h}$) per positive-response assembly (two-sided $80\%$ power: $2.84\ \mathrm{h}$ / $6.57\ \mathrm{h}$), and at $p = 0$ opposite relative gain errors of $\pm 9.49\%$ make the two positive assemblies equal. Moreover, $w$ depends on device parameters ($\pm 1\%$ chiral $\lambda \implies [1.108, 1.125]$; $\pm 50\ \mathrm{nm}$ coaxial wall $\implies [1.107, 1.126]$; $\lambda_{\mathrm{Nb}} = 40\text{--}60\ \mathrm{nm} \implies [1.118, 1.113]$; two-fluid $\rho_s$ control $1.022$; unsubtracted $52/48$ worst-case residual shifts $w$ to $1.11648$) and finite-length ends: in an axisymmetric $L = 1\ \mathrm{mm}$ fixed-source test with open solid/sleeve ends vs.\ mixed-capped coax, end fringing shifts $w$ by $+1.6\%$ to $1.1341$ ($0.17\,\sigma_{\mathcal{L}}$) while moving the open-solid $5\sigma$ current threshold from $8.221$ to $8.527\ \mathrm{mA}$, confirming that $[8.23, 9.84]\ \mathrm{mA}$ and $1.11628$ are straight-section benchmarks rather than end-corrected hardware bounds.

To distinguish the closed Nb sleeve from the Nb-core coaxial wheel decisively within $1000\ \mathrm{s}$/assembly---without multi-hour integration---we add a \emph{complementary elevated-temperature contrast point} at the ramped operating point $T = 0.92\,T_c$ ($2.236\ \mathrm{K}$), $I = 3.856\ \mathrm{mA}$ (Supplementary Table~S11(a)). Because the coaxial wheel has already crossed $t_*^{\mathrm{cox},14} = 0.8824$ and reversed to $F_{\mathrm{Nb}} = -1.673$ ($-6.42\sigma$) while the closed Nb sleeve remains strongly positive at $F_{\mathrm{sleeve}} = +0.995$ ($+3.16\sigma$), their common-background-cancelling direct difference $y_{\mathrm{sleeve}} - y_{\mathrm{Nb}} = +2.668$ reaches \textbf{$6.53\sigma$ in $1000\ \mathrm{s}$/assembly} (mean $5\sigma$ in $586\ \mathrm{s}$/assembly, or $800\ \mathrm{s}$/assembly for $80\%$ detection power under known Gaussian thermal noise; splitting $1000\ \mathrm{s}$ total equally across the two assemblies gives $4.62\sigma$; $5.4\times$ stronger than the $1.20\sigma$ separation at $0.80\,T_c$). At $0.92\,T_c$, one should evaluate the direct difference $y_{\mathrm{sleeve}} - y_{\mathrm{Nb}}$ rather than forming the ratio $\mathcal{R}_{\mathrm{geom}}$ (denominator $y_{\mathrm{Nb}} - y_{20}$ is only $0.72\sigma$, crossing zero near $0.925\,T_c$) or demanding simultaneous opposite-sign $5\sigma$ single-device readings under a common $p$ (which would require $p \ge +0.579$ for $+5\sigma$ on the sleeve vs.\ $p \le +0.371$ for $-5\sigma$ on the Nb-core wheel, an empty intersection at $1000\ \mathrm{s}$). This elevated-$T$ contrast is explicitly conditional on the crystal's $\lambda(T)$ and efficiency: $C_S = 0.10$ yields $4.35\sigma$, lowering $\lambda$ by $-5\%$ gives $5.13\sigma$, and substituting two-fluid $\lambda(T)$ leaves $F_{\mathrm{Nb}} = +0.372 > 0$, reinforcing that $\lambda(T)$ must be measured directly on the target crystal. Across both temperatures, pairwise contrasts test electromagnetic boundary screening cleanly (assuming matched $p$ across assemblies, no geometric-proportional parasitic $\propto a_j$, and calibrated relative gain and phase), whereas uniquely isolating the bare-spin intercept $s$ still requires an independent external constraint on $s$ or $p$ together with control of the Section~2.2 relativistic residuals.

Complementing the coaxial wheel, a \emph{solid} cubic chiral micro-wire of radius $R$ determines the signed orbital-to-spin ratio $R_{os}(T_*) = m_{\mathrm{orb},z}(T_*)/m_{\mathrm{spin},z}(T_*)$ from the zero-crossing temperature $T_*$ where $L_{\mathrm{lat},z}(T_*) = 0$ without multiplicative torque or current-gain calibration (subject to the additive-background bias below):
\begin{equation}
  R_{os}(T_*) \;=\; \frac{1 - g_e^{-1}}{S_O(X_*)} - 1, \qquad X_* \equiv \frac{R}{\lambda(T_*)}.
  \label{eq:R_os_inversion}
\end{equation}
For a continuous temperature-dependent ratio $R_{os}(T)$ and continuously diverging $\lambda(T\to T_c^-)$ with $\chi_{Sq}(T_*) \neq 0$, a sufficient condition guaranteeing at least one zero crossing is $R_{os}(0) < (1-g_e^{-1})/S_O(X_0) - 1$ together with $R_{os}(T_c^-) > -1/g_e \approx -0.499$. When a fractional additive background $\beta(T) \equiv p(T)/s(T)$ ($s\neq 0$) is present but neglected in Eq.~\eqref{eq:R_os_inversion}, the true and inverted ratios at the observed zero crossing satisfy $R_{\mathrm{true}} = (1+\beta)(1-g_e^{-1})/a_* - 1$ and $R_{\mathrm{inv}} - R_{\mathrm{true}} = -\beta(1+R_{\mathrm{true}})/(1+\beta)$. On our $N_k=96$ SC-BCS curves ($T_c = 2.43\ \mathrm{K}$), an unmodelled $\beta = +1\%$ shifts the zero crossings by $+15.38\ \mathrm{mK}$ (solid $20$, $T_*/T_c = 0.5728$), $+10.83\ \mathrm{mK}$ (solid $25$, $0.6999$), and $+1.00\ \mathrm{mK}$ (Nb-core coax, $0.8824$) while biasing $R_{\mathrm{inv}}$ by $-1.054\%, -1.049\%$, and $-1.041\%$, respectively; limiting this bias alone to $<1\%$ for either sign on the moving root requires $|\beta| < 0.00930$ near the solid-20 crossing (Supplementary Table~S11(c)). On the solid-20 open dual-lead wire at $t_* = 0.5728$ ($I = 17.66\ \mathrm{mA}$), single-point $1000\ \mathrm{s}$ thermal noise corresponds to a crossing-localization standard deviation of $68.3\ \mathrm{mK}$ ($\sim 51.9\ \mathrm{h}$ linearized to reach $5\ \mathrm{mK}$, distinct from thermometer calibration). Meanwhile, uncancelled branch crosstalk shifts $t_*$ by $\pm 3.4\ \mathrm{mK}$ (inductive) or $-8.31 / +8.21\ \mathrm{mK}$ ($+0.56\% / -0.56\%$ $R_{os}$ bias at $R_2 = 10\ \mathrm{n\Omega}$, an assembly-specific engineering shift distinct from common $p$). Combining same-sign $\beta$ and $R_2 = 10\ \mathrm{n\Omega}$ crosstalk on the solid-20 moving root under deterministic $|\delta\phi| \le 1\ \mathrm{mrad}$ tightens the $<1\%$ both-signs ceiling from $|\beta| < 0.00930$ to $|\beta| < 0.00403$ (or $|\beta| < 0.00263$ under an adverse $1.645\ \mathrm{mrad}$ phase realization).

Because $R_{os}$ depends directly on $X_* = R/\lambda(T_*)$ with logarithmic sensitivity $\partial R_{os}/\partial\ln X_* \approx X_*$ at large $X_*$, accurate inversion requires thermometry ($\delta T$), zero-crossing fit precision, separate control of $\beta(T)$ and relativistic residuals, and an independently measured $\lambda(T)$ profile (e.g., tunnel-diode oscillator or $\mu$SR). Indeed, our self-consistent BCS calculation in Section~4 shows that naively assuming a two-fluid $(1-t^4)^{-1/2}$ profile instead of the true microscopic $\lambda(T)$ introduces a $+17.3\%$ systematic bias in $R_{os}$ at $t_*^{\mathrm{sol}} = 0.700$. Figure~\ref{fig:exp}(c) and Supplementary Table~S10(a) quantify the two-fluid thermometry and $\delta X_*/X_*$ error channels alone (excluding additive-background $\beta$ and relativistic biases) for Yuan $\mathrm{Li}_2\mathrm{Pt}_3\mathrm{B}$ ($\lambda_0 = 364\ \mathrm{nm}, T_c = 2.43\ \mathrm{K}$), reporting two-sided $\pm 5\ \mathrm{mK}$ half-differences and the independent extra $\delta X_*/X_*$ ceiling for $<1\%$ root-sum-square error assuming $T_*$ is resolved to $\pm 5\ \mathrm{mK}$. At $X_0 = 20$ ($R = 7.28\,\mu\mathrm{m}$), $\pm 5\ \mathrm{mK}$ contributes $0.98\%$ at $R_{os} = 10$ ($T_*/T_c = 0.8939$) and $0.25\%$ at $R_{os} = 15$ ($0.7254$, requiring $\delta X_*/X_* \le 0.85\%$); at $X_0 = 100$ ($R = 36.4\,\mu\mathrm{m}$), $\pm 5\ \mathrm{mK}$ contributes $1.25\%$ at $R_{os} = 50$ ($0.9244$) and $0.27\%$ at $R_{os} = 80$ ($0.7574$, conservative ceiling $\delta X_*/X_* \le 0.93\%$).

\subsection{Why Stationary Recoil Beats Rotating SQUID Readout}

Although Theorem~1 also predicts a forward rotating-rod flux signal $\Phi_{\mathrm{sig}} \approx C_S (g_e - 1)(L f_{\mathrm{rot}}/v_F)\,\Phi_0$ in a closed superconducting loop rotating at $f_{\mathrm{rot}}$, our quantitative Sagnac budget (Supplementary Table~S12) reveals an acute alignment bottleneck. For the three chiral axial rods ($\mathrm{Li}_2\mathrm{Pt}_3\mathrm{B}$, $\mathrm{Mo}_3\mathrm{Al}_2\mathrm{C}$, and Chiral HF; $L = 1\ \mathrm{cm}, f_{\mathrm{rot}} = 1\ \mathrm{kHz}$, return-loop area $A_{\mathrm{loop}} = 6\times 10^{-6}\ \mathrm{m}^2$), the pure-spin flux is $\Phi_{\mathrm{sig}} = 3.34\times 10^{-6}\text{--}1.00\times 10^{-4}\,\Phi_0$, whereas any loop tilt $\delta\theta$ picks up ordinary London--Sagnac flux at slope $K_{\mathrm{Sag}} = 207.3\,\Phi_0/\mathrm{rad}$. Single-rod readout therefore requires dynamic alignment to $16.1\text{--}483\ \mathrm{nrad}$; even an enantiomer-pair differential measurement targeting $1\%$ Sagnac rejection requires the combined error $|\Delta\theta + \bar\theta\,\Delta A/A|$ to satisfy single-variable limits $\Delta\theta_{\mathrm{diff}} \le 0.322\text{--}9.67\ \mathrm{nrad}$ ($0.725\ \mathrm{nrad}$ for $\mathrm{Li}_2\mathrm{Pt}_3\mathrm{B}$) and $\Delta A/A \le 3.22\text{--}96.7\ \mathrm{ppm}$ at $100\,\mu\mathrm{rad}$ common tilt. Non-chiral polar $C_{4v}$ $\mathrm{CePt}_3\mathrm{Si}$ has no enantiomers and is tracked separately as a transverse rotating-slab benchmark (benchmark inputs $C_S^* = 0.25, v_F^* = 10^4\ \mathrm{m/s}$, interior pickup away from orbital-dominated surfaces, with antiferromagnetic order below $T_N = 2.2\ \mathrm{K}$ requiring separate modeling): because the signal follows $\Phi = \eta_\Omega(\eta_{\mathrm{pol}}\Phi_E + K_{\mathrm{Sag}}\theta)$ ($\eta_{\mathrm{pol}} = \pm 1$ polar axis, $\eta_\Omega = \pm 1$ rotation sense), reversing $\ve{\Omega}$ alone leaves ordinary Sagnac flux uncancelled (requiring $12.1\ \mathrm{nrad}$ absolute tilt for $1\%$ error), whereas reversing the polar axis at fixed $\ve{\Omega}$ yields the $24.2\ \mathrm{nrad}$ / $242\ \mathrm{ppm}$ differential limit. By exact reciprocity, the stationary coaxial AC reaction wheel probes the same thermodynamic free-energy cross-derivative without macroscopic rotation or Sagnac pickup; subject to the relativistic-residual ($X_{\mathrm{rel}}$) and geometry-independent additive-background ($p$) bounds of Sections~2.2 and~5.2, calibrated relative lock-in phase, and current-to-momentum conversion via measured $\lambda$, it provides an experimental route toward $\chi_{Sq}$, whereas the solid-vs.-coaxial sign flip, open-vs.-closed shielding-boundary reversal, background-free three-assembly contrast ratio $\mathcal{R}_{\mathrm{geom}} = 1.11628$ (with relative gain calibration), and $T_*$ split directly test Meissner geometric filtering.

\section{Discussion and Outlook}

The spin--orbital filter developed here turns two apparent obstacles of noncentrosymmetric superconductivity---Meissner screening of bulk magnetoelectricity and the bare-mass London field---into a geometry-controllable probe of superconducting magnetoelectric recoil. Most directly, at the \emph{same} temperature ($0.80\,T_c$) and chiral-section current ($9.24\ \mathrm{mA}$), comparing a solid cubic micro-wire ($X_0 = 20$) paired with two open opposing Nb return leads ($F = -0.661$, conditioned straight-section budget $-5.62\sigma$ in $1000\ \mathrm{s}$) against the same wire enclosed inside a rigidly co-rotating closed Nb sleeve ($F = +0.996 = -7.002 + 7.998$, $+9.00\sigma$; invariant under external axial return rerouting) provides an immediate, multiplicative-gain-insensitive rigid-assembly recoil reversal under benchmark thermal-noise assumptions ($C_S = 0.15, v_F = 2\times 10^5\ \mathrm{m/s}, Q = 5\times 10^5$). This boundary reversal is complemented by the Nb-core coaxial wheel comparator ($F = +0.823$, $+8.98\sigma$; opposite-sign window Eq.~\eqref{eq:Ros_window}), the background-cancelling straight-section three-assembly ratio $(y_{\mathrm{sleeve}}-y_{20})/(y_{\mathrm{Nb}}-y_{20}) = 1.11628$ (Eq.~\eqref{eq:three_assy_ratio}), the elevated-$0.92\,T_c$ ($3.86\ \mathrm{mA}$) direct sleeve-vs.-coaxial contrast ($6.53\sigma$ in $1000\ \mathrm{s}$/assembly), and the separated zero-crossing temperatures $T_*^{\mathrm{sol}}$ vs.\ $T_*^{\mathrm{cox}}$ under synchronized current ramping.

Three clear scope boundaries guide future theoretical and experimental work. First, as proved by our $4\times 4$ Dirac--Pauli Foldy--Wouthuysen expansion (Eq.~\eqref{eq:FW_o1c2}), exact orbital cancellation is strictly a nonrelativistic $O(c^0)$ theorem; while the low-energy $\{H_0, K_{\mathrm{op}}\}$ ($K_{\mathrm{op}} = L_z+2S_z$) Bloch surrogate satisfies an analytically proved total-derivative cancellation ($B + C \equiv 0$) in both superconducting and normal states and our 3600-point spherical KS-LDA calculations fix traceable atomic diagonal spin-shift estimate ranges for $\mathrm{Nb}\ 4d, \mathrm{Pt}\ 5d, \mathrm{Ce}^0\ 4f$, and $\mathrm{Ce}^{3+}\ 4f$, establishing full solid-state bounds on microscopic Eq.~\eqref{eq:FW_o1c2} interband projection residuals and all core--valence matrix elements of $\{V_{\mathrm{lat}}, L_z+g_e S_z\}$, rotational SOC, and $\delta\ve{A}_{\mathrm{ion}}$ in $5d$/$4f$ superconductors (such as $\mathrm{Li}_2\mathrm{Pt}_3\mathrm{B}$ vs.\ lighter $\mathrm{Li}_2\mathrm{Pd}_3\mathrm{B}$ \cite{Yuan2006}) will require four-component relativistic DFT+Wannier calculations. Second, total angular-momentum conservation \cite{Wells2019} partitions lattice recoil into rigid-body rotation and internal chiral phonon angular momentum \cite{Yokoyama2026} ($L_{\mathrm{lat},z} = L_{\mathrm{rigid},z} + L_{\mathrm{ph},z}$); at $f_0 = 50\ \mathrm{kHz}$ and $T = 0.1\ \mathrm{K} \ll \Theta_D$, acoustic phonon relaxation transfers transient momentum rapidly to the rigid torsional mode, while any steady-state supercurrent-induced chiral phonon angular momentum \cite{Yokoyama2026} enters as a common additive background $p$ across assemblies when effective chiral length, current, and torque-response factors are matched (if individual assemblies carry distinct $p_j$, pairwise differences retain $p_j - p_k$). As established in Section~5.2, common $p$ cancels identically in the calibrated pairwise contrasts and the third-radius check $D_{\mathrm{lin}} = 0$ (testing relative geometric screening and, with absolute gain calibration, the slope $b$), whereas separating bare spin $s$ from $p$ requires an independent external constraint beyond multi-assembly recoil readings alone. Third, on the engineering side, while our outer-domain-converged ($7680\,\mu\mathrm{m}$) 2D axisymmetric $L = 1\ \mathrm{mm}$ Q2 finite-element solutions confirm $>8600\times$ end-leakage suppression by Nb caps/chokes (down to $0.344\%\text{--}1.26\%$ of headroom in the isolated limit) and our 2D multi-cylinder multipole budget establishes the balanced dual-Nb-lead solid return circuit ($L_d = 257.0\ \mathrm{pH}$), full 3D non-axisymmetric modeling of feed corners, mirror-symmetric end-terminations ($|A_z^{\mathrm{eff}}| \ll 10^{-3}\,\mu\mathrm{m}^2$), mount-plus-lead inertia, blank-subtraction noise budgets, local $I_c(T)$, sub-$\mathrm{n}\Omega$ lead/joint dissipation, differential lead phase ($|\mathrm{Im}\,\epsilon| \lesssim 6.0\times 10^{-5}$), and elevated-$T$ Nb shield/background torques represents the concrete next step toward laboratory realization.

\section*{Data and Code Availability}
All symbolic SymPy derivations (the $4\times 4$ Dirac--Pauli Foldy--Wouthuysen expansion, polar slab ODE, coaxial compensation asymptote, and Bloch surrogate total-derivative identity), spherical Kohn--Sham LDA atomic solvers (nonrelativistic and scalar-relativistic ZORA), plane-wave Bloch and bounded continuum exact-diagonalization scripts, arbitrary-precision coaxial, choke, closed-sleeve, and 2D axisymmetric $L = 1\ \mathrm{mm}$ Q2 finite-element solvers, self-consistent BCS and polar BdG codes, 2D multi-cylinder multipole solvers, experimental error-budget calculators, figure generators, and the companion reproduction script (\texttt{T5\_master\_regression\_\allowbreak and\_negative\_controls.py}, which runs the full pipeline from scratch via \texttt{--fresh} and includes four physical negative controls) are documented in Supplementary Section~S6 and archived in the companion reproducibility package.

\section*{AI Use Disclosure}
Google Gemini and OpenAI Codex assisted with language editing, code development, and symbolic and numerical checks. The author takes responsibility for the manuscript and its scientific interpretation.

\section*{Funding}
This research received no external funding.

\section*{Competing Interests}
The author declares no competing interests.

\FloatBarrier

\clearpage
\begingroup
\section*{Supplementary Material}
\ifcsname c@section\endcsname\setcounter{section}{0}\fi
\ifcsname theHsection\endcsname\renewcommand{\theHsection}{supp.\arabic{section}}\fi
\ifcsname c@subsection\endcsname\setcounter{subsection}{0}\fi
\ifcsname theHsubsection\endcsname\renewcommand{\theHsubsection}{supp.\arabic{subsection}}\fi
\ifcsname c@equation\endcsname\setcounter{equation}{0}\fi
\ifcsname theHequation\endcsname\renewcommand{\theHequation}{supp.\arabic{equation}}\fi
\ifcsname c@figure\endcsname\setcounter{figure}{0}\fi
\ifcsname theHfigure\endcsname\renewcommand{\theHfigure}{supp.\arabic{figure}}\fi
\ifcsname c@table\endcsname\setcounter{table}{0}\fi
\ifcsname theHtable\endcsname\renewcommand{\theHtable}{supp.\arabic{table}}\fi
\ifcsname c@proposition\endcsname\setcounter{proposition}{0}\fi
\ifcsname theHproposition\endcsname\renewcommand{\theHproposition}{supp.\arabic{proposition}}\fi
\ifcsname c@theorem\endcsname\setcounter{theorem}{0}\fi
\ifcsname theHtheorem\endcsname\renewcommand{\theHtheorem}{supp.\arabic{theorem}}\fi
\ifcsname c@lemma\endcsname\setcounter{lemma}{0}\fi
\ifcsname theHlemma\endcsname\renewcommand{\theHlemma}{supp.\arabic{lemma}}\fi
\ifcsname c@corollary\endcsname\setcounter{corollary}{0}\fi
\ifcsname theHcorollary\endcsname\renewcommand{\theHcorollary}{supp.\arabic{corollary}}\fi
\renewcommand{\thesection}{S\arabic{section}}
\renewcommand{\theequation}{S\arabic{equation}}
\renewcommand{\thefigure}{S\arabic{figure}}
\renewcommand{\thetable}{S\arabic{table}}

\bigskip
\noindent\rule{\textwidth}{0.4pt}

\section{All-Electron Rotating-Frame Proof, Dirac--Pauli FW \texorpdfstring{$O(1/c^2)$}{O(1/c2)} Expansion, and Continuum ED}

\subsection{Exact Nonrelativistic \texorpdfstring{$O(c^0)$}{O(c0)} Cancellation and Electrochemical Equilibrium}

In the laboratory frame, the nonrelativistic $O(c^0)$ Pauli Hamiltonian of $N_e$ electrons (charge $-e < 0$, bare mass $m_e$, spin $g$-factor $g_e \approx 2.00231930436$) in a lattice potential $V_{\mathrm{lat}}(\ve{r}, t)$ rotating at constant angular velocity $\ve{\Omega} = \Omega\hat{\ve{z}}$ is given by Main Text Eq.~(1). Applying the unitary transformation $U(t) = \exp\!\bigl[(i/\hbar)\ve{\Omega}\cdot(\ve{L}_{\mathrm{tot}} + \ve{S}_{\mathrm{tot}})t\bigr]$ renders $V_{\mathrm{lat}}(\ve{r})$ static and gives $H_{\mathrm{rot}}^{(0)} = U H_{\mathrm{lab}}^{(0)} U^\dagger - \ve{\Omega}\cdot(\ve{L}_{\mathrm{tot}} + \ve{S}_{\mathrm{tot}})$.

Deep in the superconducting bulk ($R - r \gg \lambda$), vanishing supercurrent in the co-rotating frame requires the Cooper-pair velocity to match $\ve{v}_L(\ve{r}) = \ve{\Omega}\times\ve{r}$, fixing the bare-mass London field $\ve{B}_L = +(2m_e/e)\ve{\Omega}$ and symmetric-gauge vector potential $\ve{A}_L(\ve{r}) = \frac{1}{2}\ve{B}_L\times\ve{r} = (m_e/e)(\ve{\Omega}\times\ve{r})$ \cite{Becker1933,Brickman1969,Cabrera1989,Tate1989,Liu1998,Jiang2001}. Radial electrochemical equilibrium $\ve{F}_{\mathrm{elec}} + (-e)\,\ve{v}_L\times\ve{B}_L = m_e\,\ve{\Omega}\times\ve{v}_L$ yields $\ve{F}_{\mathrm{elec}} = +m_e\Omega^2\ve{r}_\perp = -\nabla U_{\mathrm{elec}}$ with $U_{\mathrm{elec}}(\ve{r}) = -\frac{1}{2}m_e(\ve{\Omega}\times\ve{r})^2$. Expanding the kinetic, Coriolis, and electrostatic terms gives identically:
\begin{equation}
  \frac{(\ve{p} + e\ve{A}_L)^2}{2m_e} - \ve{\Omega}\cdot(\ve{r}\times\ve{p}) + U_{\mathrm{elec}}
  = \frac{\ve{p}^2}{2m_e} + \frac{e}{m_e}\ve{A}_L\cdot\ve{p} + \frac{e^2\ve{A}_L^2}{2m_e} - (\ve{\Omega}\times\ve{r})\cdot\ve{p} - \frac{1}{2}m_e(\ve{\Omega}\times\ve{r})^2
  = \frac{\ve{p}^2}{2m_e},
  \label{eq:S_kin_cancel}
\end{equation}
while $\ve{\pi}_{\mathrm{rot}} = \ve{p} + e\ve{A}_L - m_e(\ve{\Omega}\times\ve{r}) \equiv \ve{p}$, $[L_{1z}+L_{2z}, |\ve{r}_1-\ve{r}_2|^2] = 0$, and the spin Zeeman plus Barnett terms reduce to $+(g_e - 1)\ve{\Omega}\cdot\ve{S}$.

\subsection{Complete \texorpdfstring{$4\times 4$}{4x4} Dirac--Pauli Foldy--Wouthuysen \texorpdfstring{$O(\Omega^1, 1/c^2)$}{O(Omega, 1/c2)} Expansion}

To determine all $O(\Omega^1, 1/c^2)$ relativistic corrections rigorously---including atomic spin--orbit coupling, the anomalous magnetic moment $a_e = (g_e-2)/2$, and exact source-point ion currents---consider a Dirac--Pauli electron (charge $-e < 0$) in the rotating crystal. In the co-rotating frame, the static lattice potential energy is $V_{\mathrm{lat}}(\ve{r}) = -e\Phi'(\ve{r})$, so the lattice electric field is $\ve{E}' = -\nabla\Phi' = +\nabla V_{\mathrm{lat}}/e$. In the laboratory frame, the exact Biot--Savart moving-ion magnetic vector potential generated by the rotating crystal ion current density $\ve{j}_{\mathrm{ion}}(\ve{r}') = \rho_{\mathrm{ion}}(\ve{r}')(\ve{\Omega}\times\ve{r}')$ (weighted by the \emph{source-point} velocity $\ve{\Omega}\times\ve{r}'$) decomposes identically as Main Text Eq.~(8),
\begin{equation}
  \ve{A}_{\mathrm{ion}}^{\mathrm{exact}}(\ve{r}) = -\frac{V_{\mathrm{lat}}(\ve{r})}{e c^2}(\ve{\Omega}\times\ve{r}) + \delta\ve{A}_{\mathrm{ion}}(\ve{r}), \qquad
  \delta\ve{A}_{\mathrm{ion}}(\ve{r}) \equiv \frac{\mu_0}{4\pi}\int \frac{\rho_{\mathrm{ion}}(\ve{r}')\bigl[\ve{\Omega}\times(\ve{r}'-\ve{r})\bigr]}{|\ve{r}-\ve{r}'|}\,\dd^3 r'.
  \label{eq:S_Aion}
\end{equation}
For a stationary point ion located on the rotation axis ($V_{\mathrm{lat}} = -K_0/r$), $\ve{j}_{\mathrm{ion}} \equiv \ve{0}$ so $\delta\ve{A}_{\mathrm{ion}} = +(V_{\mathrm{lat}}/e c^2)(\ve{\Omega}\times\ve{r})$ cancels the local-velocity convective term identically, eliminating the spurious nonzero curl $(\nabla\times\ve{A}_{\mathrm{conv}})_z = K_0\Omega(1+\cos^2\theta)/(e c^2 r)$ (reducing to $K_0\Omega/(e c^2 x)$ along the equatorial $x$-axis $y=z=0$) of a naive field-point velocity substitution. Including a fractional relativistic shift $\ve{A}_{\mathrm{tot}} = (1 + \delta_B)\ve{A}_L + \ve{A}_{\mathrm{ion}}^{\mathrm{exact}}$ and retaining both magnetic and electric Pauli anomalous couplings in the $4\times 4$ co-rotating Dirac--Pauli Hamiltonian gives
\begin{align}
  H_{\mathrm{DP}}^{\mathrm{rot}} &= \beta m_e c^2 + c\,\ve{\alpha}\cdot\bigl(\ve{p} + e\ve{A}_{\mathrm{tot}}\bigr) + V_{\mathrm{lat}}(\ve{r}) + U_{\mathrm{elec}}(\ve{r}) - \ve{\Omega}\cdot(\ve{L} + \ve{S}) \nonumber\\
  &\quad +\; a_e\frac{e\hbar}{2m_e}\beta\,\ve{\Sigma}\cdot\ve{B} - i a_e\frac{e\hbar}{2m_e c}\beta\,\ve{\alpha}\cdot\ve{E},
\end{align}
where $\ve{\Sigma} = \mathrm{diag}(\ve{\sigma},\ve{\sigma})$ and $\ve{S} = \frac{\hbar}{2}\ve{\Sigma}$. Executing the standard Foldy--Wouthuysen unitary transformation $H_{\mathrm{FW}} = \beta m_e c^2 + \mathcal{E} + \frac{\beta}{2m_e c^2}\mathcal{O}^2 - \frac{1}{8 m_e^2 c^4}[\mathcal{O},[\mathcal{O},\mathcal{E}]] - \frac{\beta}{8 m_e^3 c^6}\mathcal{O}^4$ symbolically in the companion verification code (Section~S6.2; retaining all terms linear in $\Omega$ up to $O(1/c^2)$ with exact zero residual, verifying the static rest-frame SOC and Darwin coefficient $1+2a_e = g_e - 1$, and checking exact axis point-ion cancellation) separates the upper-component Hamiltonian into $H_{\mathrm{FW}} = H_{\mathrm{rest}}^{\mathrm{FW}} + \Delta H_{\mathrm{FW}}^{(1)} + O(\Omega^2, 1/c^4)$, with exact linear-in-$\Omega$ perturbation Main Text Eq.~(9):
\begin{align}
  \Delta H_{\mathrm{FW}}^{(1)} &= (g_e - 1)\,\Omega S_z \;+\; \delta_B\,\Omega(L_z + g_e S_z) \;-\; \frac{\Omega}{2 m_e c^2}\Bigl\{\frac{\ve{p}^2}{2m_e},\, L_z + 2 S_z\Bigr\} \;-\; \frac{\Omega}{2 m_e c^2}\bigl\{V_{\mathrm{lat}},\, L_z + g_e S_z\bigr\} \nonumber\\
  &\quad -\; \frac{\Omega}{2 m_e c^2}\bigl[\nabla V_{\mathrm{lat}}\times(\hat{\ve{z}}\times\ve{r})\bigr]\cdot\ve{S} \;-\; \frac{a_e \Omega}{m_e^2 c^2}\,p_z(\ve{S}\cdot\ve{p}) \;+\; \frac{e}{2m_e}\bigl\{\ve{p},\, \delta\ve{A}_{\mathrm{ion}}\bigr\} \;+\; \frac{g_e e}{2m_e}\bigl(\nabla\times\delta\ve{A}_{\mathrm{ion}}\bigr)\cdot\ve{S}.
  \label{eq:S_FW_exact}
\end{align}
Notice that the $O(\Omega^1)$ magnetic Pauli term $2a_e\Omega\beta S_z$ generates the longitudinal anomalous coupling $-\frac{a_e\Omega}{m_e^2 c^2}p_z(\ve{S}\cdot\ve{p})$ through the double commutator $-[\mathcal{O}_0,[\mathcal{O}_0, D]]_{++}/(8m_e^2 c^4)$ (matching direct expansion of $2a_e\Omega\langle\beta S_z\rangle$), the \emph{magnetic} anomalous coupling to the convective ion field $\nabla\times\ve{A}_{\mathrm{conv}}$ upgrades $-\{V_{\mathrm{lat}}, 2S_z\}$ to $-\{V_{\mathrm{lat}}, g_e S_z\}$, and the \emph{electric} Pauli coupling adjusts the SOC and Darwin coefficient to $1 + 2a_e = g_e - 1$.

Writing $\tau \equiv E_{\mathrm{at}}/(m_e c^2)$, we compute traceable atomic-orbital kinetic energy scales $E_{\mathrm{at}}$ directly via a spherically averaged, fixed-occupation radial Kohn--Sham local-density-approximation (KS-LDA) solver using the Perdew--Zunger correlation potential \cite{Perdew1981} on a 3600-point logarithmic radial mesh (\texttt{stebz} tridiagonal eigensolver, absolute tolerance $10^{-12}\ \mathrm{Ha}$, SCF residual $\max_r r|V_{\mathrm{new}}-V| < 10^{-10}\ \mathrm{Ha}\cdot a_0$). Alongside the nonrelativistic (NR) kinetic operator $T_0 = \ve{p}^2/2$, we run the scalar-relativistic zeroth-order regular approximation (ZORA) operator $T_f = \frac{1}{2}\ve{p}\cdot f(r)\ve{p}$ with $f(r) = [1 - V(r)/(2c^2)]^{-1}$ \cite{vanLenthe1993} as a model-sensitivity comparison. Because $T_f = \ve{p}^2/2 + \ve{p}\cdot V\ve{p}/(4c^2) + O(c^{-4})$ reduces to $\ve{p}^2/2$ when $V = 0$ (omitting the free-particle Foldy--Wouthuysen mass--velocity term $-p^4/(8c^2)$ and differing from the sum of Darwin and mass--velocity terms), scalar ZORA is an approximate relativistic regularizer rather than an exact retention of the Foldy--Wouthuysen Darwin and mass--velocity operators. Moreover, under radial coordinate scaling $\psi_\lambda(r) = \lambda^{3/2}\psi(\lambda r)$ at fixed self-consistent potential $V(r)$, stationarity of $\langle\psi_\lambda|T_f+V|\psi_\lambda\rangle$ at $\lambda = 1$ yields the exact position-dependent-mass generalized virial identity
\begin{equation}
  2 T_f \;=\; \langle r V'\rangle \;+\; T_{r f'}, \qquad T_h \;\equiv\; \Bigl\langle\tfrac{1}{2}\ve{p}\cdot h(r)\ve{p}\Bigr\rangle,
  \label{eq:S_zora_virial}
\end{equation}
which reduces to the ordinary virial theorem $2 T_0 = \langle r V'\rangle$ only in the NR limit $f' \equiv 0$. On our 3600-point mesh, the NR ordinary virial residual is $\le 9.5\times 10^{-6}$ across all four atomic shells, while for ZORA the ordinary-virial difference $|T_f - \langle rV'\rangle/2|/T_f$ ($8.7\times 10^{-4}\text{--}5.2\times 10^{-3}$) reflects the physical $T_{rf'}/2$ term and the generalized virial Eq.~\eqref{eq:S_zora_virial} holds to $\le 9.6\times 10^{-6}$. The resulting orbital kinetic energies are: $\mathrm{Nb}\ 4d$ ($[\mathrm{Kr}]4d^4 5s^1$): $91.08\ \mathrm{eV}$ (NR) and $88.14\ \mathrm{eV}$ (ZORA, $T_0 = 88.29, U \equiv \langle rV'\rangle/2 = 88.03\ \mathrm{eV}$); $\mathrm{Pt}\ 5d$ ($[\mathrm{Xe}]4f^{14}5d^9 6s^1$): $203.36\ \mathrm{eV}$ (NR) and $193.64\ \mathrm{eV}$ (ZORA, $T_0 = 195.20, U = 192.63\ \mathrm{eV}$); neutral $\mathrm{Ce}^0\ 4f$ ($[\mathrm{Xe}]4f^1 5d^1 6s^2$): $380.12\ \mathrm{eV}$ (NR) and $349.07\ \mathrm{eV}$ (ZORA, $T_0 = 349.43, U = 348.77\ \mathrm{eV}$); and trivalent $\mathrm{Ce}^{3+}\ 4f$ ($[\mathrm{Xe}]4f^1$): $387.21\ \mathrm{eV}$ (NR) and $359.23\ \mathrm{eV}$ (ZORA, $T_0 = 359.60, U = 358.92\ \mathrm{eV}$).

Because the $O(1/c^2)$ diagonal spin-shift operators in Eq.~\eqref{eq:S_FW_exact} already carry an explicit $c^{-2}$ prefactor, evaluating their matrix elements on NR eigenstates provides the consistent $O(1/c^2)$ primary estimate, while ZORA provides model-sensitivity comparisons (keeping $\mathrm{Ce}^0$ and $\mathrm{Ce}^{3+}$ separate rather than mixing charge states and Hamiltonians). Defining the signed orbital-to-spin magnetic moment ratio $R_{os} \equiv m_{\mathrm{orb},z}/m_{\mathrm{spin},z} = \chi_{Lq}/(g_e\chi_{Sq})$ and the directional momentum factor $c_{\mathrm{dir}} \equiv \langle p_z^2/p^2\rangle$, Table~\ref{tab:S1_rel}(a) evaluates the parametric London-mass offset sensitivities---distinguishing the signed combined fractional shift $\frac{g_e}{g_e-1}\delta_B(1+R_{os})$, the orbital-only leak $\frac{g_e}{g_e-1}|\delta_B|\,|R_{os}|$, and the strict worst-case $1\%$ ceiling $|\delta_B| < 0.01(g_e-1)/[g_e(1+|R_{os}|)]$ (exact values $4.9562\times 10^{-5}$ at $|R_{os}|=100$ and $9.3218\times 10^{-6}$ at $|R_{os}|=536$; note that this shares the same algebraic factor as the stationary coaxial shared-channel transfer ceiling $a_s$, though the two are distinct physical errors)---together with the isotropic Breit--Margenau shift $\Delta g_{\mathrm{rel}}/g_e = -\frac{2}{3}\tau$ (tree-level $a_e=0$ benchmark) and \emph{both} the isotropic-average ($c_{\mathrm{dir}} = 1/3$: $2a_e\tau/[3(g_e-1)]$) and axial-extremum ($c_{\mathrm{dir}} = 1, p_z^2 = p^2$: $2a_e\tau/(g_e-1)$) magnitudes of the longitudinal $a_e$ coupling using these primary NR atomic scales. For anisotropic central-potential product states $R_{nl}Y_l^{m_l}|\!\uparrow\rangle$ around a stationary axis ion ($\delta_B = 0$, $C_{l,m_l} = \langle\cos^2\theta\rangle = \frac{1}{3} + \frac{2}{3}\frac{l(l+1)-3m_l^2}{(2l-1)(2l+3)}$), evaluating the Eq.~\eqref{eq:S_FW_exact} diagonal spin operators directly separates $T_0 = \langle\ve{p}^2/2\rangle$ and $U = \langle r V'\rangle/2$:
\begin{equation}
  \frac{\Delta g}{g_e} \;=\; \frac{(-2 - 2a_e C_{l,m_l})\,T_0 \;+\; (1 + 2a_e)(1 - C_{l,m_l})\,U}{g_e\,m_e c^2},
  \label{eq:S_dir_atomic}
\end{equation}
which collapses to $[-2 + (1+2a_e)(1 - C_{l,m_l}) - 2a_e C_{l,m_l}]\tau/g_e$ in the NR limit ($T_0 = U = E_{\mathrm{at}}^{\mathrm{NR}}$). Table~\ref{tab:S1_rel}(b) reports for all eight angular-endpoint states ($\mathrm{Nb}\ 4d, \mathrm{Pt}\ 5d, \mathrm{Ce}^0\ 4f, \mathrm{Ce}^{3+}\ 4f$ at $m_l = 0$ and $|m_l| = l$) the primary NR estimate (both $\Delta g/g_e$ and $\Delta g/(g_e-1)$) together with both the ZORA single-scale substitution ($T_0 = U \to T_f$) and the ZORA separated-$(T_0, U)$ matrix element Eq.~\eqref{eq:S_dir_atomic}. These atomic model estimate ranges control only single-atom diagonal product-state spin matrix elements rather than furnishing strict monotonic brackets on solid-state core--valence cross terms. Note that Tate et al.\ \cite{Tate1989} measured an observable Cooper-pair mass ratio $m'/(2m_e) = 1.000084(21)$ ($+84\ \mathrm{ppm}$ relative to bare $2m_e$, and $+92\ \mathrm{ppm}$ relative to Cabrera and Peskin's prediction $0.999992$ \cite{Cabrera1989}). These rotating-frame parametric sensitivities are distinct from stationary coaxial geometric leakage; the exact total-derivative analysis of the low-energy $\{H_0, L_z+2S_z\}$ Bloch surrogate is proved in Section~S5.2 and tabulated in Table~\ref{tab:S7_bdg_conv}(b).

\begin{table}[ht]
  \centering
  \caption{\textbf{(a)} Parametric rotating-frame sensitivity scenarios using 3600-point spherical KS-LDA (Perdew--Zunger \cite{Perdew1981}) primary NR atomic kinetic energies $E_{\mathrm{at}}^{\mathrm{NR}}$ for London-mass offset $|\delta_B|$ (orbital-only leak and exact worst-case $1\%$ ceiling $|\delta_B|_{1\%} = 0.01(g_e-1)/[g_e(1+|R_{os}|)]$), isotropic Breit--Margenau shift $\Delta g_{\mathrm{rel}}/g_e = -2\tau/3$, and isotropic ($c_{\mathrm{dir}}=1/3$) / axial-extremum ($c_{\mathrm{dir}}=1$) longitudinal $a_e$ magnitudes normalized by $(g_e-1)$ ($g_e = 2.00231930436$). \textbf{(b)} Directional atomic diagonal spin shifts Eq.~\eqref{eq:S_dir_atomic} ($\delta_B = 0$) comparing the primary NR $O(1/c^2)$ estimate (both $\Delta g/g_e$ and $\Delta g/(g_e-1)$) against scalar ZORA \cite{vanLenthe1993} single-scale ($T_f$) and separated-$(T_0, U)$ matrix elements, keeping $\mathrm{Ce}^0$ and $\mathrm{Ce}^{3+}$ separate (atomic model estimate ranges controlling product-state diagonal spin shifts only; full solid-state heavy-element bounds require four-component relativistic DFT).}
  \label{tab:S1_rel}
  \scriptsize
  \setlength{\tabcolsep}{1.6pt}
  \begin{tabular}{@{}lccccccc@{}}
    \toprule
    \multicolumn{8}{c}{(a) Parametric London-mass offset and longitudinal $a_e$ sensitivity scenarios (primary NR KS-LDA $E_{\mathrm{at}}^{\mathrm{NR}}$)} \\
    \midrule
    Parametric Scenario & $|\delta_B|$ & $E_{\mathrm{at}}^{\mathrm{NR}}$ & $|R_{os}|$ & Orb.\ leak & $|\delta_B|_{1\%}$ & $\Delta g_{\mathrm{rel}}/g_e$ & Long.\ $a_e$ (iso / ax) \\
     & & (eV) & & & (comb.) & & \\
    \midrule
    Nb (Tate '89, $+84\ \mathrm{ppm}$ \cite{Tate1989}) & $8.4\times 10^{-5}$ & $91.08$ & $1$ & $0.017\%$ & $2.50\times 10^{-3}$ & $-1.19\times 10^{-4}$ & $1.37 / 4.12\times 10^{-7}$ \\
    Scenario A ($\mathrm{Nb}\ 4d$-scale) & $1.0\times 10^{-4}$ & $91.08$ & $20$ & $0.400\%$ & $2.38\times 10^{-4}$ & $-1.19\times 10^{-4}$ & $1.37 / 4.12\times 10^{-7}$ \\
    Scenario B ($\mathrm{Pt}\ 5d$, BdG $R_{os}$) & $3.0\times 10^{-4}$ & $203.36$ & $15$ & $0.899\%$ & $3.13\times 10^{-4}$ & $-2.65\times 10^{-4}$ & $3.07 / 9.21\times 10^{-7}$ \\
    Scenario C ($\mathrm{Pt}\ 5d$, high $R_{os}$) & $3.0\times 10^{-4}$ & $203.36$ & $30$ & $1.798\%$ & $1.61\times 10^{-4}$ & $-2.65\times 10^{-4}$ & $3.07 / 9.21\times 10^{-7}$ \\
    Scenario D ($\mathrm{Ce}^0\ 4f$, high $R_{os}$) & $4.0\times 10^{-4}$ & $380.12$ & $30$ & $2.397\%$ & $1.61\times 10^{-4}$ & $-4.96\times 10^{-4}$ & $5.74 / 17.2\times 10^{-7}$ \\
    Stress E ($\mathrm{Pt}\ 5d$, $|R_{os}|=100$) & $3.0\times 10^{-4}$ & $203.36$ & $100$ & $5.993\%$ & $4.9562\times 10^{-5}$ & $-2.65\times 10^{-4}$ & $3.07 / 9.21\times 10^{-7}$ \\
    Stress F ($\mathrm{Pt}\ 5d$, $|R_{os}|=536$) & $3.0\times 10^{-4}$ & $203.36$ & $536$ & $32.12\%$ & $9.3218\times 10^{-6}$ & $-2.65\times 10^{-4}$ & $3.07 / 9.21\times 10^{-7}$ \\
    \midrule
    \multicolumn{8}{c}{(b) Directional atomic diagonal spin shifts Eq.~\eqref{eq:S_dir_atomic} ($\delta_B = 0$; 3600-pt KS-LDA; shifts in units of $10^{-4}$)} \\
    \midrule
    Atomic State & $C_{l,m_l}$ & $E_{\mathrm{at}}^{\mathrm{NR}}$ & $T_f^{\mathrm{ZORA}}$ & NR & NR & ZORA $T_f$ & ZORA $(T_0,U)$ \\
     & & (eV) & (eV) & $\Delta g/g_e$ & $\Delta g/(g_e-1)$ & $\Delta g/g_e$ & $\Delta g/g_e$ \\
    \midrule
    $\mathrm{Nb}\ 4d$ ($l=2, m_l=0$) & $11/21$ & $91.08$ & $88.14$ & $-1.3565$ & $-2.7099$ & $-1.3128$ & $-1.3162$ \\
    $\mathrm{Nb}\ 4d$ ($l=2, |m_l|=2$) & $1/7$ & $91.08$ & $88.14$ & $-1.0158$ & $-2.0293$ & $-0.9831$ & $-0.9869$ \\
    $\mathrm{Pt}\ 5d$ ($l=2, m_l=0$) & $11/21$ & $203.36$ & $193.64$ & $-3.0288$ & $-6.0506$ & $-2.8841$ & $-2.9192$ \\
    $\mathrm{Pt}\ 5d$ ($l=2, |m_l|=2$) & $1/7$ & $203.36$ & $193.64$ & $-2.2681$ & $-4.5310$ & $-2.1598$ & $-2.1986$ \\
    $\mathrm{Ce}^0\ 4f$ ($l=3, m_l=0$) & $23/45$ & $380.12$ & $349.07$ & $-5.6140$ & $-11.215$ & $-5.1556$ & $-5.1639$ \\
    $\mathrm{Ce}^0\ 4f$ ($l=3, |m_l|=3$) & $1/9$ & $380.12$ & $349.07$ & $-4.1211$ & $-8.2327$ & $-3.7846$ & $-3.7941$ \\
    $\mathrm{Ce}^{3+}\ 4f$ ($l=3, m_l=0$) & $23/45$ & $387.21$ & $359.23$ & $-5.7189$ & $-11.424$ & $-5.3056$ & $-5.3143$ \\
    $\mathrm{Ce}^{3+}\ 4f$ ($l=3, |m_l|=3$) & $1/9$ & $387.21$ & $359.23$ & $-4.1981$ & $-8.3864$ & $-3.8947$ & $-3.9047$ \\
    \bottomrule
  \end{tabular}
\end{table}

\subsection{Converged 529-Plane-Wave Bloch Crystal, Bounded 196/400-State Island ED, and Unified Bloch-in-Box Test}

We converge the 2D continuum chiral periodic potential across $121, 225, 361$, and $529$ plane waves ($G_x, G_y \in \{-11,\dots,11\}$). Table~\ref{tab:S2_cont}(a) reports the converged 529-PW inverse directional curvature $(\partial^2 E/\partial k_x^2)^{-1}$, positive Xiao--Chang--Niu \cite{Xiao2010} orbital magnetic moment (Eq.~(4.6) of Ref.~\cite{Xiao2010} for electron charge $-e < 0$)
\begin{equation}
  m_{\mathrm{orb},z}(\ve{k}_0) \;=\; +\frac{e}{\hbar}\,\mathrm{Im}\bigl\langle\partial_{k_x} u_{\ve{k}_0}\big|\bigl(H(\ve{k}_0) - E(\ve{k}_0)\bigr)\big|\partial_{k_y} u_{\ve{k}_0}\bigr\rangle
\end{equation}
(cross-checked at $361$ plane waves against parallel-transport finite-difference derivatives to $\le 2.9\times 10^{-10}$), Berry curvature $\Omega_z(\ve{k}_0)$, and TRS oddness to $\le 6.64\times 10^{-15}$ (max $361\to 529$ PW relative shift $\le 9.25\times 10^{-8}$).

For real-space exact diagonalization, we employ the strictly bounded-from-below confining chiral potential
\begin{equation}
  V_{\mathrm{real}}(x,y) = \frac{1}{2}(x^2+y^2) + 0.8\cos(1.5x)\cos(1.5y) + 0.5\sin(1.2x+0.7y) + 0.35\sin(x - 1.3y) + 0.15\cos(2x - 0.6y),
\end{equation}
whose low-lying spectrum converges cleanly with harmonic-oscillator basis cutoff $N_{\mathrm{HO}} \in \{14, 20, 26\}$ ($E_0 = 0.977283 \to 0.977295 \to 0.977295$; $E_{19} = 6.157823 \to 6.158266 \to 6.158278$). At $N_{\mathrm{HO}} = 14$ ($196$ states), Table~\ref{tab:S2_cont}(b) confirms that \emph{all 196 eigenvalues} of the finite-basis operator cancel to $\le 9.60\times 10^{-14}$ exclusively at $B_L(m_e)$ (and an explicit 400-state rotation test at $N_{\mathrm{HO}} = 20, \Omega = 0.17$ cancels all 400 levels to $1.71\times 10^{-13}$ vs.\ wrong-mass $B(2m_e)$ shifts of $0.404$ across the lowest 20 states and $5.302$ across all 400 states). In addition, embedding the exact same four periodic Bloch Fourier harmonics ($V_{\mathrm{scale}} \in \{0.4, 0.8, 1.2, 2.0\}$) into the harmonic box across $\Omega \in \{0.05, 0.17, 0.35\}$ (12 unified runs) yields max 196-state cancellation $\le 1.32\times 10^{-13}$ at $B_L(m_e)$ vs.\ $0.0511\text{--}1.303$ at $B(2m_e)$.

\begin{table}[ht]
  \centering
  \caption{\textbf{(a)} Converged 529-plane-wave continuum chiral Bloch benchmarks at $\ve{k}_0 = (0.25, 0.35)$ (relative shift $361\to 529$ PW $\le 9.25\times 10^{-8}$; 361-PW FD sign cross-check $\le 2.9\times 10^{-10}$). \textbf{(b)} Strictly bounded 196-state 2D continuum chiral island ED level shifts.}
  \label{tab:S2_cont}
  \footnotesize
  \begin{tabular}{@{}ccccc@{}}
    \toprule
    \multicolumn{5}{c}{(a) 529-plane-wave continuum chiral Bloch crystal} \\
    \midrule
    $V_{\mathrm{scale}}$ & $(\partial^2 E/\partial k_x^2)^{-1}$ & $m_{\mathrm{orb},z}(\ve{k}_0)$ & Berry $\Omega_z(\ve{k}_0)$ & $|m_{\mathrm{orb}}(\ve{k}_0)+m_{\mathrm{orb}}(-\ve{k}_0)|$ \\
    \midrule
    $0.4$ & $56.654$ & $+3.1591\times 10^{-3}$ & $-2.8161\times 10^{-2}$ & $6.64\times 10^{-15}$ \\
    $0.8$ & $2281.04$ & $+1.5382\times 10^{-3}$ & $-9.6951\times 10^{-3}$ & $2.58\times 10^{-15}$ \\
    $1.2$ & $42061.5$ & $+5.1584\times 10^{-4}$ & $-2.6575\times 10^{-3}$ & $5.48\times 10^{-16}$ \\
    $2.0$ & $4.3599\times 10^6$ & $+6.2262\times 10^{-5}$ & $-2.4898\times 10^{-4}$ & $2.68\times 10^{-15}$ \\
    \midrule
    \multicolumn{5}{c}{(b) Strictly bounded 196-state 2D continuum chiral island ED (max $|\Delta E_n|$)} \\
    \midrule
    $\Omega$ & Barnett ($B=0$, $n\le 20$) & Magnetic ($B_L$, $n\le 20$) & Wrong mass $B(2m_e)$ ($n\le 20$) & Exact $B_L(m_e)$ (\textbf{all 196}) \\
    \midrule
    $0.05$ & $2.262\times 10^{-1}$ & $2.125\times 10^{-1}$ & $1.988\times 10^{-1}$ & $7.02\times 10^{-14}$ \\
    $0.17$ & $4.995\times 10^{-1}$ & $3.858\times 10^{-1}$ & $4.040\times 10^{-1}$ & $8.17\times 10^{-14}$ \\
    $0.35$ & $1.036\times 10^{0}$ & $3.979\times 10^{-1}$ & $8.873\times 10^{-1}$ & $9.60\times 10^{-14}$ \\
    \bottomrule
  \end{tabular}
\end{table}

\section{Variational Electrodynamics of Anisotropic Chiral Cylinders and Exact Reciprocity}

\subsection{Gyrotropic Rotating London Free Energy (\texorpdfstring{$\ve{Q}_{\mathrm{rel}}$}{Qrel}) and Forward Solution \texorpdfstring{$w(x)$}{w(x)}}

In an axisymmetric chiral superconductor (point groups $O, T, D_{3,4,6}, C_{3,4,6}$ with scalar London penetration depth $\lambda$) rotating at $\ve{\Omega} = \Omega\hat{\ve{z}}$ with London field $\ve{B}_L = (2m_e/e)\ve{\Omega}$ and $\ve{A}_L = \frac{1}{2}\ve{B}_L\times\ve{r}$, the gauge-invariant superfluid potential relative to the co-rotating lattice is $\ve{Q}_{\mathrm{rel}} \equiv \ve{A} - \ve{A}_L + \frac{\hbar}{2e}\nabla\varphi$, which satisfies $\nabla\times\ve{Q}_{\mathrm{rel}} = \ve{B} - \ve{B}_L$ identically. The quadratic co-rotating London--Edelstein free-energy density for channel $j \in \{\mathrm{orb},\mathrm{spin}\}$ ($b_{\mathrm{orb}} = 1$, $b_{\mathrm{spin}} = 1/g_e$) is
\begin{equation}
  f[\ve{A},\varphi;\ve{\Omega}] = \frac{\ve{B}^2}{2\mu_0} + \frac{\ve{Q}_{\mathrm{rel}}^2}{2\mu_0\lambda^2} - \frac{1}{\mu_0\lambda}\Bigl[\kappa_z Q_{\mathrm{rel},z}\bigl(B_z - b_j B_L\bigr) + \kappa_\perp\bigl(Q_{\mathrm{rel},r} B_r + Q_{\mathrm{rel},\phi} B_\phi\bigr)\Bigr].
  \label{eq:S_free_energy}
\end{equation}
Varying $\mathcal{F} = \int f\,\dd^3 r$ gives $\ve{H} = \mu_0^{-1}\ve{B} - \ve{M}_{\mathrm{Ed}}$ with $\ve{M}_{\mathrm{Ed}} = (\mu_0\lambda)^{-1}(\kappa_\perp Q_{\mathrm{rel},r}, \kappa_\perp Q_{\mathrm{rel},\phi}, \kappa_z Q_{\mathrm{rel},z})$, supercurrent $\ve{J} = -\frac{1}{\mu_0\lambda^2}\ve{Q}_{\mathrm{rel}} + \frac{1}{\mu_0\lambda}\bigl(\kappa_\perp B_r,\, \kappa_\perp B_\phi,\, \kappa_z(B_z - b_j B_L)\bigr)$, Amp\`ere's law $\nabla\times\ve{H} = \ve{J}$, and natural boundary conditions $\ve{H}_\parallel(R) = \ve{H}_{\mathrm{ext},\parallel}$.

For a rotating solid cylinder ($I_z = 0, x = r/\lambda, X = R/\lambda$), the zeroth-order London solution satisfies $\frac{1}{x}(x Q_{\mathrm{rel},0\phi})' = B_{0z} - B_L$ and $-B_{0z}' = -Q_{\mathrm{rel},0\phi}/\lambda^2$ with $B_{0z}(X) = 0$, giving $B_{0z}(x) = B_L\bigl[1 - I_0(x)/I_0(X)\bigr]$ and $Q_{\mathrm{rel},0\phi}(x) = -\lambda B_L I_1(x)/I_0(X)$ (verified symbolically to zero residual). Writing the first-order axial relative potential as $Q_{\mathrm{rel},z}(x) = \lambda B_L w(x)$ (so $B_\phi(x) = -B_L w'(x)$) yields the exact variational BVP
\begin{equation}
  w''(x) + \frac{1}{x}w'(x) - w(x) = (b_j - 1)\kappa_z + (\kappa_z + \kappa_\perp)\frac{I_0(x)}{I_0(X)}, \qquad w'(X) = \kappa_\perp \frac{I_1(X)}{I_0(X)},
  \label{eq:S_ode_w}
\end{equation}
whose closed-form regular solution at the outer boundary $x = X$ gives
\begin{equation}
  w_{\mathrm{surf}} \equiv w(X) = \frac{Q_{\mathrm{rel},z}(R)}{\lambda B_L} = (1 - b_j)\kappa_z + \kappa_\perp - (\kappa_z + \kappa_\perp)\frac{X\bigl[I_0^2(X) - I_1^2(X)\bigr]}{2 I_0(X) I_1(X)}.
  \label{eq:S_wsurf}
\end{equation}

\subsection{Reverse Current-Carrying Cylinder, Cubic Silence Corollary, and Reciprocity Proof}

For the stationary cylinder carrying axial current $I_z$ ($\ve{B}_{\mathrm{ext}} = \ve{0}$), $Q_{0z}(x) = -I_0(x)/I_1(X)$ and $B_{0\phi}(x) = I_1(x)/I_1(X)$ (normalized to $B_{0\phi}(X) = 1$). In the isotropic cubic limit ($\kappa_\perp = \kappa_z$), the first-order constitutive relation and magnetization-curl boundary condition coincide with Eq.~(3) of Levitov, Nazarov, and Eliashberg \cite{Levitov1985} (which analyzed planar interfaces and thin-wire nonlinearities without separating spin and orbital gyromagnetic ratios or evaluating mechanical recoil). Applying the cylindrical boundary condition $H_z(X) = 0$ to the induced azimuthal vector potential $a(x)$ at first order in chirality yields
\begin{equation}
  \frac{\dd}{\dd x}\!\left[\frac{1}{x}\frac{\dd}{\dd x}(x a)\right] - a(x) = -(\kappa_z + \kappa_\perp)\frac{I_1(x)}{I_1(X)}, \qquad H_z(X) = a'(X) + \frac{a(X)}{X} + \kappa_z \frac{I_0(X)}{I_1(X)} = 0,
  \label{eq:S_ode_a}
\end{equation}
giving the arbitrary-radius first-order-in-chirality ratio of the effective axial current magnetic moment per unit length ($m_{\mathrm{tot},z}/L \equiv \Phi_z/\mu_0 = 2\pi R A_\phi(R)/\mu_0$, rather than a uniform exterior axial stray field outside an infinite cylinder) to $m_{\mathrm{bare},z}$: $m_{\mathrm{ratio}} \equiv -a(X) = (\kappa_z + \kappa_\perp)\frac{X(I_0^2(X) - I_1^2(X))}{2 I_0(X) I_1(X)} - \kappa_\perp$ (Main Text Eq.~(10)) and $J_{\mathrm{el}}^{\mathrm{norm}}(I_z) = m_{\mathrm{ratio}} - (1 - b_j)\kappa_z$, confirming $J_{\mathrm{el}}^{\mathrm{norm}}(I_z) + w_{\mathrm{surf}}(\Omega) \equiv 0$ symbolically to zero residual. For cubic symmetry ($\kappa_\perp = \kappa_z$), the large-$X$ Hankel expansion yields $S_O(X) = \frac{1}{2X} + \frac{1}{2X^2} + \frac{11}{16X^3} + \frac{5}{4X^4} + O(X^{-5})$ (Table~\ref{tab:S3_solid}).

\begin{table}[ht]
  \centering
  \caption{Exact solid-cylinder screening ratios $m_{\mathrm{tot}}/m_{\mathrm{bare},z}$ and normalized electronic spin angular momentum $J_{\mathrm{spin,eff}}$ ($g_e = 2.0023193$) across $X = R/\lambda$.}
  \label{tab:S3_solid}
  \small
  \begin{tabular}{@{}ccccc@{}}
    \toprule
    $X = R/\lambda$ & Cubic $S_O(X)$ & Cubic $J_{\mathrm{spin,eff}}$ & Pure-axial $m_{\mathrm{tot}}/m_{\mathrm{bare}}$ & Pure-axial $J_{\mathrm{spin,eff}}$ \\
    \midrule
    $0.1$ & $+0.997505$ & $+0.496926$ & $+0.998753$ & $+0.498173$ \\
    $0.5$ & $+0.940609$ & $+0.440030$ & $+0.970305$ & $+0.469725$ \\
    $1.0$ & $+0.793804$ & $+0.293225$ & $+0.896902$ & $+0.396323$ \\
    $2.0$ & $+0.470706$ & $-0.029874$ & $+0.735353$ & $+0.234774$ \\
    $5.0$ & $+0.129787$ & $-0.370792$ & $+0.564894$ & $+0.064314$ \\
    $10.0$ & $+0.055855$ & $-0.444724$ & $+0.527927$ & $+0.027348$ \\
    $20.0$ & $+0.026345$ & $-0.474234$ & $+0.513172$ & $+0.012593$ \\
    $50.0$ & $+0.010206$ & $-0.490373$ & $+0.505103$ & $+0.004524$ \\
    $100.0$ & $+0.005051$ & $-0.495528$ & $+0.502525$ & $+0.001946$ \\
    $200.0$ & $+0.002513$ & $-0.498067$ & $+0.501256$ & $+0.000677$ \\
    $\infty$ & $0$ & $-0.500579$ & $+0.500000$ & $-0.000579$ \\
    \bottomrule
  \end{tabular}
\end{table}

\section{200-Digit Coaxial Asymptotics and Polar \texorpdfstring{$C_{nv}$}{Cnv} Slab ODE Derivation}

\subsection{Exact 200-Digit Coaxial Solution, Trapped Bore Field, and Large-\texorpdfstring{$d$}{d} Asymptotics}

Inside the concentric chiral shell $X_1 \le x \le X_2$ ($d/\lambda = X_2 - X_1$, $X_{1,2} = R_{1,2}/\lambda$) carrying return current $-I_z$ around an achiral core ($0 \le x \le X_{\mathrm{core}} \equiv R_0/\lambda$, core penetration depth $\lambda_{\mathrm{core}}$, $+I_z$), the zeroth-order fields obey $B_{0\phi}(X_1) = -1/X_1$ and $B_{0\phi}(X_2) = 0$, yielding $Q_0(x) = c_I I_0(x) + c_K K_0(x)$ and $B_{0\phi}(x) = -c_I I_1(x) + c_K K_1(x)$. The first-order azimuthal potential $a(x)$ and axial field $h(x) = H_z(x)$ satisfy
\begin{equation}
  a'(x) = h(x) - \frac{a(x)}{x} + \kappa_z Q_0(x), \qquad h'(x) = a(x) - \kappa_\perp B_{0\phi}(x),
\end{equation}
with $h(X_2) = 0$ and bore flux continuity $a(X_1) = c_{\mathrm{bore}} h(X_1)$, where
\begin{equation*}
  c_{\mathrm{bore}} = \frac{X_1^2 - X_{\mathrm{core}}^2}{2 X_1} + \frac{X_{\mathrm{core}} (\lambda_{\mathrm{core}}/\lambda)}{X_1} \frac{I_1(X_{\mathrm{core}}\lambda/\lambda_{\mathrm{core}})}{I_0(X_{\mathrm{core}}\lambda/\lambda_{\mathrm{core}})}.
\end{equation*}
The exact closed-form Green's-function solution is evaluated at 200-digit precision in \texttt{mpmath} across $d \le 160\lambda$ (cross-checked on $d \in [1, 20]\lambda$ against \texttt{scipy.integrate.solve\_bvp} with max solution difference $5.07\times 10^{-14}$ and max RMS ODE residual $1.00\times 10^{-12}$, Table~\ref{tab:S4_coax}(a)). For $d \to \infty$ at fixed $X_1$, expanding the inhomogeneous $x I_0(x)$ and $x K_0(x)$ particular solutions yields the exact leading asymptote (Main Text Eq.~(18)):
\begin{equation}
  a_s(d) \equiv \frac{-X_2 a(X_2)}{\kappa_z} \;\sim\; \frac{(\kappa_z + \kappa_\perp)\sqrt{2\pi}}{2\kappa_z X_1 K_1(X_1)}\,X_2^{3/2} e^{-X_2} \qquad (\kappa_z + \kappa_\perp \neq 0),
\end{equation}
which equals $0.83516\,X_2^{3/2} e^{-d/\lambda}$ for cubic $O/T$ at $X_1 = 5$ (Table~\ref{tab:S4_coax}(b)). At the special compensation point $\kappa_z + \kappa_\perp = 0$ ($\kappa_z \neq 0$), introducing the auxiliary basis $H = K_1(X_1) + c_{\mathrm{bore}} K_0(X_1)$, $b = [I_1(X_1) - c_{\mathrm{bore}} I_0(X_1)]/H$, $U(x) = I_1(x) - b K_1(x)$, and $V(x) = I_0(x) + b K_0(x)$ reduces the BVP identically (verified symbolically to zero residual) to $\frac{\dd}{\dd x}[x(aV - Uh)] = \kappa_z \frac{\dd}{\dd x}(x U Q_0)$, yielding the exact closed form
\begin{equation}
  a_s^{\mathrm{spec}}(d) \;=\; \frac{1}{X_1 H\,V(X_2)} \;\sim\; \frac{\sqrt{2\pi}\,e^{-X_1}}{X_1 H}\,\sqrt{X_2}\,e^{-d/\lambda} \qquad (\kappa_z + \kappa_\perp = 0),
\end{equation}
whose prefactor at $(X_{\mathrm{core}}, X_1) = (4, 5)$ is $0.340636$ (exponential decay rate $1$, dropping by one factor of $X_2$ relative to the generic branch; verified against 200-digit solutions across four distinct core geometries to $< 10^{-12}$). Notice in Table~\ref{tab:S4_coax}(a) that the trapped bore field $h(X_1)$ converges to a finite nonzero constant ($-6.2611\times 10^{-3}$ for cubic $O/T$; $+3.4091\times 10^{-2}$ for pure axial) even for $\kappa_\perp = \kappa_z$. Replacing a matched core ($\lambda_{\mathrm{core}} = \lambda$) with a clean Nb core ($\lambda_{\mathrm{core}} = 0.25\lambda$) at $(X_{\mathrm{core}}, X_1) = (4, 5), d = 8\lambda$ shifts $a_s$ by only $-0.097\%$ for cubic $O/T$ ($\kappa_\perp/\kappa_z = +1$), but by $+1.007\%$ for pure-axial ($\kappa_\perp = 0$) and $+22.71\%$ on the compensation branch ($\kappa_\perp/\kappa_z = -1$). For opposite-sign anisotropy ($\kappa_\perp/\kappa_z = -2$, $X_1 = 5, d = 10\lambda, R_{os} = 100$), $a_s = -6.3986\times 10^{-4}$ gives signed recoil enhancement $F = 1.12910 > 1$ (whereas taking $|a_s|$ erroneously yields $0.87090$).

\begin{table}[ht]
  \centering
  \caption{\textbf{(a)} 200-digit coaxial wheel results ($X_{\mathrm{core}} = 4, X_1 = 5, X_2 = 5 + d/\lambda$), including signed transfer $a_s(d)$, trapped bore field $h(X_1)$, and Nb-core control ($\lambda_{\mathrm{core}} = 0.25\lambda$). \textbf{(b)} Large-$d$ asymptotic verification up to $d = 160\lambda$ for both cubic $O/T$ ($c_0 = 0.835162$) and the exact compensation branch $\kappa_z+\kappa_\perp=0$ ($c_{\mathrm{spec}} = 0.340636$, scaling $\propto \sqrt{X_2}\,e^{-d/\lambda}$ with decay rate $1$).}
  \label{tab:S4_coax}
  \footnotesize
  \begin{tabular}{@{}ccccccc@{}}
    \toprule
    \multicolumn{7}{c}{(a) Coaxial exponential silence and trapped bore field ($d/\lambda \in [1, 20]$)} \\
    \midrule
    $d/\lambda$ & Cubic $a_s(d)$ & Cubic $J_{\mathrm{spin,eff}}$ & Cubic $h(X_1)$ & Axial $a_s(d)$ & Axial $h(X_1)$ & Cubic w/ Nb core \\
    \midrule
    $1.0$ & $8.876\times 10^{-1}$ & $+0.386975$ & $-3.591\times 10^{-3}$ & $5.993\times 10^{-1}$ & $+3.152\times 10^{-2}$ & $8.842\times 10^{-1}$ \\
    $2.0$ & $6.112\times 10^{-1}$ & $+0.110624$ & $-5.635\times 10^{-3}$ & $3.657\times 10^{-1}$ & $+3.389\times 10^{-2}$ & $6.091\times 10^{-1}$ \\
    $4.0$ & $1.825\times 10^{-1}$ & $-0.318122$ & $-6.242\times 10^{-3}$ & $1.005\times 10^{-1}$ & $+3.409\times 10^{-2}$ & $1.821\times 10^{-1}$ \\
    $6.0$ & $4.087\times 10^{-2}$ & $-0.459706$ & $-6.261\times 10^{-3}$ & $2.182\times 10^{-2}$ & $+3.409\times 10^{-2}$ & $4.082\times 10^{-2}$ \\
    $8.0$ & $8.019\times 10^{-3}$ & $-0.492560$ & $-6.261\times 10^{-3}$ & $4.213\times 10^{-3}$ & $+3.409\times 10^{-2}$ & $8.011\times 10^{-3}$ \\
    $10.0$ & $1.458\times 10^{-3}$ & $-0.499121$ & $-6.261\times 10^{-3}$ & $7.586\times 10^{-4}$ & $+3.409\times 10^{-2}$ & $1.457\times 10^{-3}$ \\
    $12.0$ & $2.522\times 10^{-4}$ & $-0.500327$ & $-6.261\times 10^{-3}$ & $1.304\times 10^{-4}$ & $+3.409\times 10^{-2}$ & $2.520\times 10^{-4}$ \\
    $15.0$ & $1.704\times 10^{-5}$ & $-0.500562$ & $-6.261\times 10^{-3}$ & $8.749\times 10^{-6}$ & $+3.409\times 10^{-2}$ & $1.703\times 10^{-5}$ \\
    $20.0$ & $1.713\times 10^{-7}$ & $-0.500579$ & $-6.261\times 10^{-3}$ & $8.739\times 10^{-8}$ & $+3.409\times 10^{-2}$ & $1.712\times 10^{-7}$ \\
    \midrule
    \multicolumn{7}{c}{(b) 200-digit large-$d$ asymptotic verification ($X_1 = 5$)} \\
    \midrule
    $d/\lambda$ & Cubic $a_s(d)$ & $a_s e^{d/\lambda}/X_2^{3/2}$ & Ratio/$c_0$ & Spec.\ ($\kappa_z+\kappa_\perp=0$) & $a_s^{\mathrm{spec}} e^{d/\lambda}/\sqrt{X_2}$ & Log rate \\
    \midrule
    $10$ & $1.458\times 10^{-3}$ & $0.55274$ & $0.6618$ & $5.938\times 10^{-5}$ & $0.33771$ & --- \\
    $20$ & $1.713\times 10^{-7}$ & $0.66481$ & $0.7960$ & $3.493\times 10^{-9}$ & $0.33890$ & $0.9741$ \\
    $40$ & $9.493\times 10^{-16}$ & $0.74020$ & $0.8863$ & $9.680\times 10^{-18}$ & $0.33968$ & $0.9852$ \\
    $80$ & $1.110\times 10^{-32}$ & $0.78479$ & $0.9397$ & $5.660\times 10^{-35}$ & $0.34013$ & $0.9920$ \\
    $160$ & $5.587\times 10^{-67}$ & $0.80918$ & $0.9689$ & $1.424\times 10^{-69}$ & $0.34038$ & $0.9959$ \\
    \bottomrule
  \end{tabular}
\end{table}

\subsection{Polar \texorpdfstring{$C_{nv}$}{Cnv} Rotating Slab Exact ODE and Boundary Conditions}

For a non-chiral polar $C_{nv}$ superconductor (polar axis $\hat{\ve{z}}$, such as $\mathrm{CePt}_3\mathrm{Si}$, where mirror symmetry enforces $\kappa_{zz} \equiv 0$) occupying a slab $|z| \le d/2$ ($u = z/\lambda, D = d/2\lambda$) rotating about the in-plane axis $\hat{\ve{x}}$ ($\ve{\Omega} = \Omega\hat{\ve{x}}$), the Lifshitz invariant couples $Q_{\mathrm{rel},y}$ to $B_x - b_j B_L$ via $-(\kappa_{\mathrm{pol}}/\mu_0\lambda) Q_{\mathrm{rel},y}(B_x - b_j B_L)$. At zeroth order, $q_0(u) \equiv Q_{\mathrm{rel},0y}/(\lambda B_L) = \sinh u / \cosh D$ and $B_{0x}/B_L = 1 - q_0'(u) = 1 - \cosh u / \cosh D$. At first order in $\kappa_{\mathrm{pol}}$, writing $Q_{\mathrm{rel},1y} = \kappa_{\mathrm{pol}}\lambda B_L q_1(u)$ gives $H_x^{(1)} = -q_1'(u) - q_0(u)$ and $J_y^{(1)} = -q_1(u) + (1 - b_j) - \cosh u/\cosh D$. Substituting into Amp\`ere's law $\dd H_x^{(1)}/\dd u = J_y^{(1)}$ with natural exterior boundary conditions $H_x^{(1)}(\pm D) = 0$ gives the exact linear BVP (verified symbolically to zero residual):
\begin{equation}
  q_1''(u) - q_1(u) = -(1 - b_j), \qquad q_1'(\pm D) = -q_0(\pm D) = \mp\tanh D \implies q_1(u) = (1 - b_j) - \frac{\cosh u}{\cosh D}.
\end{equation}
At the slab center ($u = 0$), the orbital component decays exponentially ($q_{1,\mathrm{orb}}(0) = -1/\cosh D = -9.08\times 10^{-5}$ at $d = 20\lambda$), leaving the pure-spin interior plateau $q_{1,\mathrm{spin}}(0) = +0.50049$, whereas the surfaces $u = \pm D$ remain orbital-dominated ($q_{1,\mathrm{orb}}(\pm D) = -1$).

\section{Finite-Length Sealing, Annulus Field-Momentum Scaling, and AC Two-Fluid Analysis}

\subsection{Solid Prolate-Spheroid Demagnetization, Finite-\texorpdfstring{$\lambda_{\mathrm{Nb}}$}{lambda\_Nb} Choke Modes, and Annulus \texorpdfstring{$L_{\mathrm{EM}}$}{LEM}}

For a finite-length \emph{solid} cylinder of aspect ratio $\gamma = L/(2R)$, the prolate-spheroid demagnetization approximation gives $N_z = \frac{1-e_c^2}{e_c^2}\bigl(\frac{1}{2e_c}\ln\frac{1+e_c}{1-e_c} - 1\bigr)$ ($e_c = \sqrt{1-\gamma^{-2}}$), modifying the outer boundary condition to $H_z(X) + \frac{2 N_z}{1-N_z}\frac{a(X)}{X} = 0$ and $m_{\mathrm{tot},z}/m_{\mathrm{bare},z} = -a(X)/(1-N_z)$. Table~\ref{tab:S5_finiteL}(a) lists these prolate-spheroid demagnetization shifts for a solid cubic cylinder at $X = 50$ through $L/R = 1000$.

For the \emph{coaxial} reaction wheel (Yuan $\mathrm{Li}_2\mathrm{Pt}_3\mathrm{B}$ Nb-core design, $d = 14\lambda$, $h_{\mathrm{bore}} = -0.010972$), restoring SI units from the Section~S3.1 boundary condition $B_{0\phi}(X_1) = -1/X_1$ (for which $\int_{X_1}^{X_2} x Q_0\,\dd x = -1$) gives $|B_{\mathrm{bore}}| = \frac{\mu_0 |m_{\mathrm{bare}}|}{2\pi\lambda^2 L}|h(X_1)|$. Hence the infinite-length annular bore carries a dimensionless trapped flux ratio $|\Phi_{\mathrm{gap}}|/(\mu_0|m_{\mathrm{bare}}|/L) = |h(X_1)|(R_1^2 - R_0^2)/(2\lambda^2) = 0.02650$ ($0.03261$ including the Nb-core London skin layer), orders of magnitude above the sidewall transfer $a_s = 4.294\times 10^{-5}$. Table~\ref{tab:S5_finiteL}(b) lists the remaining worst-case shared-channel transfer headroom $\Delta a_{\max} = (1-g_e^{-1})/10100 - |a_s|$ ($2.22\times 10^{-6}\text{--}2.91\times 10^{-5}$) and shell $\lambda$-headroom ($0.36\%\text{--}6.84\%$) for all five Table~1 designs. Closing the bottom end with a $1.0\,\mu\mathrm{m}$ ($20\lambda_{\mathrm{Nb}}$) Nb cap gives bulk decay scale $e^{-20} = 2.06\times 10^{-9}$. For the $3.0\,\mu\mathrm{m}$ straight Nb coaxial choke ($R_0 = 1.5\,\mu\mathrm{m}, R_1 = 1.7\,\mu\mathrm{m}$), solving the exact axisymmetric London evanescent waveguide eigenmode ($A_\phi = u(r)e^{-kz}$ matching $J_1, Y_1$ in the gap to $I_1(qr), K_1(qr)$ with $q = \sqrt{\lambda_{\mathrm{Nb}}^{-2}-k^2}$ in the Nb walls; cross-checked by DOP853 ODE shooting on all four rows including ideal wall $\lambda_{\mathrm{Nb}} = 0$ to $\le 1.55\times 10^{-13}\,\mu\mathrm{m}^{-1}$) yields $k = 15.717, 12.535, 10.313, 8.666\,\mu\mathrm{m}^{-1}$ and $3\,\mu\mathrm{m}$ single-mode attenuation $3.33\times 10^{-21}, 4.66\times 10^{-17}, 3.66\times 10^{-14}, 5.11\times 10^{-12}$ for $\lambda_{\mathrm{Nb}} = 0, 25, 50, 75\ \mathrm{nm}$ respectively.

To quantify actual finite-length end-coupling directly under the exact same transfer normalization rather than relying solely on straight-section decay scales, we solve the 2D axisymmetric $(r,z)$ finite-length London--Maxwell BVP in SI units,
\begin{equation}
  \nabla\times\!\left[\frac{1}{\mu_0}\nabla\times(A_\phi\hat{\ve{\phi}}) - M_z\hat{\ve{z}}\right] + \frac{1}{\mu_0\lambda^2}A_\phi\hat{\ve{\phi}} = J_\phi\hat{\ve{\phi}},
  \label{eq:S_axi_bvp}
\end{equation}
in variational tensor-product Q2 finite-element form for $U = r A_\phi$ (integrating $-\partial_r M_z$ by parts so surface magnetization sheets are represented exactly without interface smearing). The graded mesh employs $2\times$ or $3\times$ base refinement inside the fixed $120\,\mu\mathrm{m}$ near-field box ($78$ or $117$ radial Q2 elements) plus geometric dyadic outer-vacuum extension ($4$ or $6$ Q2 elements per octave) up to $R_{\max} = Z_{\mathrm{pad}} = 7680\,\mu\mathrm{m}$, and we subtract the exact same-radial-grid 1D infinite-length transfer $a_{1\mathrm{D}}^{\mathrm{grid}}$ to isolate the pure finite-end shift $\Delta a_{\mathrm{end}} = a_{2\mathrm{D}}(L) - a_{1\mathrm{D}}^{\mathrm{grid}}$ free of $O(1)$ bulk discretization offset (Table~\ref{tab:S5_finiteL}(c)). The calculation prescribes the infinite-cylinder profiles of $M_z(r)$ and $J_\phi(r)$ throughout the chiral section ($|z|<L/2$, zero outside) and solves for the finite-device screening field, holding these sources fixed near the current turn. For Yuan $\mathrm{Li}_2\mathrm{Pt}_3\mathrm{B}$ ($L = 1\ \mathrm{mm}$), leaving the bore ends uncapped (\texttt{open}, $3840\,\mu\mathrm{m}$, $3\times$ mesh) produces a massive end leakage $\Delta a_{\mathrm{end}} = +1.965\times 10^{-4}$ (scaling cleanly as $1/L$: $+3.931\times 10^{-4}$ at $L = 0.5\ \mathrm{mm}$), exceeding the entire Yuan shared-channel headroom ($6.623\times 10^{-6}$) by $29.7\times$ and proving numerically that open ends violate the $1\%$ target (and $+2.425\times 10^{-4} = 109.1\times$ headroom for Chiral HF). Direct full-length asymmetric \texttt{mixed} solves (1.0\,$\mu$m Nb bottom cap at $+L/2$ and 3.0\,$\mu$m Nb coaxial top choke at $-L/2$, $\lambda_{\mathrm{Nb}} = 50\ \mathrm{nm}$) reveal strong finite-box sensitivity at small outer boxes---decreasing from $+1.320\times 10^{-7}$ ($1.99\%$ of Yuan headroom) at $120\,\mu\mathrm{m}$ to $+4.661\times 10^{-8}$ ($0.704\%$) at $240\,\mu\mathrm{m}$---before converging cleanly to the isolated-device limit $+2.281\times 10^{-8}$ ($0.344\%$ of Yuan headroom, $>8600\times$ suppression) at $7680\,\mu\mathrm{m}$ (final $3840 \to 7680\,\mu\mathrm{m}$ doubling shift $0.049\%$; at $3840\,\mu\mathrm{m}$, the symmetric \texttt{cap} $+3.836\times 10^{-8}$ and \texttt{choke} $+7.277\times 10^{-9}$ half-sum $+2.282\times 10^{-8}$ matches the direct full-length asymmetric solve to $<0.01\%$, confirming long-sample end decoupling). For the tightest Chiral HF design ($\Delta a_{\max} = 2.224\times 10^{-6}$), direct full-length \texttt{mixed} end leakage likewise drops from $+2.244\times 10^{-7}$ ($10.1\%$ at $120\,\mu\mathrm{m}$) to $+2.801\times 10^{-8}$ ($1.260\%$ of headroom, $>8600\times$ suppression; final doubling shift $0.071\%$; $3840\,\mu\mathrm{m}$ components $+4.792\times 10^{-8}$ cap and $+8.142\times 10^{-9}$ choke). Evaluating the same $3840\,\mu\mathrm{m}$ fixed-physical-shell ($d = 5.096\,\mu\mathrm{m}$) full-length \texttt{mixed} solve using the self-consistent $N_k = 96$ BCS temperature nodes ($\rho_s = 0.397020, R_{os} = 18.23855$ at $0.80\,T_c$; $\rho_s = 0.165646, \lambda = 0.89436\,\mu\mathrm{m}, R_{os} = 20.09789$ at $0.92\,T_c$) yields $\Delta a_{\mathrm{end}} = -1.224\times 10^{-6}$ ($\Delta F = +4.70\times 10^{-5}$) at $0.80\,T_c$ and $-7.721\times 10^{-5}$ ($\Delta F = +3.25\times 10^{-3}$) at $0.92\,T_c$, confirming that axisymmetric end perturbations do not alter the coaxial recoil sign at either temperature. Non-axisymmetric 3D feed-corner asymmetries and static-field $1\omega_0$ cross terms remain outside this axisymmetric BVP and must be controlled in full hardware prototyping. Evaluating the cylindrical-annulus scaling estimate $|L_{\mathrm{EM}}| \approx \varepsilon_0 R_1 (E_{r,\max}/2)|B_{\mathrm{bore}}|V_{\mathrm{gap}}$ at the derated Yuan current $I_{\mathrm{op}}^{(150)} = 23.28\ \mathrm{mA}$ and $f_0 = 50\ \mathrm{kHz}$ ($V_{\mathrm{ind}} = 5.450\times 10^{-7}\ \mathrm{V}$, $E_{r,\max} = 2.725\ \mathrm{V/m}$, $|B_{\mathrm{bore}}| = 1.692\times 10^{-6}\ \mathrm{T}$ at $|R_{os}| = 100$) yields $|L_{\mathrm{EM}}| = 6.98\times 10^{-38}\ \mathrm{J\cdot s}$, i.e., $|L_{\mathrm{EM}}|/|L_{\mathrm{spin},0}| \approx 1.21\times 10^{-11}$ (products of two linear AC fields generate DC and $2\omega_0$ rather than $1\omega_0$, whereas $1\omega_0$ interference stems from static-field, lead, and shield cross terms). For fixed $\Delta_{\mathrm{Nb}} = 1.5\ \mathrm{meV}$, the Nb thermal BCS factor $\exp(-\Delta_{\mathrm{Nb}}/k_B T)$ is $2.53\times 10^{-76}$ at $0.1\ \mathrm{K}$ but $4.15\times 10^{-4}$ at $0.92\,T_c = 2.24\ \mathrm{K}$, so exponential gap suppression alone cannot bound elevated-temperature shield torques.

\begin{table}[ht]
  \centering
  \caption{\textbf{(a)} Prolate-spheroid demagnetization approximation for a finite-length solid cubic-$O$ cylinder at $X = R/\lambda = 50$. \textbf{(b)} Shared-channel remaining transfer headroom $\Delta a_{\max} = 4.9562\times 10^{-5} - |a_s|$ (below $1\%$ geometric error at $|R_{os}|=100$) and shell $\lambda$-headroom for the five Table~1 coaxial designs. \textbf{(c)} Direct 2D axisymmetric $(r,z)$ finite-length ($L = 1.0\ \mathrm{mm}$) variational Q2 finite-element end-coupling analysis ($\lambda_{\mathrm{Nb}} = 50\ \mathrm{nm}$, fixed near-field mesh inside $120\,\mu\mathrm{m}$ at $2\times$ or $3\times$ base refinement): open bore ends exceed headroom $29.7\text{--}109\times$, whereas direct full-length asymmetric \texttt{mixed} (cap + choke) sealing converges over $R_{\max} = Z_{\mathrm{pad}} = 120\text{--}7680\,\mu\mathrm{m}$ to $0.344\%$ (Yuan) and $1.260\%$ (Chiral HF) of headroom in the isolated limit.}
  \label{tab:S5_finiteL}
  \scriptsize
  \begin{tabular}{@{}lcccc@{}}
    \toprule
    \multicolumn{5}{c}{(a) Solid cubic-$O$ prolate-spheroid demagnetization approximation ($X = 50$)} \\
    \midrule
    Aspect ratio $L/R$ & $N_z$ & $m_{\mathrm{tot}}/m_{\mathrm{bare}}$ & Shift vs.\ $L=\infty$ & $J_{\mathrm{spin,eff}}$ \\
    \midrule
    $5$ & $1.351\times 10^{-1}$ & $0.011728$ & $+14.92\%$ & $-0.488851$ \\
    $10$ & $5.582\times 10^{-2}$ & $0.010784$ & $+5.66\%$ & $-0.489795$ \\
    $20$ & $2.029\times 10^{-2}$ & $0.010408$ & $+1.99\%$ & $-0.490171$ \\
    $50$ & $4.671\times 10^{-3}$ & $0.010252$ & $+0.451\%$ & $-0.490327$ \\
    $100$ & $1.443\times 10^{-3}$ & $0.010220$ & $+0.139\%$ & $-0.490359$ \\
    $250$ & $2.894\times 10^{-4}$ & $0.010209$ & $+0.028\%$ & $-0.490371$ \\
    $300$ & $2.091\times 10^{-4}$ & $0.010208$ & $+0.020\%$ & $-0.490371$ \\
    $1000$ & $2.363\times 10^{-5}$ & $0.010206$ & $+0.002\%$ & $-0.490373$ \\
    \midrule
    \multicolumn{5}{c}{(b) Coaxial shared-channel transfer headroom ($|R_{os}|=100$, $<1\%$ geometric error)} \\
    \midrule
    Table~1 Design & Nominal $|a_s|$ & Geom.\ err & Remaining $\Delta a_{\max}$ & $\lambda$-headroom to $1\%$ \\
    \midrule
    $\mathrm{Li}_2\mathrm{Pt}_3\mathrm{B}$ (Yuan \cite{Yuan2006}) & $4.294\times 10^{-5}$ & $0.866\%$ & $6.623\times 10^{-6}$ & $+1.123\%$ \\
    $\mathrm{Li}_2\mathrm{Pt}_3\mathrm{B}$ (H\"afliger \cite{Hafliger2009}) & $2.042\times 10^{-5}$ & $0.412\%$ & $2.914\times 10^{-5}$ & $+6.844\%$ \\
    $\mathrm{Mo}_3\mathrm{Al}_2\mathrm{C}$ (Karki \cite{Karki2010}) & $4.335\times 10^{-5}$ & $0.875\%$ & $6.216\times 10^{-6}$ & $+1.048\%$ \\
    Chiral HF (model) & $4.734\times 10^{-5}$ & $0.955\%$ & $2.224\times 10^{-6}$ & $+0.357\%$ \\
    Chiral Te-like (model) & $4.052\times 10^{-5}$ & $0.818\%$ & $9.038\times 10^{-6}$ & $+1.582\%$ \\
    \midrule
    \multicolumn{5}{c}{(c) Direct 2D axisymmetric $(r,z)$ Q2 FEM finite-length ($L = 1.0\ \mathrm{mm}$) outer-domain convergence ($\lambda_{\mathrm{Nb}} = 50\ \mathrm{nm}$)} \\
    \midrule
    End Geometry (Outer Box / Q2 Refinement) & $\Delta a_{\mathrm{end}}$ (Yuan) & Yuan $\Delta a_{\mathrm{end}}/\Delta a_{\max}$ & $\Delta a_{\mathrm{end}}$ (Chiral HF) & HF $\Delta a_{\mathrm{end}}/\Delta a_{\max}$ \\
    \midrule
    Uncapped \texttt{open} ($L=1\ \mathrm{mm}$, $3840\,\mu\mathrm{m}$, $3\times$/$2\times$) & $+1.965\times 10^{-4}$ & $29.67\times$ & $+2.425\times 10^{-4}$ & $109.1\times$ \\
    Uncapped \texttt{open} ($L=0.5\ \mathrm{mm}$, $3840\,\mu\mathrm{m}$, $2\times$) & $+3.931\times 10^{-4}$ & $59.36\times$ ($1/L$) & --- & --- \\
    Symmetric $1.0\,\mu\mathrm{m}$ \texttt{cap} ($3840\,\mu\mathrm{m}$, $3\times$/$2\times$) & $+3.836\times 10^{-8}$ & $0.579\%$ & $+4.792\times 10^{-8}$ & $2.155\%$ \\
    Symmetric $3.0\,\mu\mathrm{m}$ \texttt{choke} ($3840\,\mu\mathrm{m}$, $3\times$/$2\times$) & $+7.277\times 10^{-9}$ & $0.110\%$ & $+8.142\times 10^{-9}$ & $0.366\%$ \\
    Full-length \texttt{mixed} ($R_{\max}=120\,\mu\mathrm{m}$, $2\times$) & $+1.320\times 10^{-7}$ & $1.993\%$ & $+2.244\times 10^{-7}$ & $10.09\%$ \\
    Full-length \texttt{mixed} ($R_{\max}=240\,\mu\mathrm{m}$, $2\times$) & $+4.661\times 10^{-8}$ & $0.704\%$ & $+7.075\times 10^{-8}$ & $3.182\%$ \\
    Full-length \texttt{mixed} ($R_{\max}=960\,\mu\mathrm{m}$, $2\times$) & $+2.353\times 10^{-8}$ & $0.355\%$ & $+2.930\times 10^{-8}$ & $1.318\%$ \\
    Full-length \texttt{mixed} ($R_{\max}=1920\,\mu\mathrm{m}$, $2\times$) & $+2.290\times 10^{-8}$ & $0.346\%$ & $+2.818\times 10^{-8}$ & $1.268\%$ \\
    Full-length \texttt{mixed} ($R_{\max}=3840\,\mu\mathrm{m}$, $2\times$) & $+2.282\times 10^{-8}$ & $0.345\%$ & $+2.803\times 10^{-8}$ & $1.261\%$ \\
    \textbf{Full-length \texttt{mixed} ($R_{\max}=7680\,\mu\mathrm{m}$, $2\times$)} & $\mathbf{+2.281\times 10^{-8}}$ & $\mathbf{0.344\%}$ & $\mathbf{+2.801\times 10^{-8}}$ & $\mathbf{1.260\%}$ \\
    \bottomrule
  \end{tabular}
\end{table}

\subsection{AC Two-Fluid Analysis (\texorpdfstring{$1\ \mathrm{kHz}\text{--}1\ \mathrm{MHz}$}{1 kHz-1 MHz}) and Operating-Point Ohmic Bounds}

Under harmonic modulation $I(t) = I_{\mathrm{op}}\cos(\omega_0 t)$, conservative full-$\sigma_n$ two-fluid bounds give $J_n/J_s \le \omega_0\mu_0\lambda^2\sigma_n$, inner-wall ohmic heating $P_{\mathrm{ohm}} \le \frac{1}{2}\sigma_n(\mu_0\lambda^2\omega_0 J_s)^2(2\pi R_1\lambda L)$ (using the inner current-carrying radius $R_1 = 1.7\,\mu\mathrm{m}$), and retardation $(\omega_0 R_2/c)^2$ (using the full outer shell radius $R_2$). Table~\ref{tab:S6_ac} reports both the frequency sweep across all five geometries (including H\"afliger $R_2 = 10.82\,\mu\mathrm{m}$, where $(\omega_0 R_2/c)^2 = 1.29\times 10^{-16}$) and the conservative upper-bound $50\ \mathrm{kHz}$ shell dissipation evaluated at the higher concentric $0.8\,B_{c1}$ currents (for a fixed concentric reference current profile, scaling current down by $1/G$ reduces this estimate by $G^{-2} \approx 0.52\text{--}0.63$, whereas computing the exact eccentric dissipation ratio requires integrating $J_s^2$ over the eccentric cross section).

\begin{table}[ht]
  \centering
  \caption{Conservative full-$\sigma_n$ AC two-fluid upper bounds (outer radius $R_2$ for retardation; inner-wall radius $R_1 = 1.7\,\mu\mathrm{m}, L = 1\ \mathrm{mm}$ for ohmic volume): \textbf{(a)} frequency sweep at reference $J_s = 5\times 10^8\ \mathrm{A/m^2}$; \textbf{(b)} concentric $0.8\,B_{c1}$ upper-bound operating points at $f_0 = 50\ \mathrm{kHz}$.}
  \label{tab:S6_ac}
  \footnotesize
  \begin{tabular}{@{}lcccc@{}}
    \toprule
    \multicolumn{5}{c}{(a) Frequency sweep benchmark ($J_s = 5\times 10^8\ \mathrm{A/m^2}$, inner-wall $R_1 = 1.7\,\mu\mathrm{m}$)} \\
    \midrule
    Material ($\lambda, R_2, \sigma_n$) & $f_0$ & $J_n/J_s$ (upper) & $(\omega_0 R_2/c)^2$ & $P_{\mathrm{ohm}}$ (W, upper) \\
    \midrule
    $\mathrm{Li}_2\mathrm{Pt}_3\mathrm{B}$ Yuan ($364\ \mathrm{nm}, 6.80\,\mu\mathrm{m}, 10^7\ \mathrm{S/m}$) & $1\ \mathrm{kHz}$ & $1.05\times 10^{-8}$ & $2.03\times 10^{-20}$ & $5.32\times 10^{-21}$ \\
    $\mathrm{Li}_2\mathrm{Pt}_3\mathrm{B}$ Yuan & $50\ \mathrm{kHz}$ & $5.23\times 10^{-7}$ & $5.07\times 10^{-17}$ & $1.33\times 10^{-17}$ \\
    $\mathrm{Li}_2\mathrm{Pt}_3\mathrm{B}$ Yuan & $1\ \mathrm{MHz}$ & $1.05\times 10^{-5}$ & $2.03\times 10^{-14}$ & $5.32\times 10^{-15}$ \\
    $\mathrm{Li}_2\mathrm{Pt}_3\mathrm{B}$ H\"afl.\ ($608\ \mathrm{nm}, 10.82\,\mu\mathrm{m}, 10^7$) & $50\ \mathrm{kHz}$ & $1.46\times 10^{-6}$ & $1.29\times 10^{-16}$ & $1.73\times 10^{-16}$ \\
    $\mathrm{Mo}_3\mathrm{Al}_2\mathrm{C}$ Karki ($375.5\ \mathrm{nm}, 6.96\,\mu\mathrm{m}, 5\times 10^6$) & $50\ \mathrm{kHz}$ & $2.78\times 10^{-7}$ & $5.31\times 10^{-17}$ & $7.77\times 10^{-18}$ \\
    Chiral HF ($500\ \mathrm{nm}, 8.70\,\mu\mathrm{m}, 2\times 10^6$) & $50\ \mathrm{kHz}$ & $1.97\times 10^{-7}$ & $8.31\times 10^{-17}$ & $1.30\times 10^{-17}$ \\
    Chiral Te-like ($300\ \mathrm{nm}, 5.90\,\mu\mathrm{m}, 5\times 10^6$) & $50\ \mathrm{kHz}$ & $1.78\times 10^{-7}$ & $3.82\times 10^{-17}$ & $2.53\times 10^{-18}$ \\
    \midrule
    \multicolumn{5}{c}{(b) Concentric $0.8\,B_{c1}$ coaxial operating points at $f_0 = 50\ \mathrm{kHz}$ (upper bound over $\delta=150\ \mathrm{nm}$ derating)} \\
    \midrule
    Material & $I_{\mathrm{con}}$ (mA) & $J_n/J_s$ (upper) & $P_{\mathrm{ohm}}$ (fW, upper) & Equiv.\ $R_{\mathrm{ser}}$ ($\mathrm{p}\Omega$) \\
    \midrule
    $\mathrm{Li}_2\mathrm{Pt}_3\mathrm{B}$ (Yuan \cite{Yuan2006}) & $31.44$ & $5.23\times 10^{-7}$ & $3.48$ & $7.04$ \\
    $\mathrm{Li}_2\mathrm{Pt}_3\mathrm{B}$ (H\"afliger \cite{Hafliger2009}) & $12.68$ & $1.46\times 10^{-6}$ & $2.64$ & $32.79$ \\
    $\mathrm{Mo}_3\mathrm{Al}_2\mathrm{C}$ (Karki \cite{Karki2010}) & $31.96$ & $2.78\times 10^{-7}$ & $1.97$ & $3.86$ \\
    Chiral HF model & $19.75$ & $1.97\times 10^{-7}$ & $0.71$ & $3.65$ \\
    Chiral Te-like model & $48.50$ & $1.78\times 10^{-7}$ & $2.32$ & $1.97$ \\
    \bottomrule
  \end{tabular}
\end{table}

\section{Converged \texorpdfstring{$N_k = 96$}{Nk=96} Self-Consistent BCS Three-Orbital BdG Tables}

\subsection{Irreducible-Wedge Folding, Direct \texorpdfstring{$12\times 12$}{12x12} Eigenvector Check, and SC-BCS Gap Equation}

In the 12-component Nambu basis $\Psi_{\ve{k}} = (c_{\ve{k}+\ve{q}}, c^\dagger_{-\ve{k}+\ve{q}})^T$, the zero-field cubic-$O$ BdG Hessian is invariant under $C_{4z}$, $C_{2d}\mathcal{T}$, $C_{2x}\mathcal{T}$, and $\mathcal{T}$ (folding the $k_z > 0$ half-zone; chiral cubic $O$ has no mirror planes, while twofold rotations and time reversal preserve the bilinear response), folding the $N_k^3 = 884{,}736$ full-BZ mesh ($N_k = 96$) onto $56{,}448$ multiplicity-weighted wedge points (verified against full-BZ summation at $N_k = 16$ to $7.66\times 10^{-15}$). Diagonalizing the $6\times 6$ normal-state Bloch Hamiltonian $H_0(\ve{k}) = U_{\ve{k}}\mathrm{diag}(\tilde\varepsilon_{\ve{k},n})U_{\ve{k}}^\dagger$ (where $-\mu$ is already included in $H_0$, so $E_{\ve{k},n} = \sqrt{\tilde\varepsilon_{\ve{k},n}^2 + \Delta^2}$ without double-counting $\mu$) yields the exact analytic Kubo/Nambu-projector BdG Hessian for the superfluid stiffness $D_s \equiv \partial^2 f/\partial q_z^2$ and Edelstein susceptibilities $\chi_{Lq} \equiv \partial\langle L_z\rangle/\partial q_z$ and $\chi_{Sq} \equiv \partial\langle S_z\rangle/\partial q_z$, cross-checked directly against $12\times 12$ Nambu eigenvector thermal expectations $\partial_q\langle L_z, S_z\rangle$ at $N_k = 32$ to $1.44\times 10^{-7}$ ($D_s$), $8.98\times 10^{-9}$ ($\chi_{Lq}$), and $3.51\times 10^{-9}$ ($\chi_{Sq}$). For temperature sweeps and fixed-interaction $\mu$-sweeps, we solve the exact self-consistent BCS gap equation $U_{\mathrm{pair}}^{-1} = N_{\mathrm{tot}}^{-1}\sum_{\ve{k},n}\tanh(E_{\ve{k},n}/2T)/(2E_{\ve{k},n})$ anchored to $\Delta(0) = 0.15$ at $\mu = +2.0$ ($U_{\mathrm{pair}} = 0.28767, T_c = 0.084213, \Delta_0/T_c = 1.781$; max gap-equation residual $5.95\times 10^{-14}$ across the $T$-sweep and $1.60\times 10^{-14}$ across the fixed-$U_{\mathrm{pair}}$ $\mu$-sweep). Fixed-$\Delta$ chemical-potential, SOC, and polar $C_{4v}$ sweeps explicitly hold $\Delta = 0.15, T = 0.02$.

\subsection{Mesh Convergence, Bloch Surrogate Total-Derivative Theorem, and Temperature Sweep}

Table~\ref{tab:S7_bdg_conv}(a) lists the full $N_k = 16\text{--}96$ convergence sequence and normal-state ($\Delta = 0$) zero verification evaluated at the actual self-consistent $T_c = 0.084213$. Table~\ref{tab:S7_bdg_conv}(b) resolves the low-energy Bloch relativistic surrogate $\{H_0(\ve{k}+\ve{q}), K_{\mathrm{op}}\}$ ($K_{\mathrm{op}} \equiv L_z+2S_z$, with $H_0$ already incorporating $-\mu$), separating the frozen-probe state response $B = \partial_q\langle\{H_0(\ve{k}), K_{\mathrm{op}}\}\rangle_q$ from the explicit operator-derivative (contact) term $C = \langle\{\partial_{k_z} H_0, K_{\mathrm{op}}\}\rangle$. Its exact cancellation $B + C \equiv 0$ follows analytically in four lines (verified symbolically to zero residual). Let $x_i(\ve{k})$ be the eigenvalues of $H_0(\ve{k})$ (already shifted by $-\mu$), $E_i = \sqrt{x_i^2+\Delta^2}$, $u_i \equiv \tanh(E_i/2T)/E_i$, and $n_i = (1 - x_i u_i)/2$ the equilibrium electron occupation, with constant spin-singlet gap $\Delta$, momentum-independent Hermitian matrix $K_{\mathrm{op}} = L_z + 2S_z$, and velocity $v = \partial_{k_z} H_0$. Writing the linear electron density-matrix response as $\rho'_{ij} = \mathcal{K}_{ij} v_{ij}$, substituting $f_i = (1 - E_i u_i)/2$ into the Bogoliubov--Kubo kernel with $D \equiv x_i x_j + \Delta^2$ gives
\begin{equation}
  \mathcal{K}_{ij} = \frac{1}{2}\!\left[\left(1+\frac{D}{E_i E_j}\right)\frac{f_i - f_j}{E_i - E_j} + \left(1-\frac{D}{E_i E_j}\right)\frac{f_i + f_j - 1}{E_i + E_j}\right] = -\frac{(E_i^2 + D)u_i - (E_j^2 + D)u_j}{2(E_i^2 - E_j^2)}.
  \label{eq:S_Kij}
\end{equation}
Using $E_i^2 - E_j^2 = (x_i + x_j)(x_i - x_j)$ and $E_i^2 + D + x_i(x_i - x_j) = 2 E_i^2$, the combined moving-operator kernel collapses identically to a divided difference:
\begin{equation}
  (x_i + x_j)\mathcal{K}_{ij} + n_i + n_j \;=\; \frac{b(x_i) - b(x_j)}{x_i - x_j}, \qquad b(x) \equiv x - E^2 u(x) = x - \sqrt{x^2+\Delta^2}\tanh\!\frac{\sqrt{x^2+\Delta^2}}{2T},
  \label{eq:S_BC_id}
\end{equation}
with continuous degenerate limit $b'(x_i)$ as $x_j \to x_i$ and exact value $+1$ for opposite energies $x_i = -x_j \neq 0$. Contracting Eq.~\eqref{eq:S_BC_id} with $\mathrm{Re}(v_{ij}(K_{\mathrm{op}})_{ji})$ and summing over $(i,j)$ reproduces the exact Daletskii--Krein matrix-function derivative $\partial_{k_z}\mathrm{Tr}[K_{\mathrm{op}}\,b(H_0(\ve{k}))]$, whose integral over the periodic Brillouin zone vanishes identically in \emph{both} the superconducting and normal states (verified at $N_k = 96$ to $-1.77\times 10^{-8}$ SC and $+2.88\times 10^{-9}$ normal, whereas frozen $B$ alone stays $-0.05665$ in the normal state). This proof requires neither $[H_0, K_{\mathrm{op}}] = 0$ nor pointwise cancellation on a finite mesh, applies strictly to constant singlet $\Delta$ and $\ve{k}$-independent $K_{\mathrm{op}}$, and does not bound microscopic Main Text Eq.~(9) interband projections or heavy-element atomic-core matrix elements.

Table~\ref{tab:S8_temp} documents (a) the converged $N_k = 96$ self-consistent BCS sweep (plotting $Y = J_{\mathrm{el}}/|J_{\mathrm{spin}}| = -F$ for the \emph{same} geometry when $\chi_{Sq} > 0$, where $\lambda_0 \equiv \lambda(0)$ and $X_0 \equiv R/\lambda_0$, including the exact $+17.27\%$ two-fluid $\lambda(T)$ bias at $t_*^{\mathrm{sol}} = 0.6999$), (b) the phenomenological $\tanh$ coarse-vs.-fine mesh convergence test resolving the $N_k = 32$ aliasing artifact, and (c) the $0.80\,T_c$ SC-BCS band-parameter robustness sweep ($N_k = 96$, recalibrating $U_{\mathrm{pair}}$ to $\Delta_0 = 0.15$ at each parameter set with fixed Yuan physical radii and $\lambda_0 = 364\ \mathrm{nm}$; seven parametric model controls rather than a material success rate), distinguishing the two comparisons explicitly: moderate $t_d$ and $\mu$ variations preserve both opposite-sign flips ($5/7$ cases for Nb-core coax vs.\ open solid wire; $6/7$ cases for same-wire open vs.\ closed Nb sleeve), whereas $\lambda_{\mathrm{SOC}} = 0.10$ ($R_{os} = +152.1$) separates the two predictions by driving $F_{20} = -12.193, F_{\mathrm{Nb}} = -0.3834$ same-sign while the closed sleeve still flips to $F_{\mathrm{slv}} = +0.9688$, and $\lambda_{\mathrm{SOC}} = 0.70$ reverses $\chi_{Sq}$ itself ($H = -0.791 < 0$, all three assemblies $F_j > 0$ so per-Ampere $H F_j < 0$) as an explicit same-sign counterexample for both tests. For the $N_k = 96$ 45-point $\mu$-sweeps ($\mu \in [-2.2, +2.2]$): fixed $\Delta = 0.15$ yields $9/45$ points $<0.05\%$, $36/45$ $<0.5\%$, median $0.0844\%$, peak $15.58\%$ at $\mu = 0.9$, exact spin-zero absolute residuals $J_{\mathrm{leak}}/q = +4.929\times 10^{-7}$ at $\mu_{S1} = 0.90595$ (finite-wall total root $0.90501$, window $\Delta\mu = 9.45\times 10^{-4}$) and $+1.593\times 10^{-6}$ at $\mu_{S2} = 1.52828$ (total root $1.52933$, $\Delta\mu = 1.05\times 10^{-3}$), and $\mu_L^* = 0.5496$ (intra $+4.68\times 10^{-5}$ cancelling inter $-4.68\times 10^{-5}$ with summed interband magnitudes $0.2657$; varying $t_d = 0.15, 0.25, 0.35$ at $N_k=64$ shifts $\mu_L^* = -0.138, +0.550, +0.916$). At $\mu_L^* = 0.5496$ ($N_k = 96$, central difference $h = 5\times 10^{-4}$), the total slope $\partial_\mu\chi_{Lq} = +0.02409$ receives substantial contributions from multiple energy-ordered band pairs---led by $(2,6): +0.01430$, $(1,5): +0.01056$, $(4,6): +0.00774$, $(2,5): +0.00627$, $(3,6): -0.00473$, and $(1,4): -0.00472$---while partitioning the $h = 10^{-5}$ interband slope by normal-state band gap $g_{ij} = |\epsilon_i - \epsilon_j|$ confirms that small-gap pairs with $0 < g_{ij} < 0.15\,t_\sigma$ contribute only $0.342\%$ ($1.158\%$ up to $0.30\,t_\sigma$) of the summed absolute interband slopes at $N_k = 96$, so the sign change is supported by a multiband Brillouin-zone integral (without identifying a single momentum-localized avoided crossing or excluding local hybridization contributions to wavefunction mixing). Moreover, on this fixed-$\Delta$ slice, $\chi_{Sq}(\mu_L^*)$ changes sign between $t_d = 0.25$ and $0.35$, producing a transverse joint coincidence $\chi_{Lq} = \chi_{Sq} = 0$ at $(t_d, \mu) \approx (0.27248, 0.65443)$ ($N_k = 96$, numerical root residuals $\le 3.3\times 10^{-17}$; $\approx (0.27233, 0.65378)$ at $N_k = 64$), so separation of orbital and spin roots is parameter-dependent rather than universal. Fixed-$U_{\mathrm{pair}} = 0.28767$ SC-BCS yields $45/45$ sampled $\chi_{Sq} > 0$ ($\min 1.394\times 10^{-4}$ at $\mu = 1.4$), $\mu_L^{\mathrm{SC}} = 0.3460$, median leak $0.0504\%$, and max $1.17\%$. In a fixed-physical-radius control calibrated to $(X_{\mathrm{core}}, X_1, X_2) = (4,5,19)$ at $\mu = 2$ (scaling $R/\lambda(\mu)\propto\sqrt{D_s(\mu)/D_s(2)}$), peak leakage across all $45$ points drops to $0.496\%$ (fixed $\Delta$) and $0.539\%$ (fixed $U_{\mathrm{pair}}$), both at $\mu = 2.2$.

\emph{Avoided-crossing mixing-ablation control and 42-point local recoil window (Table~\ref{tab:S8_temp}(d) and Fig.~\ref{fig:S1_ablation}).} To test directly whether a designated local avoided crossing is necessary for the fixed-$\Delta$ orbital zero $\mu_L^* = 0.549595$ ($N_k = 96$), we inspect the momentum line $\ve{k}(u) = (z+u,\pi,z-u)$ where $z/\pi = 0.50757275$ is chosen specifically so that the band-2/3 midpoint satisfies $(\varepsilon_2 + \varepsilon_3)/2 = \mu_L^*$ at $u = 0$ (bare diagonal $p_x, p_z$ bands cross at $c = 0.6 - 2.6\cos z = 0.661849$ with fourfold degeneracy including spin, while full mixing opens a gap $\Delta\varepsilon_{23} = 0.856216$ and exchanges $p_x/p_z$ orbital character symmetrically across $u = 0$; Fig.~\ref{fig:S1_ablation}(a)). Because $z$ is chosen from the known $\mu_L^*$, this energy coincidence does not establish causality; moreover, at fixed $\ve{k}$, the BdG pair kernel $\mathcal{K}_{ij}(\mu)$ in Eq.~\eqref{eq:S_Kij} is strictly even about the pair midpoint $\bar\varepsilon = (\varepsilon_i+\varepsilon_j)/2$ ($\partial_\mu\mathcal{K}_{ij}(\bar\varepsilon) = 0$ analytically by symmetry). Evaluating both the bare kernel $\mathcal{K}_{23}$ and the weighted bidirectional band-pair contribution $W_{23} \equiv 2\mathrm{Re}[(v_z)_{23}(L_z)^*_{23}]\mathcal{K}_{23}$ (matrix factor $0.32991242$) at $u = 0$ for $\mu_L^* + \delta$ ($\delta = -0.05, 0, +0.05$) gives bare $\mathcal{K}_{23} = -0.978407, -0.981710, -0.978407$ and weighted $W_{23} = -0.322789, -0.323878, -0.322789$ (two-sided $\pm 0.05$ difference $1.33\times 10^{-15}$ in $W_{23}$, using the continuous derivative limit $f'(E) = -f(E)[1-f(E)]/T$ verified directly at exact $E_2 = E_3$ to avoid $0/0$). We therefore introduce a smooth cubic- and time-reversal-preserving mixing ablation $H_a(\ve{k}) = D_0(\ve{k}) + h_a(\ve{k})V(\ve{k})$, where $h_a = 1 - a + a\prod_{\alpha<\beta}(1 - f_\alpha f_\beta)$ with $f_\alpha = \exp[-(\varepsilon_\alpha^{\mathrm{bare}} - c)^2/(2w^2)]$ ($w = 0.15$) suppresses inter-orbital/SOC mixing in the crossing window while retaining both velocity terms $(\partial_{k_z}h_a)V + h_a\partial_{k_z}V$. Across $N_k = 96, 128, 160$ (Table~\ref{tab:S8_temp}(d) and Fig.~\ref{fig:S1_ablation}(b)--(c)), closing the designated gap ($\Delta\varepsilon_{23} = 0.856216 \to 0.481775 \to 0$) shifts $\mu_L^*$ substantially across the three sampled strengths ($N_k = 160$: $0.549598 \to 0.466293 \to 0.362453$) yet preserves the full-BZ orbital sign reversal and positive spin susceptibility ($\chi_{Sq} = +1.851\text{--}5.406\times 10^{-4}$); centering the ablation envelope at $c' = \mu_L^*$ instead of $c$ ($N_k = 160, a = 1$) leaves residual gaps $0.419626$ ($w = 0.15$) and $0.135444$ ($w = 0.30$) on the original path $z/\pi = 0.507573$ while closing the gap at the alternate momentum $z' = \arccos[(0.6 - c')/2.6]$ ($z'/\pi = 0.493829$), likewise preserving finite roots at $0.350475$ ($\chi_{Sq} = +5.773\times 10^{-4}$) and $0.040746$ ($\chi_{Sq} = +3.904\times 10^{-4}$). This serves strictly as a negative necessity test: removing the designated avoided crossing shifts $\mu_L^*$ strongly without eliminating the orbital zero (while modifying neighboring velocities and states, so it does not rule out indirect contributions from other avoided crossings). Finally, across a dense 42-point local window $\mu/t_\sigma \in [0.50, 0.60]$ including $\mu_L^*$ ($N_k = 96$, matched-core $d = 14\lambda$, $a_s = 4.21166\times 10^{-5}$; Fig.~\ref{fig:S1_ablation}(d)--(f)), unscreened $\chi_{Lq}$ crosses zero cleanly ($-1.1487\times 10^{-3} \to +1.2658\times 10^{-3}$) whereas pure-spin lattice recoil $(g_e-1)\chi_{Sq}$ and coaxial total recoil $L_{\mathrm{lat}}/q$ both remain positive ($2.105\times 10^{-4} \to 1.601\times 10^{-4}$) with maximum relative geometric deviation $\max|(L_{\mathrm{tot}}-L_{\mathrm{spin}})/L_{\mathrm{spin}}| = 0.04170\%$ (strictly geometric terms; cannot be extrapolated to spin zeros or elevated-$T$ devices).

\begin{table}[ht]
  \centering
  \caption{\textbf{(a)} Three-orbital cubic-$O$ BdG convergence ($N_k = 16\text{--}96$, up to $884{,}736$ $\ve{k}$-points; $\mu=+2.0, \gamma_O=0.25, \lambda_{\mathrm{SOC}}=0.35, \alpha_S=0, \Delta_0=0.15, T_0=0.02$) and normal-state ($\Delta=0$) zero check at actual $T_c = 0.084213$. \textbf{(b)} Exact decomposition of the low-energy Bloch surrogate $\{H_0(\ve{k}+\ve{q}), L_z+2S_z\}$ ($H_0$ already includes $-\mu$) into frozen-probe state response $B$, explicit contact term $C$, and full moving derivative $B+C \to 0$ (unscaled band units; frozen diagnostic fraction quoted at $t_\sigma = 0.5\ \mathrm{eV}$).}
  \label{tab:S7_bdg_conv}
  \scriptsize
  \setlength{\tabcolsep}{3.0pt}
  \begin{tabular}{@{}lccccccc@{}}
    \toprule
    \multicolumn{8}{c}{(a) Mesh convergence and normal-state zero check at $T = T_c^{\mathrm{SC}} = 0.084213$} \\
    \midrule
    $N_k$ ($N_k^3$) & $D_s$ & $\chi_{Lq}$ & $\chi_{Sq}$ & $M_{\mathrm{orb}}/M_{\mathrm{spin}}$ & $q_{\mathrm{Barnett}}/\Omega$ & $q_{\mathrm{rot,SC}}/\Omega$ & Normal $\chi_{Sq}(T_c)$ \\
    \midrule
    $16$ ($4{,}096$) & $0.460395$ & $+0.055834$ & $+0.002198$ & $+12.68\times$ & $+0.12605$ & $-0.00479$ & --- \\
    $24$ ($13{,}824$) & $0.459710$ & $+0.055697$ & $+0.002090$ & $+13.31\times$ & $+0.12570$ & $-0.00456$ & --- \\
    $32$ ($32{,}768$) & $0.459611$ & $+0.055734$ & $+0.002113$ & $+13.17\times$ & $+0.12586$ & $-0.00461$ & $-9.34\times 10^{-5}$ \\
    $48$ ($110{,}592$) & $0.459721$ & $+0.055745$ & $+0.002104$ & $+13.23\times$ & $+0.12583$ & $-0.00459$ & --- \\
    $64$ ($262{,}144$) & $0.459732$ & $+0.055743$ & $+0.002103$ & $+13.24\times$ & $+0.12583$ & $-0.00459$ & $-4.80\times 10^{-7}$ \\
    $80$ ($512{,}000$) & $0.459732$ & $+0.055743$ & $+0.002103$ & $+13.24\times$ & $+0.12583$ & $-0.00459$ & $+4.92\times 10^{-8}$ \\
    $96$ ($884{,}736$) & $0.459732$ & $+0.055743$ & $+0.002103$ & $+13.24\times$ & $+0.12583$ & $-0.00459$ & $+9.65\times 10^{-9}$ \\
    \midrule
    \multicolumn{8}{c}{(b) Low-energy Bloch surrogate $\{H_0(\ve{k}+\ve{q}), L_z+2S_z\}$: frozen $B$ vs.\ contact $C$ vs.\ exact moving $B+C\equiv 0$} \\
    \midrule
    State / $N_k$ ($\lambda_{\mathrm{SOC}}$) & $(g_e-1)\chi_{Sq}$ & $\chi_{B,L}$ & $\chi_{B,2S}$ & Frozen $B$ & Contact $C$ & Moving $B+C$ & Frozen frac.\ ($0.5\ \mathrm{eV}$) \\
    \midrule
    SC $N_k=64$ ($0.05$) & $5.715\times 10^{-5}$ & $-0.057084$ & $+1.22\times 10^{-5}$ & $-0.057071$ & $+0.057071$ & $-7.78\times 10^{-8}$ & $0.0489\%$ \\
    SC $N_k=64$ ($0.10$) & $2.419\times 10^{-4}$ & $-0.057006$ & $+5.05\times 10^{-5}$ & $-0.056955$ & $+0.056955$ & $-2.64\times 10^{-7}$ & $0.0115\%$ \\
    SC $N_k=64$ ($0.20$) & $9.647\times 10^{-4}$ & $-0.056699$ & $+2.13\times 10^{-4}$ & $-0.056486$ & $+0.056485$ & $-9.17\times 10^{-7}$ & $0.0029\%$ \\
    SC $N_k=64$ ($0.35$) & $2.108\times 10^{-3}$ & $-0.055869$ & $+6.97\times 10^{-4}$ & $-0.055172$ & $+0.055173$ & $+1.77\times 10^{-6}$ & $0.0013\%$ \\
    SC $N_k=64$ ($0.50$) & $2.081\times 10^{-3}$ & $-0.054625$ & $+1.53\times 10^{-3}$ & $-0.053096$ & $+0.053095$ & $-1.07\times 10^{-6}$ & $0.0012\%$ \\
    SC $N_k=64$ ($0.70$) & $4.707\times 10^{-4}$ & $-0.052435$ & $+3.32\times 10^{-3}$ & $-0.049113$ & $+0.049112$ & $-2.91\times 10^{-7}$ & $0.0051\%$ \\
    SC $N_k=96$ ($0.35$) & $2.108\times 10^{-3}$ & $-0.055869$ & $+6.98\times 10^{-4}$ & $-0.055172$ & $+0.055172$ & $-1.77\times 10^{-8}$ & $0.0013\%$ \\
    SC $N_k=96$ ($0.05$) & $5.711\times 10^{-5}$ & $-0.057083$ & $+1.23\times 10^{-5}$ & $-0.057071$ & $+0.057071$ & $-3.74\times 10^{-9}$ & $0.0489\%$ \\
    Norm.\ $N_k=96$ ($0.35$) & $+9.67\times 10^{-9}$ & $-0.057375$ & $+7.27\times 10^{-4}$ & $-0.056648$ & $+0.056648$ & $+2.88\times 10^{-9}$ & n/a ($\Delta=0$) \\
    \bottomrule
  \end{tabular}
\end{table}

\begin{table}[ht]
  \centering
  \caption{\textbf{(a)} Converged $N_k = 96$ self-consistent BCS temperature sweep ($\mu=+2.0$, $T_c = 0.084213$, solid $X_0 = 25$ vs.\ matched-core coaxial $d/\lambda_0 = 11.5$; $t_*^{\mathrm{sol}} = 0.6999$, $t_*^{\mathrm{cox}} = 0.8360$; $Y = -F$ holds for the \emph{same} geometry when $\chi_{Sq} > 0$). At $t_*^{\mathrm{sol}}$, true $R_{os} = 16.88$ vs.\ $19.80$ ($+17.27\%$ bias) if a two-fluid $(1-t^4)^{-1/2}$ profile is assumed. \textbf{(b)} Mesh convergence test of the phenomenological $\tanh$ gap resolving the coarse $N_k = 32$ aliasing artifact. \textbf{(c)} Converged $N_k = 96$ $0.80\,T_c$ SC-BCS band-parameter robustness sweep (fixed Yuan radii, $\lambda_0 = 364\ \mathrm{nm}$, $U_{\mathrm{pair}}$ recalibrated to $\Delta_0 = 0.15$) separating the two sign-reversal tests: $\lambda_{\mathrm{SOC}} = 0.10$ yields a same-sign counterexample only for Nb-core coax vs.\ open wire while the closed sleeve remains opposite-sign ($+0.9688$), whereas $\lambda_{\mathrm{SOC}} = 0.70$ places all three assemblies on the same sign. \textbf{(d)} Smooth cubic- and TR-preserving mixing-ablation control $H_a = D_0 + h_a V$ ($w = 0.15$, bare crossing energy $c = 0.661849$ at $z/\pi = 0.50757$, fixed $\Delta = 0.15, T = 0.02$) across $N_k = 96, 128, 160$ plus alternate-center $c = \mu_L^*$ controls, showing that closing the designated band-2/3 avoided crossing shifts $\mu_L^*$ without eliminating the full-BZ orbital sign reversal or positive $\chi_{Sq}$.}
  \label{tab:S8_temp}
  \scriptsize
  \setlength{\tabcolsep}{2.6pt}
  \begin{tabular}{@{}cccccccc@{}}
    \toprule
    \multicolumn{8}{c}{(a) Converged $N_k = 96$ self-consistent BCS temperature sweep} \\
    \midrule
    $T/T_c$ & $\Delta/\Delta_0$ & $\rho_s(T)/\rho_s(0)$ & $X_{\mathrm{solid}}$ & $S_O(X)$ & $S_{\mathrm{coax}}$ & $Y_{\mathrm{solid}}$ & $Y_{\mathrm{coax}}$ \\
    \midrule
    $0.65$ & $0.873$ & $0.649$ & $20.14$ & $0.02615$ & $2.54\times 10^{-3}$ & $-0.098$ & $-0.912$ \\
    $0.70$ & $0.830$ & $0.570$ & $18.88$ & $0.02800$ & $4.23\times 10^{-3}$ & $+0.0003$ & $-0.849$ \\
    $0.75$ & $0.777$ & $0.486$ & $17.43$ & $0.03047$ & $7.58\times 10^{-3}$ & $+0.129$ & $-0.719$ \\
    $0.80$ & $0.712$ & $0.397$ & $15.75$ & $0.03396$ & $1.47\times 10^{-2}$ & $+0.305$ & $-0.433$ \\
    $0.82$ & $0.682$ & $0.360$ & $15.00$ & $0.03579$ & $1.98\times 10^{-2}$ & $+0.396$ & $-0.229$ \\
    $0.85$ & $0.632$ & $0.303$ & $13.77$ & $0.03925$ & $3.18\times 10^{-2}$ & $+0.567$ & $+0.269$ \\
    $0.95$ & $0.381$ & $0.104$ & $8.08$ & $0.07127$ & $2.43\times 10^{-1}$ & $+2.076$ & $+9.502$ \\
    $0.97$ & $0.298$ & $0.063$ & $6.28$ & $0.09654$ & $4.21\times 10^{-1}$ & $+3.234$ & $+17.48$ \\
    \midrule
    \multicolumn{8}{c}{(b) Mesh convergence test of phenomenological $\tanh$ gap ($N_k = 32 \to 96$)} \\
    \midrule
    $N_k$ & \multicolumn{2}{c}{$t_*^{\mathrm{sol}}$} & $t_*^{\mathrm{cox}}$ & \multicolumn{2}{c}{$Y_{\mathrm{coax}}(0.82\,T_c)$} & $\chi_{Sq}(0.97\,T_c)$ & $\chi_{Sq}(0.99\,T_c)$ \\
    \midrule
    $32$ (coarse) & \multicolumn{2}{c}{$0.6563$} & $0.8165$ & \multicolumn{2}{c}{$+0.0609$ (coarse-mesh aliasing)} & $-1.09\times 10^{-5}$ & $-6.38\times 10^{-5}$ \\
    $64$ & \multicolumn{2}{c}{$0.6920$} & $0.8294$ & \multicolumn{2}{c}{$-0.1376$} & $+7.96\times 10^{-5}$ & $+2.60\times 10^{-5}$ \\
    $80$ & \multicolumn{2}{c}{$0.6924$} & $0.8295$ & \multicolumn{2}{c}{$-0.1388$} & $+8.02\times 10^{-5}$ & $+2.65\times 10^{-5}$ \\
    $96$ (converged) & \multicolumn{2}{c}{$0.6923$} & $0.8295$ & \multicolumn{2}{c}{$-0.1386$} & $+8.01\times 10^{-5}$ & $+2.64\times 10^{-5}$ \\
    \midrule
    \multicolumn{8}{c}{(c) $0.80\,T_c$ SC-BCS robustness ($N_k{=}96$, baseline $t_d{=}0.25, \lambda_{\mathrm{SOC}}{=}0.35, \mu{=}2.0$; coax/open $5/7$, open/slv $6/7$)} \\
    \midrule
    Variation & $\rho_s$ & $R_{os}$ & $H$ & $F_{20}$ (open) & $F_{\mathrm{Nb}}$ (coax) & $F_{\mathrm{slv}}$ (slv) & Opp.\ (coax / slv) \\
    \midrule
    Baseline & $0.3970$ & $+18.24$ & $+0.7214$ & $-0.6614$ & $+0.8234$ & $+0.9961$ & Yes / Yes \\
    $t_d = 0.15$ & $0.3955$ & $+20.64$ & $+0.5693$ & $-0.8724$ & $+0.7985$ & $+0.9956$ & Yes / Yes \\
    $t_d = 0.35$ & $0.3986$ & $+23.15$ & $+0.8178$ & $-1.0808$ & $+0.7817$ & $+0.9951$ & Yes / Yes \\
    $\mu = 1.9$ & $0.3972$ & $+22.43$ & $+0.7586$ & $-1.0225$ & $+0.7854$ & $+0.9952$ & Yes / Yes \\
    $\mu = 2.1$ & $0.3964$ & $+16.63$ & $+0.6955$ & $-0.5238$ & $+0.8372$ & $+0.9964$ & Yes / Yes \\
    $\lambda_{\mathrm{SOC}} = 0.10$ & $0.3986$ & $+152.10$ & $+0.8209$ & $-12.193$ & $-0.3834$ & $+0.9688$ & No / Yes \\
    $\lambda_{\mathrm{SOC}} = 0.70$ ($H{<}0$) & $0.3944$ & $-66.14$ & $-0.7907$ & $+6.6459$ & $+1.6135$ & $+1.0133$ & No / No \\
    \midrule
    \multicolumn{8}{c}{(d) Smooth mixing ablation $H_a = D_0 + h_a V$ (merged rows list $160^3$ repr.\ $\mu_L^*$; alt.\ center closes at $z'/\pi = 0.493829$)} \\
    \midrule
    \multicolumn{2}{l}{Ablation Configuration} & $N_k$ & Center $c$ & Width $w$ & Orig.\ $\Delta\varepsilon_{23}(z)$ & $\mu_L^*$ & $\chi_{Sq}(\mu_L^*)$ \\
    \midrule
    \multicolumn{2}{l}{Unmodified ($a = 0.0$)} & $96 / 128 / 160$ & $0.661849$ & $0.15$ & $0.856216$ & $0.54960$ & $+1.851\times 10^{-4}$ \\
    \multicolumn{2}{l}{Half-ablated ($a = 0.5$; $96^3$: $0.46630$)} & $96 / 128 / 160$ & $0.661849$ & $0.15$ & $0.481775$ & $0.46629$ & $+4.256\times 10^{-4}$ \\
    \multicolumn{2}{l}{Gap closed ($a = 1.0$, $N_k = 96$)} & $96$ & $0.661849$ & $0.15$ & $0.000000$ & $0.36223$ & $+5.443\times 10^{-4}$ \\
    \multicolumn{2}{l}{Gap closed ($a = 1.0$, $N_k = 128 / 160$)} & $128 / 160$ & $0.661849$ & $0.15$ & $0.000000$ & $0.36253 / 0.36245$ & $+5.406\times 10^{-4}$ \\
    \multicolumn{2}{l}{Alt.\ center ($a = 1.0$, $0$ at $z'/\pi{=}0.4938$)} & $160$ & $0.549595$ & $0.15$ & $0.419626$ & $0.35047$ & $+5.773\times 10^{-4}$ \\
    \multicolumn{2}{l}{Alt.\ center ($a = 1.0$, $0$ at $z'/\pi{=}0.4938$)} & $160$ & $0.549595$ & $0.30$ & $0.135444$ & $0.04075$ & $+3.904\times 10^{-4}$ \\
    \bottomrule
  \end{tabular}
\end{table}

\begin{figure}[ht]
  \centering
  \includegraphics[width=\textwidth]{figures/FigS1_T3_AvoidedCrossing_and_LocalRecoil.pdf}
  \caption{\textbf{Avoided-crossing mixing-ablation control and 42-point local recoil window (fixed $\Delta = 0.15, T = 0.02$).} \textbf{(a)} Normal-state bands 2 and 3 along $\ve{k}(u) = (z+u,\pi,z-u)$ ($z/\pi = 0.50757$, chosen so $(\varepsilon_2+\varepsilon_3)/2 = \mu_L^* = 0.5496$ at $u = 0$), colored by orbital weight difference $w_z - w_x$ against bare $p_x, p_z$ dispersions (gray dashed; mixing gap $\Delta\varepsilon_{23} = 0.8562$). \textbf{(b)--(c)} Full-BZ $N_k = 96$ orbital ($10^3\chi_{Lq}$) and spin ($10^4\chi_{Sq}$) responses under smooth cubic- and TR-preserving mixing ablation $H_a = D_0 + h_a V$ ($a = 0, 0.5, 1.0$; $w = 0.15$ around bare crossing $c = 0.66185$): closing the designated gap shifts the orbital zero ($0.550 \to 0.466 \to 0.362$; $160^3$: $0.54960 \to 0.46629 \to 0.36245$) while keeping $\chi_{Sq}(\mu_L^*) > 0$. \textbf{(d)--(f)} 42-point local window $\mu/t_\sigma \in [0.50, 0.60]$ ($N_k = 96$, matched-core $d = 14\lambda$, $a_s = 4.212\times 10^{-5}$): unscreened $\chi_{Lq}$ flips sign cleanly across $\mu_L^*$ whereas pure-spin and coaxial total lattice recoil $L_{\mathrm{lat}}/q$ track within $\max|\Delta L/L_{\mathrm{spin}}| = 0.04170\%$ (strictly geometric terms).}
  \label{fig:S1_ablation}
\end{figure}

\subsection{Converged \texorpdfstring{$N_k = 64$}{Nk=64} Polar \texorpdfstring{$C_{4v}$}{C4v} Control}

Replacing the cubic chiral term in Main Text Eq.~(20) by the polar $C_{4v}$ orbital Rashba term $\gamma_{OR}(\sin k_y L_x - \sin k_x L_y)$ ($\gamma_{OR}=0.25, \lambda_{\mathrm{SOC}}=0.35, \mu=+2.0$, fixed $\Delta = 0.15, T = 0.02$) at $N_k = 64$ ($262{,}144$ $\ve{k}$-points) yields $D_s = 0.46160$, $\chi_{Lx} = +0.022195$, and $\chi_{Sx} = -0.000529$ ($R_{os} = M_{\mathrm{orb}}/M_{\mathrm{spin}} = -20.97\times$), confirming a $40.89\times$ surface-to-core filtration ratio ($q_{\mathrm{surf}}/\Omega \equiv (\chi_{Lx}+\chi_{Sx})/D_s = +0.04694$ at $u = \pm D$ vs.\ interior bulk $q_{\mathrm{core}}/\Omega \equiv -(g_e-1)\chi_{Sx}/D_s = +0.00115$).

\FloatBarrier
\section{Experimental Error Propagation and Single-Entry Reproducibility Manifest}

\subsection{2D Eccentric Crowding, Angular-Average Theorem, Unified \texorpdfstring{$T$}{T}-Ramping, and Sagnac Budget}

To enforce strict local-field safety up to $\delta = 150\ \mathrm{nm}$ core--shell eccentricity inside the $200\ \mathrm{nm}$ insulating gap ($R_0 = 1.5\,\mu\mathrm{m}, R_1 = 1.7\,\mu\mathrm{m}, \lambda_{\mathrm{Nb}} = 50\ \mathrm{nm}$), we solve the exact 2D eccentric coaxial London BVP by two independent methods (Section~S6.2): (i) multipole translation matrices ($N = 48$) matching $I_n, K_n$ London solutions at both circular interfaces, and (ii) direct boundary harmonic projection ($N = 24$), verified across all 15 nonzero eccentric cases ($\delta \in \{50, 100, 150\}\ \mathrm{nm}$ for all five designs, plus 5 analytical $\delta = 0$ identity baselines; max difference $1.29\times 10^{-14}$), normalizing shell peak current densities to the Ginzburg--Landau depairing current density $J_d \equiv \Phi_0/(3\sqrt{3}\pi\mu_0\lambda^2\xi)$. For an infinite circular coaxial assembly with scalar $\lambda$, zero fluxoid, and rotationally covariant transverse tensor, angular-averaging around the shell axis leaves the zeroth-order equation and Amp\`ere boundary conditions for $\overline{Q}_z$ identical to the concentric case; because the first-order gap axial field $H_z$ is spatially constant across the connected vacuum annulus and both the gap area $\pi(R_1^2-R_0^2)$ and Nb-core axial flux $2\pi R_0\lambda_{\mathrm{Nb}} B_{\mathrm{gap}} I_1(R_0/\lambda_{\mathrm{Nb}})/I_0(R_0/\lambda_{\mathrm{Nb}})$ are translation-invariant, Stokes' theorem recovers $\overline{a}(X_1) = c_{\mathrm{bore}}\overline{h}(X_1)$ identically, proving that the concentric signed transfer ratios $a_j, F$ remain exact under eccentricity while the parallel-axis inertia shift is $\Delta I_{\mathrm{mom}}/I_{\mathrm{mom}} \le 1.03\times 10^{-4}$. Table~\ref{tab:S9_mat_inputs} separates measured superconducting inputs from benchmark assumptions ($v_F^*, C_S^*, \rho^*$) and reports crowding factors $G(150)$, critical eccentricity $\delta_{B_{c1}}$, \emph{true eccentric peak} Nb-core fields $B_{\mathrm{Nb,pk}}^{(150)} = 1.54\text{--}5.89\ \mathrm{mT}$ (vs.\ azimuthally averaged $1.34\text{--}4.65\ \mathrm{mT}$), outer-surface eccentric transverse AC fields $B_{\mathrm{out},\perp}^{(150)} = 0.0031\text{--}0.0678\ \mathrm{nT}$ at $0.1\ \mathrm{K}$ (rising to $11.8\text{--}26.0\ \mathrm{nT}$ near $t_*$ in the ramped sweep), $\delta = 50\ \mathrm{nm}$ and concentric $100\ \mathrm{s}$ SNRs, minimum $C_S$ for $\mathrm{SNR}_{100\mathrm{s}} = 1$, and lock-in tolerances (stray-dipole rejection $\tau_{\mathrm{net}}/\tau_{m,\mathrm{stray}} = 3.70\times 10^5\text{--}8.64\times 10^5$; H\"afliger $5\sigma$ in $100\ \mathrm{s}$ requires $Q \ge 1.54\times 10^5$ or total assembly inertia $\le 3.25\times$ bare sample inertia, leaving up to $+2.25\times$ bare inertia for mount and leads; $1\ \mathrm{pW}$ lead heating requires $R_{\mathrm{ac}} \le 3.69\ \mathrm{n}\Omega$ at $23.28\ \mathrm{mA}$ and $\le 23.42\ \mathrm{n}\Omega$ at $9.242\ \mathrm{mA}$; CODATA 2018/2022 SI constants: $\hbar = 1.054571817\times 10^{-34}\ \mathrm{J\cdot s}$, $e = 1.602176634\times 10^{-19}\ \mathrm{C}$, $m_e = 9.1093837015\times 10^{-31}\ \mathrm{kg}$, $\mu_0 = 4\pi\times 10^{-7}\ \mathrm{H/m}$, $k_B = 1.380649\times 10^{-23}\ \mathrm{J/K}$, $g_e = 2.00231930436$). Note also that increasing $\lambda$ by $+1\%$ at fixed physical wall thickness raises geometric error at $|R_{os}|=100$ to $0.985\%, 0.473\%, 0.994\%, 1.085\%, 0.929\%$ across the five rows.

Table~\ref{tab:S10_thermo}(a)--(d) organizes the complete thermometer, ramping, same-temperature comparison, and solid-wire return-path circuit evaluation (with $\lambda_0 \equiv \lambda(0)$ and solid-wire zero-temperature radius $X_0 \equiv R/\lambda_0$). For the priority $0.80\,T_c$ ($1.944\ \mathrm{K}$), $I_{\mathrm{chiral}} = 9.242\ \mathrm{mA}$ comparison (Table~\ref{tab:S10_thermo}(c)), shared cubic transfer with $\chi_{Sq} \neq 0$ and zero additive background yields the exact analytical opposite-sign condition
\begin{equation}
  F_{20} < 0 < F_{\mathrm{Nb}} \iff \frac{1-g_e^{-1}}{a_{20}} - 1 < R_{os} < \frac{1-g_e^{-1}}{a_{\mathrm{Nb}}} - 1 \quad (10.5794 < R_{os} < 107.9538),
  \label{eq:S_Ros_win}
\end{equation}
narrowing to $16.675 \le R_{os} \le 58.020$ for bare $1000\ \mathrm{s}$ $|Z|\ge 5\sigma$ on both devices and to $17.40 \le R_{os} \le 58.02$ once the dual-lead load and 52/48 stray residual are included (single-parameter sensitivity holding other inputs fixed; similarly, varying low-$T$ $\lambda_0$ at fixed physical radii and $\rho_s, R_{os}$ gives opposite signs for $226.7 < \lambda_0 < 472.8\ \mathrm{nm}$, bare $5\sigma$ for $336.7\text{--}426.9\ \mathrm{nm}$ where the $426.9\ \mathrm{nm}$ upper edge reaches $0.972\,B_{c1}$ on the 150\,nm eccentric coaxial wheel, and conditioned dual-lead $5\sigma$ plus eccentric $0.80\,B_{c1}$ safety for $349.4\text{--}378.6\ \mathrm{nm}$, while $\lambda_0 = 500\ \mathrm{nm}$ yields same-sign $F_{20} = -1.367, F_{\mathrm{Nb}} = -0.358$; at the baseline $R_{os} = 18.239$, common threshold $a_* = 0.02602$ corresponds to $R_{\max} = 11.691\,\mu\mathrm{m}$ and $d_{\min} = 3.878\,\mu\mathrm{m}$; these 1D sensitivity windows cannot be combined into a rectangular operating box). Adding the third radius $X_0 = 25$ defines the linearity invariant $D_{\mathrm{lin}} = F_{25} - (1-w)F_{\mathrm{Nb}} - w F_{20} = 0$ with $w = (a_{25}-a_{\mathrm{Nb}})/(a_{20}-a_{\mathrm{Nb}}) = 0.759963$ (algebraic residual $2.2\times 10^{-16}$, bare $1000\ \mathrm{s}$ $\sigma_{D} = 0.1842$, requiring $8.49\ \mathrm{h}$/device to resolve $\Delta D_{\mathrm{lin}} = 0.1$ at $3\sigma$; note that any geometry-independent additive background $p$ cancels identically in $D_{\mathrm{lin}}$).

\emph{Solid-wire shielding-boundary comparison and circuit analysis (Table~\ref{tab:S10_thermo}(d)).} Because Eq.~\eqref{eq:S_ode_a} imposes $H_z(R) = 0$ on the bare solid wire, enclosing the $R = 7.28\,\mu\mathrm{m}$ chiral wire inside a rigidly co-rotating closed, multiply connected zero-fluxoid achiral Nb sleeve (inner radius $b = 7.48\,\mu\mathrm{m}$, outer radius $c = b + d_{\mathrm{sl}}$, sleeve penetration depth $\lambda_{\mathrm{sl}}$) traps an axial gap field $h(b)$ and screens external flux by
\begin{equation}
  K \;=\; \frac{c/b}{u(b) - D\,p(b)}, \qquad D \equiv \frac{R\lambda I_1(R/\lambda)/I_0(R/\lambda) + (b^2-R^2)/2}{b}, \qquad F_{\mathrm{assy}} = 1 - K(1 - F_{\mathrm{free}}),
  \label{eq:S_sleeve}
\end{equation}
where $u' = p - u/r, p' = u/\lambda_{\mathrm{sl}}^2$ integrates inward from the trial normalization $(u(c),p(c))=(1,0)$ (verified by exact 50-digit Bessel vs.\ DOP853 ODE to $1.3\times 10^{-14}$). Writing dimensional flux coordinates $\Psi(r) \equiv r A_\phi(r) = \Phi(r)/(2\pi)$, free-wire reference flux $\Psi_0 \equiv \Phi_{\mathrm{free}}/(2\pi) \neq 0$, and gap field $h \equiv B_{z,\mathrm{gap}}$---so with the trial pair in Eq.~\eqref{eq:S_sleeve}, $(A_\phi, B_z) = (K\Psi_0/c)(u, p)$, giving $\Psi(r) = K\Psi_0\,r u(r)/c$ and $h = K\Psi_0\,p(b)/c$---separating the closed assembly's electronic angular momentum into wire and sleeve axial current moments ($\mu_0 m_{\mathrm{wire}} = 2\pi\Psi(R) - \pi R^2 h$ including surface current, $P = R\lambda I_1(R/\lambda)/I_0(R/\lambda) < R^2/2$, $D_0 \equiv bD = P + (b^2-R^2)/2$) gives the dimensionless flux transfer and moment shares
\begin{equation}
  K = \frac{\Psi(c)}{\Psi_0} \in (0,1), \qquad
  W = 1 + (P - R^2/2)\frac{h}{\Psi_0} > 1, \qquad
  N = -\frac{1}{2\lambda_{\mathrm{sl}}^2\Psi_0}\int_b^c r\Psi(r)\,\dd r = K - W < 0,
  \label{eq:S_sleeve_decomp}
\end{equation}
with direct sleeve quadrature matching $K - W$ to $< 2\times 10^{-13}$. Setting the inward coordinate $x = c - r$ and normalized variables $U = \Psi/\Psi(c), V = -B_z/\Psi(c)$ gives $U' = rV, V' = U/(r\lambda_{\mathrm{sl}}^2)$ from $(U(0),V(0))=(1,0)$ with $K^{-1} = U(d_{\mathrm{sl}}) + D_0 V(d_{\mathrm{sl}})$; bracketing the positive coefficients by their extrema $(b, 1/(c\lambda_{\mathrm{sl}}^2))$ and $(c, 1/(b\lambda_{\mathrm{sl}}^2))$ yields the monotone analytic comparison bounds $Q(\sqrt{c/b}) \le K \le Q(\sqrt{b/c})$ for $Q(z) = [\cosh(zd_{\mathrm{sl}}/\lambda_{\mathrm{sl}}) + \frac{D_0}{\lambda_{\mathrm{sl}}\sqrt{bc}}\sinh(zd_{\mathrm{sl}}/\lambda_{\mathrm{sl}})]^{-1}$ (bracketing $F_{\mathrm{assy}} \in [+0.99587,+0.99629]$ at $0.80\,T_c$ and $[+0.99451,+0.99507]$ at $0.92\,T_c$, and implying strict monotonicity of $K$ in $\lambda_{\mathrm{sl}}$ with a unique $\lambda_{\mathrm{sl,crit}}$ whenever $F_{\mathrm{free}} < 0$). Setting $A_f \equiv 1 - F_{\mathrm{free}}$ gives $F_{\mathrm{wire}} = 1 - A_f W$, $F_{\mathrm{sleeve,term}} = -A_f N$, and $F_{\mathrm{assy}} = F_{\mathrm{wire}} + F_{\mathrm{sleeve,term}} = 1 - A_f K$: hence whenever $F_{\mathrm{free}} < 0$ ($A_f > 1$), enclosing the wire always drives $F_{\mathrm{wire}} < F_{\mathrm{free}} < 0$ strictly more negative while $F_{\mathrm{sleeve,term}} > 0$ drives $F_{\mathrm{assy}}$ toward positive values, crossing zero if and only if $K < 1/A_f$. Explicitly, at $0.80\,T_c$, $W = 4.81613, N = -4.81377$ give $F_{\mathrm{wire}} = -7.00174$ and $F_{\mathrm{sleeve,term}} = +7.99782$ (sum $+0.99608$); at $0.92\,T_c$, $W = 3.56690, N = -3.56515$ give $F_{\mathrm{wire}} = -9.62373$ and $F_{\mathrm{sleeve,term}} = +10.61853$ (sum $+0.99480$). Thus the bare spin never reverses and rigid co-rotation of the combined wire--sleeve assembly is essential (as a purely illustrative linear sensitivity check, weighting the sleeve term by $w$ relative to the wire term via $F_{\mathrm{wire}} + w F_{\mathrm{sleeve,term}}$ crosses zero at $w = 0.8755$ [$0.80\,T_c$] and $0.9063$ [$0.92\,T_c$], a readout-sensitivity diagnostic rather than a mechanical bond tolerance). Likewise, comparing open vs.\ closed screening on the same solid wire sets the upper $R_{os}$ threshold from $K a_{20}$ rather than $a_{\mathrm{Nb}}$ (algebraic fixed-parameter extrapolation $4907.5$ at $0.80\,T_c$), explaining why $6/7$ model rows in Table~\ref{tab:S8_temp}(c) reverse sign. Retaining negative recoil in an intact $0.20\,\mu\mathrm{m}$ sleeve requires $K > K_{\mathrm{crit}} = 0.6019$ ($\lambda_{\mathrm{sl}} > \lambda_{\mathrm{sl,crit}} = 0.506\,\mu\mathrm{m}$) at $0.80\,T_c$, and $K > K_{\mathrm{crit}} = 0.33575$ ($\lambda_{\mathrm{sl}} > \lambda_{\mathrm{sl,crit}} = 0.34228\,\mu\mathrm{m}$) at $0.92\,T_c$; by contrast, at $0.80\,T_c$ even a $0.05\,\mu\mathrm{m}$ Nb sleeve gives $K = 0.0532, F_{\mathrm{assy}} = +0.9116$ ($+8.55\sigma$), a $0.20\,\mu\mathrm{m}$ sleeve gives $K = 0.002359, F_{\mathrm{assy}} = +0.9961$ ($+9.00\sigma$, inertia $1.106\times$ bare), and relaxing $\lambda_{\mathrm{sl}} \to 200\ \mathrm{nm}$ still yields $+0.7141$ ($+6.45\sigma$), destroying the solid-vs.-coaxial sign flip. Because Eq.~\eqref{eq:S_sleeve} depends solely on azimuthal screening currents around the closed sleeve at fixed geometry and wire/sleeve penetration depths $(\lambda,\lambda_{\mathrm{sl}})$ and is independent of net axial current in the sleeve, merely rerouting axial return current to exterior side leads while keeping an intact zero-fluxoid Nb sleeve in place still leaves $K = 0.002359$ and $F_{\mathrm{assy}} = +0.9961$. Thus the open-vs.-closed comparison represents two distinct circumferential shielding boundaries across separate assemblies (if both straight sections were co-mounted simultaneously on one rigid rotor at $50\ \mathrm{kHz}$, straight-section inertia rises to $1.346\times$ bare and the idealized open/closed budgets shift to $-5.39\sigma$ and $+8.16\sigma$; swapping only the return assembly at fixed torsional stiffness shifts the sleeve-only resonance to $52.93\ \mathrm{kHz}$; any in-situ switch must break the full-length circumferential superconducting path and be re-solved). Routing the return through \emph{simply connected} Nb wires ($r_{\mathrm{Nb}} = 1.5\,\mu\mathrm{m}$, co-mounted on the torsional oscillator without enclosing the chiral wire) keeps exterior vacuum connected to infinity so $H_z(R) = 0$ and $F_{\mathrm{free}} = -0.66145$ remain exact; solving the 2D multi-cylinder London multipole problem ($N = 160$, 4096-point boundary potential/normal-derivative residuals evaluated across all six open-wire configurations of Table~\ref{tab:S10_thermo}(d): $\le 2.15\times 10^{-9}$ overall and $\le 3.95\times 10^{-13}$ for the $0.50\,\mu\mathrm{m}$ dual leads; the closed sleeve solves Eq.~\eqref{eq:S_sleeve} separately) yields: (i) a single-side wire ($0.20\,\mu\mathrm{m}$ gap) drives local solid peak field to $2.646\ \mathrm{mT} = 1.441\,B_{c1}(T)$ at $9.242\ \mathrm{mA}$ ($-5.47\sigma$ conditioned) and drops to $-3.31\sigma$ (thermal-only) when derated to $0.800\,B_{c1}$ at $5.130\ \mathrm{mA}$; (ii) \emph{two opposing Nb return wires} ($0.50\,\mu\mathrm{m}$ gap, axis spacing $9.28\,\mu\mathrm{m}$) have a natural symmetric 50/50 AC baseline with peak chiral field $1.085\ \mathrm{mT} = 0.591\,B_{c1}(T)$, $d_{\mathrm{eff}} = 0$, and $-5.64\sigma$ thermal straight-section budget ($+23.96\%$ parallel-axis inertia); (iii) taking the same return-current sign convention along both return leads ($I = I_1 + I_2$, complex split asymmetry $\epsilon \equiv (I_1 - I_2)/I$, straight-section differential voltage $\Delta V = i\omega_0 L_d I\epsilon$ with zero added branch impedance), an in-phase 52/48 ($\mathrm{Re}\,\epsilon = 0.04$) mismatch tolerance test (straight-section differential inductance $L_d = 257.0\ \mathrm{pH}$ from the per-wire London integration constants $C_j$, $\omega_0 L_d = 80.7\,\mu\Omega$ at $50\ \mathrm{kHz}$, corresponding to $29.84\ \mathrm{nV}$ straight-section differential voltage or $L_t = 21.41\ \mathrm{pH}$ series trim) holds peak chiral field at $1.126\ \mathrm{mT} = 0.613\,B_{c1}(T)$ ($\le 0.670\,B_{c1}(T)$ holding 52/48 across all 7 ramp temperatures; with a passive fixed trim inductor $L_t = 21.414\ \mathrm{pH}$ plus $R_2 = 10\ \mathrm{n\Omega}$ tuned at $0.80\,T_c$, $L_d(T)$ evolves from $233.53\ \mathrm{pH}$ at $0.10\,T_c$ to $286.81\ \mathrm{pH}$ at $0.92\,T_c$, branch-1 real share drifts smoothly from $52.192\%$ to $51.799\%$, peak field stays $\le 0.67204\,B_{c1}(T)$, and transverse residual over $|F_{\mathrm{solid}}|$ is $0.968\%$ at $0.80\,T_c$ vs.\ $5.19\%$ at $0.50\,T_c$ near the solid crossing; Nb wire peaks $1.368, 1.268\ \mathrm{mT}$), limits the shielded transverse dipole lever arm to $d_{\mathrm{eff}} = |\sum(i_j x_j + a_j c_{j1})| = 0.1480\,\mu\mathrm{m}$ ($0.399\%$ stray lock-in at $1\ \mathrm{nT}, 1\ \mathrm{mrad}$), and delivers a conditioned straight-section budget of $-5.62\sigma$ in $1000\ \mathrm{s}$ at the nominal $9.242\ \mathrm{mA}$ point. Under this in-phase 52/48 ($0.399\%$ residual), $C_S=0.15, v_F=2\times 10^5\ \mathrm{m/s}$, zero-common-background baseline, the straight-section shared peak-current window is $[8.23, 9.84]\ \mathrm{mA}$ (unrounded $8.221\text{--}9.846\ \mathrm{mA}$), bounded below at $8.221\ \mathrm{mA}$ by the open dual-lead solid wire $5\sigma$ ($1000\ \mathrm{s}$) threshold and above at $9.846\ \mathrm{mA}$ by the $150\ \mathrm{nm}$-eccentric Nb-core coaxial wheel reaching $0.80\,B_{c1}(T)$. Single-factor tolerances at $9.242\ \mathrm{mA}$ are $Q_{\min} = 3.96\times 10^5$, extra mount inertia $\le +0.327\times$ bare wire, adverse $1\omega_0$ torque $\le 3.77\times 10^{-23}\ \mathrm{N\cdot m}$, complex split phase imbalance $|\mathrm{Im}\,\epsilon| \lesssim 6.02\times 10^{-5}$ at 52/48 $\leftrightarrow 44.94\ \mathrm{pV}$ unloaded straight-section quadrature voltage (or $46.82\ \mathrm{pV}$ with series trim $L_t$ modifying the differential inductance to $L_d + L_t/2$, referenced to $i\omega_0 L_d I\epsilon$) for $<1\%$ residual, and $1\ \mathrm{pW}$ total-current lead $R_{\mathrm{ac}} \le 23.42\ \mathrm{n}\Omega$ at $9.242\ \mathrm{mA}$ ($20.66\ \mathrm{n}\Omega$ at $9.84\ \mathrm{mA}$, distinct from single-branch $R_2$; deducting branch-2 $10\ \mathrm{n\Omega}$ heating evaluated at each row's ramped current from a shared $1\ \mathrm{pW}$ total-heating budget leaves $21.11\ \mathrm{n}\Omega$ at $0.80\,T_c$ [$0.0984\ \mathrm{pW}$], $4.12\ \mathrm{n}\Omega$ at the solid-20 crossing [$0.357\ \mathrm{pW}$], and $1.41\ \mathrm{n}\Omega$ [conservative design cap $\le 1.40\ \mathrm{n}\Omega$] at $0.10\,T_c$ [$0.6192\ \mathrm{pW}$ at $23.2773\ \mathrm{mA}$]). At $0.80\,T_c$, the dual-lead per-axis $1000\ \mathrm{s}$ thermal torque SD is $6.074\times 10^{-23}\ \mathrm{N\cdot m}$, so the $5.64\sigma$ recoil and $22.52\sigma$ unprojected $1\ \mathrm{nT}$ Lorentz torque give a total vector amplitude of $23.21\sigma$ ($\sim 43.1\ \mathrm{mrad}$ self-phase noise); achieving $1\ \mathrm{mrad}$ phase tracking over $1\ \mathrm{ks}$ therefore requires an independent resonant phase-tracking reference ($\sim 6.07\times 10^{-20}\ \mathrm{N\cdot m}$ reference torque or $\sim 5.63\,\mu\mathrm{rad}$ resonant reference swing). Jointly loading branch~2 with $Z_2 = R_2 + i\omega_0 L_t$ ($\epsilon = Z_2/(2i\omega_0 L_d + Z_2)$, Table~\ref{tab:S11_ident}) shows that $R_2 = 10\ \mathrm{n\Omega}$ satisfies both $<1\ \mathrm{pW}$ heating ($0.0984\ \mathrm{pW}$) and $<1\%$ total transverse residual ($0.9685\%$ under deterministic worst-case $|\delta\phi| \le 1\ \mathrm{mrad}$, $|\mathrm{Im}\,\epsilon| = 5.71\times 10^{-5}$), yet lowers the $8.23\ \mathrm{mA}$ edge to $-4.977\sigma$; allowing the full $1\%$ total transverse residual tightens the straight-section window to $[8.28, 9.84]\ \mathrm{mA}$ (lower bound $8.271\ \mathrm{mA}$). Treating $\delta\phi$ instead as illustrative zero-mean Gaussian $1\ \mathrm{mrad}$ RMS phase noise yields $0.695\%$ total RMS residual and $85.97\%$ per-segment probability below $1\%$, whereas an adverse one-sided $95\%$ ($1.645\ \mathrm{mrad}$) realization gives $1.226\%$ residual ($-4.994\sigma$ at $8.28\ \mathrm{mA}$, remaining $-5.574\sigma$ at nominal $9.242\ \mathrm{mA}$). Likewise, rescaling material efficiency by $u = (C_S/0.15)(2\times 10^5\ \mathrm{m\,s^{-1}}/v_F)$ gives $|Z| = (I/9.242\ \mathrm{mA})(5.6430\,u - 0.02252)$, requiring $C_S \ge 0.1335$ at $9.242\ \mathrm{mA}$ ($0.1254$ at $9.84\ \mathrm{mA}$) for $5\sigma$ in $1000\ \mathrm{s}$, whereas $C_S = 0.10$ retains sign reversal at $-3.740\sigma$ ($-3.982\sigma$ at $9.84\ \mathrm{mA}$). In addition, any uncancelled \emph{in-phase} axial parasitic loop area $|A_z^{\mathrm{eff}}|$ creates a zero-stray-field orbital recoil torque $|\tau_z| = (2m_e/e)\omega_0 I |A_z^{\mathrm{eff}}|$, so the entire $3.77\times 10^{-23}\ \mathrm{N\cdot m}$ margin corresponds to $|A_z^{\mathrm{eff}}| \le 0.00114\,\mu\mathrm{m}^2$ ($0.000104\,\mu\mathrm{m}^2$ for $1\%$ of signal; $0.0104\,\mu\mathrm{m}^2$ equals the full solid signal). Directly subtracting an independent equal-noise $1000\ \mathrm{s}$ blank lowers $-5.62\sigma$ to $-3.97\sigma$ ($3166\ \mathrm{s}$ total for $5\sigma$), whereas diagnostic/higher-precision blanks avoid this $\sqrt{2}$ penalty and enantiomer half-differencing preserves total time under independent equal-variance noise and equal-and-opposite signal amplitudes (while retaining chiral-odd, current-odd backgrounds). Table~\ref{tab:S11_ident} compiles the full rank-2 bare-spin identifiability analysis, the straight-section three-assembly background-free contrast ratio $(y_{\mathrm{sleeve}}-y_{20})/(y_{\mathrm{Nb}}-y_{20}) = 1.11628$ (correlation $r_{\Delta y} = 0.573$, $\sigma_{\mathcal{L}} = 0.1514$, $w_0 = 1$ separation $1.201\sigma$, predicted $95\%$ Fieller interval $[0.931, 1.341]$, white-noise $3\sigma/5\sigma$ times $1.73/4.81\ \mathrm{h}$ per positive assembly, $\pm 9.49\%$ opposite gain error, input sensitivities $\pm 1\%\ \lambda \to [1.108, 1.125]$, $\pm 50\ \mathrm{nm}$ wall $\to [1.107, 1.126]$, $\lambda_{\mathrm{Nb}} = 40/60\ \mathrm{nm} \to [1.118, 1.113]$, two-fluid control $1.022$, and axisymmetric $L = 1\ \mathrm{mm}$ finite-end sensitivity $1.1341$ / $8.527\ \mathrm{mA}$), the complementary $0.92\,T_c$ ($3.856\ \mathrm{mA}$) direct sleeve-vs.-coaxial contrast ($6.531\sigma$ at $1000\ \mathrm{s}$/assembly, or $4.62\sigma$ if $1000\ \mathrm{s}$ total is split equally across both assemblies; mean $5\sigma$ in $586\ \mathrm{s}$/assembly / $800\ \mathrm{s}$/assembly for $80\%$ power, denominator $0.722\sigma$ crossing zero near $0.925\,T_c$, and empty common-$p$ intersection $p\ge +0.579$ vs.\ $p\le +0.371$ for simultaneous opposite-sign $5\sigma$ single-device readings at $1000\ \mathrm{s}$/assembly; controls $C_S=0.10 \to 4.35\sigma$, $\lambda -5\% \to 5.13\sigma$, two-fluid $F_{\mathrm{Nb}} = +0.372 > 0$), the joint branch-resistance phase check, and the moving-root $\beta = p/s$ zero-crossing inversion bias plus solid-20 crossing localization ($68.34\ \mathrm{mK}$ at $1000\ \mathrm{s}$, $51.9\ \mathrm{h}$ linearized to $5\ \mathrm{mK}$) and dual-lead branch crosstalk ($\pm 3.4\ \mathrm{mK}$ inductive; $-8.31/+8.21\ \mathrm{mK}$ at $10\ \mathrm{n\Omega}$; combining same-sign $\beta$ and $R_2 = 10\ \mathrm{n\Omega}$ crosstalk under deterministic $|\delta\phi| \le 1\ \mathrm{mrad}$ tightens the $<1\%$ moving-root ceiling conservatively to $|\beta| < 0.00403$, or $|\beta| < 0.00263$ under an adverse $1.645\ \mathrm{mrad}$ phase realization). Table~\ref{tab:S11_sagnac} cleanly separates the three chiral axial-rod enantiomer-pair Sagnac budgets from the non-chiral polar $C_{4v}$ $\mathrm{CePt}_3\mathrm{Si}$ transverse slab.

\begin{table}[ht]
  \centering
  \caption{Material provenance, eccentric flux-crowding analysis ($R_0 = 1.5\,\mu\mathrm{m}, R_1 = 1.7\,\mu\mathrm{m}$, $\delta = 150\ \mathrm{nm}$), and sensitivity benchmarks. Asterisks ($^*$) mark model-assumed inputs; $B_{c1}$ is measured for Karki \cite{Karki2010} and GL-derived from $(\lambda,\xi)$ for Yuan \cite{Yuan2006} and H\"afliger \cite{Hafliger2009} ($T_c = 2.60\ \mathrm{K}$). $B_{\mathrm{Nb,pk}}^{(150)}$ is the true eccentric narrow-gap peak Nb-core field (average $1.34\text{--}4.65\ \mathrm{mT}$); outer transverse eccentric AC fields are $0.0377, 0.0031, 0.0373, 0.0176, 0.0678\ \mathrm{nT}$ across the five rows.}
  \label{tab:S9_mat_inputs}
  \scriptsize
  \setlength{\tabcolsep}{2.1pt}
  \begin{tabular}{@{}lcccccccccc@{}}
    \toprule
    Material (Source) & $T_c$ & $v_F^*$ & $C_S^*$ & $\rho^*$ & $G(150)$ & $\delta_{B_{c1}}$ & $B_{\mathrm{Nb,pk}}^{(150)}$ & $\mathrm{SNR}_{100}^{(50/\mathrm{con})}$ & $C_S^{(\mathrm{SNR}=1)}$ & $\delta r_{\mathrm{lock}}$ \\
     & (K) & (m/s) & & ($\mathrm{kg/m^3}$) & & (nm) & (mT) & & ($150\ \mathrm{nm}$) & ($\mu$m) \\
    \midrule
    $\mathrm{Li}_2\mathrm{Pt}_3\mathrm{B}$ (Yuan \cite{Yuan2006}) & $2.43$ & $2.0\times 10^5$ & $0.15$ & $10000$ & $1.351$ & $112.5$ & $3.82$ & $64.5 / 71.1$ & $0.0028$ & $0.77$ \\
    $\mathrm{Li}_2\mathrm{Pt}_3\mathrm{B}$ (H\"afl.\ \cite{Hafliger2009}) & $2.60$ & $2.0\times 10^5$ & $0.15$ & $10000$ & $1.260$ & $145.0$ & $1.54$ & $10.5 / 11.4$ & $0.0166$ & $0.77$ \\
    $\mathrm{Mo}_3\mathrm{Al}_2\mathrm{C}$ (Karki \cite{Karki2010}) & $9.20$ & $3.0\times 10^5$ & $0.10$ & $8000$ & $1.345$ & $114.2$ & $3.88$ & $31.1 / 34.3$ & $0.0039$ & $0.34$ \\
    Chiral HF (model) & $1.00$ & $2.0\times 10^4$ & $0.20$ & $15000$ & $1.292$ & $131.4$ & $2.40$ & $272.5 / 296.3$ & $0.0009$ & $10.26$ \\
    Chiral Te-like (model) & $1.50$ & $5.0\times 10^4$ & $0.20$ & $7000$ & $1.391$ & $102.8$ & $5.89$ & $833.7 / 928.3$ & $0.0003$ & $4.11$ \\
    \bottomrule
  \end{tabular}
\end{table}

\begin{table}[ht]
  \centering
  \caption{\textbf{(a)} Solid cubic wire zero-crossing thermometer for Yuan $\mathrm{Li}_2\mathrm{Pt}_3\mathrm{B}$ ($\lambda_0 = 364\ \mathrm{nm}, T_c = 2.43\ \mathrm{K}$; two-fluid thermometry channel alone, excluding additive background $\beta = p/s$ evaluated in Table~\ref{tab:S11_ident}). \textbf{(b)} Unified Yuan $d = 14\lambda_0$ Nb-core SC-BCS $T$-ramping schedule ($t_*^{\mathrm{cox},14} = 0.8824$) with $T$-dependent crowding $G(T)$ and consistent per-Ampere factor $H(t)$: ramped $I(T) = I_{\mathrm{op}}^{(150)}(0)\rho_s(T)$ holds $B_{\mathrm{loc}}(150\ \mathrm{nm}, T) = 0.80[G(T)/G(0)]B_{c1}(T) \le 0.80\,B_{c1}(T)$ ($<1\%$ geometric purity up to $0.601\,T_c$ along $R_{os}(T)$, $0.315\,T_c$ uniformly for $|R_{os}|\le 100$; root single-point $100\ \mathrm{s}$ thermal noise $\sigma_T = 54.1\ \mathrm{mK}$; constant-$H=1$ reference at $0.70, 0.92\,T_c$ is $7.09, 3.11$; at $0.92\,T_c$, $5\sigma$ requires $606\ \mathrm{s}$ and $1\ \mathrm{ks}$ requires $Q\ge 3.03\times 10^5$). \textbf{(c)} Priority same-$T$ ($0.80\,T_c = 1.944\ \mathrm{K}$), same-$I$ ($9.242\ \mathrm{mA}$) bare-sample geometry sign flip (consistent $H(0.80)=0.721$; analytical opposite-sign window $10.5794 < R_{os} < 107.9538$). \textbf{(d)} Complete solid-wire ($X_0 = 20$) shielding-boundary and return-path circuit analysis (2D multi-cylinder London multipole $N=160$; 4096-pt BC residuals verified on all six open-wire configurations: $\le 2.15\times 10^{-9}$ overall, $\le 3.95\times 10^{-13}$ for $0.50\,\mu\mathrm{m}$ dual leads): closed rigid Nb sleeve flips $F \to +0.9961$ ($+9.00\sigma$, separate assembly; concentric chiral surface field $\mu_0 I/(2\pi R B_{c1}) = 0.138$), single-side wire rows separate un-derated $9.242\ \mathrm{mA}$ ($1.441\,B_{c1}$) from derated $5.130\ \mathrm{mA}$ ($0.800\,B_{c1}$, thermal-only $-3.31\sigma$), $0.20\,\mu\mathrm{m}$ 55/45 exceeds $0.80\,B_{c1}$ ($0.807$; asterisks $^*$ mark rows exceeding $0.80\,B_{c1}$), whereas opposing dual Nb return leads ($0.50\,\mu\mathrm{m}$ gap) give symmetric 50/50 AC baseline $-5.64\sigma$ ($0.591\,B_{c1}$) and 52/48 mismatch tolerance $-5.62\sigma$ conditioned at $9.242\ \mathrm{mA}$ ($\le 0.670\,B_{c1}$ holding 52/48 across ramp, $\le 0.67204\,B_{c1}$ with passive fixed $L_t = 21.41\ \mathrm{pH}$; straight-section $[8.23, 9.84]\ \mathrm{mA}$ in-phase $C_S=0.15$ baseline window, $[8.28, 9.84]\ \mathrm{mA}$ at $1\%$ full transverse residual; $5\sigma$ at $9.242\ \mathrm{mA}$ requires $C_S \ge 0.1335$).}
  \label{tab:S10_thermo}
  \scriptsize
  \setlength{\tabcolsep}{1.8pt}
  \begin{tabular}{@{}cccccccc@{}}
    \toprule
    \multicolumn{8}{c}{(a) Solid-wire zero-crossing thermometer (two-fluid $\lambda(T)$ illustration; Yuan $\mathrm{Li}_2\mathrm{Pt}_3\mathrm{B}$)} \\
    \midrule
    Wire $X_0$ ($R$) & True $R_{os}$ & $X_*$ & $T_*/T_c$ & \multicolumn{2}{c}{$\pm 5\ \mathrm{mK}$ half-diff (Rel.)} & $\partial R_{os}/\partial\ln X_*$ & Extra $\delta X_*/X_*$ ($<1\%$) \\
    \midrule
    $20$ ($7.28\,\mu\mathrm{m}$) & $0.0$ & $1.89$ & $0.9978$ & \multicolumn{2}{c}{$\pm 0.480$ (n/a, $R=0$)} & $1.07$ & --- \\
    $20$ ($7.28\,\mu\mathrm{m}$) & $2.0$ & $4.18$ & $0.9889$ & \multicolumn{2}{c}{$\pm 0.397$ ($19.86\%$)} & $4.36$ & --- \\
    $20$ ($7.28\,\mu\mathrm{m}$) & $5.0$ & $7.07$ & $0.9671$ & \multicolumn{2}{c}{$\pm 0.215$ ($4.30\%$)} & $7.22$ & --- \\
    $20$ ($7.28\,\mu\mathrm{m}$) & $10.0$ & $12.03$ & $0.8939$ & \multicolumn{2}{c}{$\pm 0.098$ ($0.98\%$)} & $12.09$ & $0.15\%$ \\
    $20$ ($7.28\,\mu\mathrm{m}$) & $15.0$ & $17.01$ & $0.7254$ & \multicolumn{2}{c}{$\pm 0.037$ ($0.25\%$)} & $17.06$ & $0.85\%$ \\
    $100$ ($36.4\,\mu\mathrm{m}$) & $20.0$ & $21.99$ & $0.9877$ & \multicolumn{2}{c}{$\pm 1.813$ ($9.07\%$)} & $22.04$ & --- \\
    $100$ ($36.4\,\mu\mathrm{m}$) & $30.0$ & $31.98$ & $0.9734$ & \multicolumn{2}{c}{$\pm 1.190$ ($3.97\%$)} & $32.03$ & --- \\
    $100$ ($36.4\,\mu\mathrm{m}$) & $50.0$ & $51.95$ & $0.9244$ & \multicolumn{2}{c}{$\pm 0.627$ ($1.25\%$)} & $52.02$ & --- \\
    $100$ ($36.4\,\mu\mathrm{m}$) & $80.0$ & $81.91$ & $0.7574$ & \multicolumn{2}{c}{$\pm 0.219$ ($0.27\%$)} & $82.01$ & $0.93\%$ \\
    \midrule
    \multicolumn{8}{c}{(b) Unified Yuan $\mathrm{Li}_2\mathrm{Pt}_3\mathrm{B}$ ($d = 14\lambda_0$, Nb core) SC-BCS $T$-ramping schedule ($t_*^{\mathrm{cox},14} = 0.8824$)} \\
    \midrule
    $T/T_c$ ($T$, K) & $G(T)$ & $I_{\mathrm{ramp}}$ (mA) & Const-$I$ $B/B_{c1}$ & Ramp $B/B_{c1}$ & $H(t)$ & Signed $F$ & Signed $Z_{100}$ ($Z_{1\mathrm{ks}}$) \\
    \midrule
    $0.10$ ($0.243$) & $1.351$ & $23.28$ & $0.800$ & $0.800$ & $1.000$ & $+0.9988$ & $+34.03$ ($+107.6$) \\
    $0.50$ ($1.215$) & $1.334$ & $19.67$ & $0.935$ & $0.790$ & $0.898$ & $+0.9962$ & $+11.51$ ($+36.4$) \\
    $0.70$ ($1.701$) & $1.298$ & $13.28$ & $1.347$ & $0.769$ & $0.781$ & $+0.9652$ & $+5.54$ ($+17.5$) \\
    $0.80$ ($1.944$) & $1.268$ & $9.24$ & $1.891$ & $0.751$ & $0.721$ & $+0.8234$ & $+2.84$ ($+8.98$) \\
    $0.85$ ($2.066$) & $1.248$ & $7.06$ & $2.436$ & $0.739$ & $0.692$ & $+0.5214$ & $+1.28$ ($+4.05$) \\
    $0.88$ ($2.138$) & $1.233$ & $5.71$ & $2.978$ & $0.730$ & $0.675$ & $+0.0550$ & $+0.105$ ($+0.33$) \\
    $0.8824$ (root) & $1.232$ & $5.60$ & $3.032$ & $0.729$ & $0.674$ & $0$ & $0$ ($\sigma_T = 54.1\ \mathrm{mK}$) \\
    $0.92$ ($2.236$) & $1.209$ & $3.86$ & $4.321$ & $0.716$ & $0.652$ & $-1.6733$ & $-2.03$ ($-6.42$) \\
    \midrule
    \multicolumn{8}{c}{(c) Priority same-temperature ($0.80\,T_c = 1.944\ \mathrm{K}$), same-current ($I_{\mathrm{chiral}} = 9.242\ \mathrm{mA}$) geometry sign flip} \\
    \midrule
    \multicolumn{3}{l}{Device Geometry (Yuan $\mathrm{Li}_2\mathrm{Pt}_3\mathrm{B}$, $L=1\ \mathrm{mm}$)} & Outer $R$ ($\mu$m) & Signed $F$ & $Z_{100}$ ($\sigma$) & $Z_{1000}$ ($\sigma$) & Time for $5\sigma$ \\
    \midrule
    \multicolumn{3}{l}{Nb-core coaxial wheel ($d = 14\lambda_0$)} & $6.80$ & $+0.8234$ & $+2.84$ & $+8.98$ & $310\ \mathrm{s}$ \\
    \multicolumn{3}{l}{Solid cubic micro-wire ($X_0 = 20$)} & $7.28$ & $-0.6614$ & $-1.99$ & $-6.28$ & $633\ \mathrm{s}$ \\
    \multicolumn{3}{l}{Solid cubic micro-wire ($X_0 = 25$, comparison)} & $9.10$ & $-0.3050$ & $-0.59$ & $-1.85$ & $7271\ \mathrm{s}$ \\
    \midrule
    \multicolumn{8}{c}{(d) Solid-wire ($X_0 = 20, R = 7.28\,\mu\mathrm{m}$) shielding-boundary \& return-path circuit analysis at $0.80\,T_c, 9.242\ \mathrm{mA}$ (unless noted)} \\
    \midrule
    \multicolumn{3}{l}{Return Configuration ($r_{\mathrm{Nb}} = 1.5\,\mu\mathrm{m}$ / sleeve)} & $F_{\mathrm{assy}}$ & $B_{\mathrm{pk}}/B_{c1}$ & $d_{\mathrm{eff}}$ ($\mu$m) & $\Delta I_{\mathrm{mom}}/I_0$ & $Z_{1000}$ ($\sigma$) \\
    \midrule
    \multicolumn{3}{l}{Closed rigid Nb sleeve ($0.20\,\mu\mathrm{m}$ gap/wall)} & $+0.9961$ & $0.138$ & $0$ & $+10.63\%$ & $+9.00$ (boundary) \\
    \multicolumn{3}{l}{Single-side Nb ($0.20\,\mu\mathrm{m}$, $9.242\ \mathrm{mA}$)} & $-0.6614$ & $1.441^*$ & $3.047$ & $+11.23\%$ & $-5.47$ ($>B_{c1}$) \\
    \multicolumn{3}{l}{Single-side Nb ($0.20\,\mu\mathrm{m}$, derated $5.130\ \mathrm{mA}$)} & $-0.6614$ & $0.800$ & $3.047$ & $+11.23\%$ & $-3.31$ (therm.) \\
    \multicolumn{3}{l}{Dual Nb ($0.20\,\mu\mathrm{m}$ gap, 50/50 split)} & $-0.6614$ & $0.736$ & $0$ & $+22.45\%$ & $-5.68$ \\
    \multicolumn{3}{l}{Dual Nb ($0.20\,\mu\mathrm{m}$ gap, 52/48 split)} & $-0.6614$ & $0.764$ & $0.124$ & $+22.45\%$ & $-5.66$ \\
    \multicolumn{3}{l}{Dual Nb ($0.20\,\mu\mathrm{m}$ gap, 55/45 split)} & $-0.6614$ & $0.807^*$ & $0.309$ & $+22.45\%$ & $-5.63$ ($>0.8 B_{c1}$) \\
    \multicolumn{3}{l}{Dual Nb ($0.50\,\mu\mathrm{m}$ gap, 50/50, AC baseline)} & $-0.6614$ & $0.591$ & $0$ & $+23.96\%$ & $-5.64$ (base) \\
    \multicolumn{3}{l}{\textbf{Dual Nb ($0.50\,\mu\mathrm{m}$ gap, 52/48, mismatch test)}} & $\mathbf{-0.6614}$ & $\mathbf{0.613}$ & $\mathbf{0.148}$ & $\mathbf{+23.96\%}$ & $\mathbf{-5.62}$ (cond.) \\
    \bottomrule
  \end{tabular}
\end{table}

\begin{table}[ht]
  \centering
  \caption{\textbf{Rank-2 bare-spin identifiability, background-free screening contrasts ($0.80\,T_c$ and $0.92\,T_c$), joint branch-resistance phase check, and zero-crossing additive-background sensitivity} ($0.80\,T_c = 1.944\ \mathrm{K}$, $9.242\ \mathrm{mA}$, $1000\ \mathrm{s}$/assembly, Yuan $\mathrm{Li}_2\mathrm{Pt}_3\mathrm{B}$ + $N_k=96$ SC-BCS, unless noted). \textbf{(a)} Exact rank-2 algebraic degeneracy across all four calibrated assemblies ($y_j = s - b a_j + p$, common slope $b \simeq 38.4326$, design-matrix SVD $[2.829, 0.0370, 1.1\times 10^{-18}]$; $s=0$ fixes $b$ with $R_{os}$ undefined), separate common-$p$ tolerance windows for priority same-wire open-vs.-closed sleeve vs.\ Nb-core coax-vs.-open wire (conditioned 52/48, $1000\ \mathrm{s}$/assembly), correlated pairwise contrasts ($\Delta y_{\mathrm{Nb}} = y_{\mathrm{Nb}}-y_{20} = +1.4849$ [$9.96\sigma$ cond.], $\Delta y_{\mathrm{slv}} = y_{\mathrm{sleeve}}-y_{20} = +1.6575$ [$10.26\sigma$ cond.], $r_{\Delta y} = 0.573$), straight-section relative ratio $\mathcal{R}_{\mathrm{geom}} = 1.11628$ ($\sigma_{\mathcal{L}} = 0.1514$; $w_0 = 1$ test $1.201\sigma$, predicted $95\%$ Fieller $[0.931, 1.341]$, $4.81\ \mathrm{h}$/pos.\ assembly for $5\sigma$), and complementary $0.92\,T_c$ ($3.856\ \mathrm{mA}$) direct contrast $y_{\mathrm{sleeve}} - y_{\mathrm{Nb}} = +2.668$ ($6.53\sigma$ at $1\ \mathrm{ks}$/assembly, or $4.62\sigma$ for $1\ \mathrm{ks}$ split equally; mean $5\sigma$ in $586\ \mathrm{s}$/assembly / $800\ \mathrm{s}$/assembly for $80\%$ power; denominator $0.72\sigma$; empty common-$p$ intersection $p\ge+0.579$ vs.\ $p\le+0.371$ for simultaneous opposite-sign $5\sigma$ readings). \textbf{(b)} Joint branch-resistance analysis ($Z_2 = R_2 + i\omega_0 L_t$, $L_t = 21.41\ \mathrm{pH}$): $R_2 = 10\ \mathrm{n\Omega}$ satisfies $<1\%$ deterministic worst-case stray ($0.9685\%$; Gaussian $1\ \mathrm{mrad}$ RMS gives $0.695\%$ RMS, $86.0\%$ $<1\%$ prob., $1.645\ \mathrm{mrad} \to 1.226\%$) and $<1\ \mathrm{pW}$ heating yet drops $8.23\ \mathrm{mA}$ to $-4.977\sigma$, motivating $[8.28, 9.84]\ \mathrm{mA}$. \textbf{(c)} Zero-crossing shift and $R_{os}$ inversion bias under unmodelled $\beta = p/s = \pm 1\%$ with exact moving-root $|\beta|$ ceilings ($0.009301, 0.009351, 0.009422$); at solid-20 $t_* = 0.57284$ ($17.66\ \mathrm{mA}$), $1000\ \mathrm{s}$ thermal noise equals $68.34\ \mathrm{mK}$ ($51.9\ \mathrm{h}$ to $5\ \mathrm{mK}$) and branch crosstalk shifts $t_*$ by $\pm 3.4\ \mathrm{mK}$ ($0\ \mathrm{n\Omega}$) or $-8.31/+8.21\ \mathrm{mK}$ ($R_2 = 10\ \mathrm{n\Omega}$, deterministic $|\delta\phi|\le 1\ \mathrm{mrad}$, $+0.564\%/-0.561\%$ bias; combined $\beta + 10\ \mathrm{n\Omega}$ conservative ceiling $|\beta| < 0.00403$, tightening to $|\beta| < 0.00263$ at adverse $1.645\ \mathrm{mrad}$).}
  \label{tab:S11_ident}
  \scriptsize
  \setlength{\tabcolsep}{3.0pt}
  \renewcommand{\arraystretch}{1.15}
  \begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.65cm}ccc>{\centering\arraybackslash}p{2.35cm}>{\raggedright\arraybackslash}p{3.55cm}@{}}
    \toprule
    \multicolumn{6}{c}{(a) Four-assembly rank-2 degeneracy ($b = 38.4326$), $0.80\,T_c$ ratio \& $0.92\,T_c$ direct contrast (unit = nominal spin torque)} \\
    \midrule
    Interpretation / Diagnostic & Spin $s$ & Com.\ $p$ & $R_{os}$ & Max diff / Value & Condition / Note \\
    \midrule
    Zero-background baseline & $1.0$ & $0.0$ & $18.239$ & $<2.3\times 10^{-16}$ & Identical 4 readings \\
    50/50 spin--bg counterex. & $0.5$ & $0.5$ & $37.477$ & $<2.3\times 10^{-16}$ & Identical 4 readings \\
    Zero-spin pure-bg limit & $0.0$ & $1.0$ & undef. & $<2.3\times 10^{-16}$ & Same total slope $b$ \\
    Opp.-sign $p$ (slv/open) & \multicolumn{2}{c}{$-0.996 < p < +0.6588$} & --- & Both means $5\sigma$: $[-0.442, +0.0727]$ & $p=-0.40$: open $-9.03\sigma$, slv $+5.38\sigma$ \\
    Opp.-sign $p$ (coax/open) & \multicolumn{2}{c}{$-0.823 < p < +0.6588$} & --- & Both means $5\sigma$: $[-0.365, +0.0727]$ & $p=-0.40$: coax $+4.62\sigma$; $+0.01$@8.23: $-4.93\sigma$ \\
    \textbf{$0.80\,T_c$ ratio $\mathcal{R}_{\mathrm{geom}}$} & \multicolumn{2}{c}{$(y_{\mathrm{slv}}-y_{20})/(y_{\mathrm{Nb}}-y_{20})$} & --- & $\mathbf{1.11628}$ ($\sigma_{\mathcal{L}}=0.151$) & $r_{\Delta y}=0.573$; $w_0{=}1$: $1.20\sigma$ ($4.81\ \mathrm{h}$/$5\sigma$) \\
    \textbf{$0.92\,T_c$ direct contrast} & \multicolumn{2}{c}{$y_{\mathrm{slv}}-y_{\mathrm{Nb}}$ ($3.856\ \mathrm{mA}$)} & --- & $\mathbf{+2.668}$ ($\mathbf{6.53\sigma}$) & $1\ \mathrm{ks}$/assy ($5\sigma$: $586\ \mathrm{s}$; $80\%$ pwr $800\ \mathrm{s}$) \\
    \midrule
    \multicolumn{6}{c}{(b) Joint branch-resistance / phase-mismatch analysis ($Z_2 = R_2 + i\omega_0 L_t$, $L_d = 257.0\ \mathrm{pH}, L_t = 21.41\ \mathrm{pH}$)} \\
    \midrule
    Series $R_2$ ($\mathrm{n\Omega}$) & $|\mathrm{Im}\,\epsilon|$ & Heat (pW) & Det.\ stray & $Z_{1\mathrm{ks}}$ ($9.242\ \mathrm{mA}$) & $Z_{1\mathrm{ks}}$ ($8.23\ \mathrm{mA}$) / Note \\
    \midrule
    $0$ (in-phase 52/48) & $0$ & $0$ & $0.3990\%$ & $-5.621\sigma$ & $-5.005\sigma$ \\
    $10$ ($<1\%$ det.\ \& $<1\ \mathrm{pW}$) & $5.71\times 10^{-5}$ & $0.0984$ & $0.9685\%$ & $-5.588\sigma$ & $\mathbf{-4.977\sigma}$ ($<5\sigma$; Gauss.\ RMS $0.695\%$) \\
    $100$ (exceeds $1\%$ stray) & $5.71\times 10^{-4}$ & $0.9839$ & $6.0934\%$ & $-5.299\sigma$ & $-4.719\sigma$ \\
    \midrule
    \multicolumn{6}{c}{(c) Zero-crossing additive-background bias ($\beta = p/s$ on $N_k=96$ SC-BCS PCHIP, $T_c = 2.43\ \mathrm{K}$; moving-root $|\beta|$ limit)} \\
    \midrule
    Geometry & $T_*/T_c$ & $\Delta T_*$ ($+1\%$) & $\Delta T_*$ ($-1\%$) & Bias ($+1\%$) & $|\beta|$ limit ($<1\%$ both signs) \\
    \midrule
    Solid $20$ ($R = 7.28\,\mu\mathrm{m}$) & $0.57284$ & $+15.38\ \mathrm{mK}$ & $-15.88\ \mathrm{mK}$ & $-1.054\%$ & $0.00930$ ($0.00403$, $10\ \mathrm{n\Omega}$/$1\ \mathrm{mrad}$) \\
    Solid $25$ ($R = 9.10\,\mu\mathrm{m}$) & $0.69987$ & $+10.83\ \mathrm{mK}$ & $-11.07\ \mathrm{mK}$ & $-1.049\%$ & $0.00935$ \\
    Nb-core coax ($d = 14\lambda_0$) & $0.88235$ & $+1.00\ \mathrm{mK}$ & $-1.01\ \mathrm{mK}$ & $-1.041\%$ & $0.00942$ \\
    \bottomrule
  \end{tabular}
\end{table}

\begin{table}[ht]
  \centering
  \caption{Forward rotating SQUID Sagnac budget ($L = 1\ \mathrm{cm}, f_{\mathrm{rot}} = 1\ \mathrm{kHz}$, slope $K_{\mathrm{Sag}} = 207.31\,\Phi_0/\mathrm{rad}$), cleanly separating \textbf{(a)} chiral axial-rod enantiomer pairs from \textbf{(b)} non-chiral polar $C_{4v}$ $\mathrm{CePt}_3\mathrm{Si}$ (no enantiomers; benchmark inputs $C_S^* = 0.25, v_F^* = 10^4\ \mathrm{m/s}$, AFM $T_N = 2.2\ \mathrm{K}$, interior pickup required). For polar $\mathrm{CePt}_3\mathrm{Si}$, $\Phi = \eta_\Omega(\eta_{\mathrm{pol}}\Phi_E + K_{\mathrm{Sag}}\theta)$ so $\ve{\Omega}$-only reversal ($\eta_\Omega\to -\eta_\Omega$) leaves $K_{\mathrm{Sag}}\theta$ uncancelled ($1\%$ absolute tilt limit $12.1\ \mathrm{nrad}$), whereas polar-axis reversal ($\eta_{\mathrm{pol}}\to -\eta_{\mathrm{pol}}$ at fixed $\ve{\Omega}$) gives the $24.2\ \mathrm{nrad}$ / $241.7\ \mathrm{ppm}$ differential limits.}
  \label{tab:S11_sagnac}
  \footnotesize
  \begin{tabular}{@{}lcccc@{}}
    \toprule
    \multicolumn{5}{c}{(a) Chiral axial rods (enantiomer-pair differential readout)} \\
    \midrule
    Material (Geometry) & $\Phi_{\mathrm{sig}}$ ($\Phi_0$) & Single tilt $\delta\theta_{\max}$ & Diff.\ $\Delta\theta_{\mathrm{diff}}$ ($1\%$) & Diff.\ $\Delta A/A$ ($100\,\mu\mathrm{rad}$) \\
    \midrule
    $\mathrm{Li}_2\mathrm{Pt}_3\mathrm{B}$ ($O$, axial rod) & $7.52\times 10^{-6}$ & $36.3\ \mathrm{nrad}$ & $0.725\ \mathrm{nrad}$ & $7.25\ \mathrm{ppm}$ \\
    $\mathrm{Mo}_3\mathrm{Al}_2\mathrm{C}$ ($O$, axial rod) & $3.34\times 10^{-6}$ & $16.1\ \mathrm{nrad}$ & $0.322\ \mathrm{nrad}$ & $3.22\ \mathrm{ppm}$ \\
    Chiral HF ($O/D$, axial rod) & $1.00\times 10^{-4}$ & $483\ \mathrm{nrad}$ & $9.67\ \mathrm{nrad}$ & $96.7\ \mathrm{ppm}$ \\
    \midrule
    \multicolumn{5}{c}{(b) Non-chiral polar $C_{4v}$ transverse slab (polar-axis reversal at fixed $\ve{\Omega}$; $\ve{\Omega}$-only $1\%$ abs.\ limit $12.1\ \mathrm{nrad}$)} \\
    \midrule
    $\mathrm{CePt}_3\mathrm{Si}$ ($C_{4v}$, $C_S^*=0.25, v_F^*=10^4\ \mathrm{m/s}$) & $2.51\times 10^{-4}$ & $1.21\,\mu\mathrm{rad}$ & $24.2\ \mathrm{nrad}$ & $241.7\ \mathrm{ppm}$ \\
    \bottomrule
  \end{tabular}
\end{table}

\subsection{Reproducibility Code and Data Manifest}

The symbolic identities, numerical tables, and figures in the Main Text and Supplementary Material are generated by six self-contained Python scripts using relative paths (\texttt{Path(\_\_file\_\_).resolve().parent}, summarized in Table~\ref{tab:S12_manifest}), together with five structured JSON data files (recording \texttt{null} with explicit notes for the four mathematically undefined zero-SOC or normal-state ratios). Invoking \texttt{python T5\_master\_\allowbreak regression\_\allowbreak and\_\allowbreak negative\_\allowbreak controls.py --fresh} executes the end-to-end calculation pipeline in dependency order (\texttt{T1}, \texttt{T3}, \texttt{T2}, \texttt{T4}, and figure generation, with \texttt{T2} dynamically reading the freshly computed \texttt{results\_T3.json} temperature nodes) and cross-checks the derived tables and figures against the primary outputs. High-precision arithmetic (40--200 digits via \texttt{mpmath}) is used for the cylindrical Bessel and boundary-value sub-steps, whereas temperature interpolation, float synthesis, and root finding run in standard double precision ($\mathrm{xtol}=10^{-9}$ for the denominator crossing in Table~\ref{tab:S11_ident}). The package also includes four coded physical negative controls (NC1--NC4) verifying breakdown of orbital cancellation under an artificial London-mass mismatch $B(2m_e)$ (NC1), elimination of bulk pure-spin recoil leaving only exponential wall leakage when $g_e = 1$ (NC2), vanishing magnetoelectric susceptibilities in the achiral limit $\gamma_O = 0$ (NC3), and exact sign reversal under enantiomer inversion $\gamma_O \to -\gamma_O$ (NC4), alongside normal-state ($\Delta = 0$) superfluid-response vanishing and $\lambda_{\mathrm{SOC}} = 0$ spin-channel vanishing checks.

\begin{table}[ht]
  \centering
  \caption{Reproducibility code and data manifest (all scripts use relative paths).}
  \label{tab:S12_manifest}
  \scriptsize
  \setlength{\tabcolsep}{2.6pt}
  \begin{tabular}{@{}ll>{\raggedright\arraybackslash}p{5.5cm}@{}}
    \toprule
    Script & Output Artifact & Scope \\
    \midrule
    \texttt{T1\_exact\_all\_electron\_and\_continuum.py} & \texttt{results\_T1.json} & SymPy NR + $4\times 4$ Dirac--Pauli FW ($a_e, \delta\ve{A}_{\mathrm{ion}}$), 3600-pt KS-LDA (NR/ZORA), 529-PW, 196/400-ED \\
    \texttt{T2\_exact\_electrodynamics\_finiteL\_ac.py} & \texttt{results\_T2.json} & SymPy ODEs, 200-digit Coax, Q2 FEM finite-$L$ ($120\text{--}7680\,\mu\mathrm{m}$, finite-$T$), sleeve $\lambda_{\mathrm{sl,crit}}$, choke, AC \\
    \texttt{T3\_multiorbital\_bdg\_fullscale.py} & \texttt{results\_T3.json} & $N_k=96$ SC-BCS, dual $\mu$-sweeps, SymPy $B+C\equiv 0$, $160^3$ avoided-crossing ablation \& local recoil, $0.80\,T_c$ rob., Polar \\
    \texttt{T4\_experimental\_error\_budget.py} & \texttt{results\_T4.json} & Dual 2D eccentric London, $G(T)/H(t)$, dual-Nb/sleeve/fixed-$L_t$/phase ref (det.\ \& Gauss.), rank-2/$1.11628$/$0.92\,T_c$, Sagnac \\
\texttt{T5\_master\_regression\_and\_negative\_controls.py} & \texttt{results\_T5\_regression.json} & \texttt{--fresh} end-to-end reproduction driver (\texttt{T1}--\texttt{T4}, figures) and four negative controls (NC1--NC4) \\
    \texttt{generate\_figures\_P149.py} & \texttt{Fig1--Fig4, FigS1} (PDF/PNG) & Vector PDF \& 300-DPI PNG figures generated from archived JSON outputs \\
    \bottomrule
  \end{tabular}
\end{table}

\FloatBarrier

\clearpage
\endgroup

\bibliographystyle{unsrtnat}
\bibliography{P149_refs}

\clearpage
\noindent Public preprint and associated materials: \url{https://doi.org/10.5281/zenodo.25626442}.
\end{document}